\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{tikz-cd}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[
  colorlinks=true,
  linkcolor=MidnightBlue,
  citecolor=ForestGreen,
  urlcolor=MidnightBlue,
  bookmarksdepth=2
]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}

\newcommand{\FF}{\mathbb{F}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\GG}{\mathbb{G}}
\newcommand{\Ql}{\mathbb{Q}_\ell}
\newcommand{\Qlb}{\overline{\mathbb{Q}}_\ell}
\newcommand{\Zl}{\mathbb{Z}_\ell}
\newcommand{\Fl}{\mathbb{F}_\ell}
\newcommand{\Flb}{\overline{\mathbb{F}}_\ell}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Fpb}{\overline{\mathbb{F}}_p}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Fqb}{\overline{\mathbb{F}}_q}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\sP}{\mathscr{P}}

\newcommand{\fm}{\mathfrak{m}}
\newcommand{\fn}{\mathfrak{n}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fq}{\mathfrak{q}}
\newcommand{\fb}{\mathfrak{b}}

\newcommand{\et}{\mathrm{\acute{e}t}}
\newcommand{\proet}{\mathrm{pro\acute{e}t}}
\newcommand{\cont}{\mathrm{cont}}
\newcommand{\const}{\mathrm{const}}
\newcommand{\cons}{\mathrm{cons}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\coeff}{\mathrm{coeff}}
\newcommand{\ssimp}{\mathrm{ss}}
\newcommand{\id}{\mathrm{id}}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\MaxSpec}{MaxSpec}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\HH}{HH}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Fr}{Fr}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\length}{length}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\fib}{fib}
\DeclareMathOperator{\cofib}{cofib}
\DeclareMathOperator{\res}{res}

\newcommand{\pH}{{}^{p}\!H}
\newcommand{\pD}{{}^{p}\!D}
\newcommand{\ptau}{{}^{p}\!\tau}
\newcommand{\otimesL}{\otimes^{\mathbf{L}}}
\newcommand{\varprojlimone}{\varprojlim\nolimits^{1}}

\title[Arithmetic density and the decomposition theorem]{Arithmetic density and the decomposition theorem in positive characteristic}
\author{Aniruddh Venkatesan}
\email{aniruddhv@berkeley.edu}

\begin{document}

\begin{abstract}
Let $U_0$ be a smooth geometrically connected variety over a finite field of characteristic $p$, and let $\ell \neq p$ be a prime. We deduce a quantitative form of the strong density conjecture of Esnault and Kerz from de Jong's finite geometric monodromy theorem. Specifically, let $Z$ be an irreducible Frobenius-periodic closed subset of dimension $d$ in the space of semisimple geometric $\ell$-adic representations of $\pi_1^{\et}(U_0 \otimes_k \bar{k})$ with fixed residual semisimplification. We show that for a suitable integer $m \ge 1$, every nonempty Zariski open subset of $Z$ contains at least $c \ell^{sd}$ distinct isomorphism classes fixed by the $m\ell^s$-th power of Frobenius for all sufficiently large $s$, with a constant $c > 0$ depending on the open subset. 

As an application of this density theorem, we establish the decomposition theorem for proper direct images of semisimple $\Qlb$-perverse sheaves over arbitrary algebraically closed fields of characteristic $p$, together with the relative hard Lefschetz theorem for projective morphisms. 
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
\label{sec:intro}

Let $k = \Fq$ be a finite field of characteristic $p$, let $\bar{k} = \Fqb$ be an algebraic closure of $k$, and fix a prime $\ell \neq p$. Let $U_0$ be a smooth geometrically connected variety over $k$, and set $U = U_0 \otimes_k \bar{k}$. Throughout this paper, varieties are assumed to be separated and of finite type over the base field, and geometric base points are suppressed from the notation whenever they play no essential role.

A fundamental question in $\ell$-adic geometry is how frequently a lisse $\Qlb$-sheaf on $U$ descends to a finite extension of $k$. Not every lisse sheaf does so: on $\GG_{m,\bar{k}}$, for instance, the rank-one character sending a topological generator of the tame pro-$\ell$ geometric fundamental group to $1 + \ell^2 \in \Zl^\times$ has an infinite Frobenius orbit, since raising $1+\ell^2$ to powers $q^m$ yields pairwise distinct elements of $1 + \ell^2\Zl$. By contrast, a geometrically irreducible lisse sheaf on $U$ that descends to some finite extension of $k$ becomes pure of weight zero after a constant twist: by Deligne's theorem~\cite[Proposition~1.3.4]{Del80} its determinant has finite geometric image, so an unramified twist renders its arithmetic determinant of finite order, after which purity of weight zero follows from the companion theorem of Lafforgue and Deligne as formulated in~\cite[Corollary~4.5 and Appendix~B]{EK12}.

This dichotomy raises a basic geometric question: what survives of the decomposition theorem for perverse sheaves constructed from local systems with infinite Frobenius orbit? When a proper morphism $f \colon X_0 \to Y_0$ and a pure perverse sheaf $P_0$ are defined over a finite field, Deligne's weight formalism yields both the noncanonical splitting of $Rf_* P$ over $\bar{k}$ and the geometric semisimplicity of every perverse cohomology sheaf $\pH^a(Rf_* P)$~\cite[\S\S5.3--5.4]{BBD82}. A local system with infinite Frobenius orbit, such as the character on $\GG_m$ above, carries no Frobenius structure at all, so weight arguments cannot be applied directly.

To bridge this gap, Esnault and Kerz~\cite[\S9]{EK22} proposed deforming the local system on the smooth locus of the support of a simple perverse sheaf in order to establish relative hard Lefschetz. In the present paper we realize this deformation strategy in full, and extend it to prove the geometric semisimplicity of perverse cohomology and hence the full decomposition theorem. For both relative hard Lefschetz and semisimplicity, the locus of counterexamples is constructible inside a moduli space of geometric semisimple representations with fixed residual semisimplification. Crucially, the Zariski closure of a nonempty failure locus may be singular and of positive codimension in the ambient deformation space. Arithmetic points that are merely Zariski dense in the ambient space could miss such a proper closed subvariety altogether. To rule out counterexamples, we must therefore prove that arithmetic points are dense—indeed, quantitatively abundant—on every Frobenius-periodic closed subset itself.

\subsection{Arithmetic density}
\label{subsec:arith-density}

Set $\Gamma = \pi_1^{\et}(U)$. Let $\bar\rho \colon \Gamma \to \GL_n(\Flb)$ be a continuous semisimple representation, and let $S_{\bar\rho}$ denote the set of isomorphism classes of continuous semisimple representations $\rho \colon \Gamma \to \GL_n(\Qlb)$ whose semisimplified modulo-$\ell$ reduction is isomorphic to $\bar\rho$. We equip $S_{\bar\rho}$ with the Zariski topology inherited from the generic fiber of the universal determinant deformation ring, as recalled in Section~\ref{subsec:univ-det}.

Since $\Gamma$ is profinite and $\rho$ is continuous, the image $\rho(\Gamma)$ is a compact subgroup of $\GL_n(\Qlb)$. As $\Qlb$ is the union of its countably many finite subextensions $E/\Ql$, we have the countable closed covering
\[
  \rho(\Gamma) = \bigcup_{[E:\Ql] < \infty} \bigl(\rho(\Gamma) \cap \GL_n(E)\bigr),
\]
where each intersection is closed in $\rho(\Gamma)$ because $E$ is locally compact and hence closed in $\Qlb$. By the Baire category theorem, one such intersection has nonempty interior in $\rho(\Gamma)$ and is therefore an open subgroup of finite index. Adjoining to $E$ the matrix entries of a finite set of coset representatives produces a finite extension $E'/\Ql$ over which $\rho$ is defined. Furthermore, if $\Lambda_0 \subset (E')^n$ is any $\cO_{E'}$-lattice, the image $\rho(\Gamma)$ is compact, so the $\cO_{E'}$-submodule generated by $\bigcup_{\gamma \in \Gamma} \rho(\gamma)\Lambda_0$ is bounded and hence finitely generated, giving a $\Gamma$-stable $\cO_{E'}$-lattice. By the Brauer--Nesbitt theorem, the semisimplification of the reduction of $\rho$ modulo the maximal ideal of $\cO_{E'}$ does not depend on the choice of stable lattice.

After replacing $k$ by a finite extension (and adjusting $q$ accordingly), both the finite étale Galois cover of $U$ cut out by $\ker\bar\rho$ and its deck transformation action descend to $k$. Conjugation on $\Gamma$ by a lift of geometric Frobenius $\varphi \in \pi_1^{\et}(U_0)$ then preserves the isomorphism class $[\bar\rho]$, and induces a homeomorphism $\Phi \colon S_{\bar\rho} \to S_{\bar\rho}$ which is independent of the choice of lift because any two lifts differ by an element of $\Gamma$, whose conjugation action is inner. A class $[\rho] \in S_{\bar\rho}$ is called \emph{arithmetic} if $\rho$ extends continuously to $\pi_1^{\et}(U_0 \otimes_k \FF_{q^m})$ for some $m \ge 1$; as we verify in Section~\ref{subsec:proof-thm-1.1}, this condition is equivalent to $[\rho]$ being periodic under $\Phi$.

Our first main theorem establishes a quantitative version of the strong density conjecture of Esnault and Kerz~\cite[Conjecture~3.3]{EK22}.

\begin{theorem}[Arithmetic density]
\label{thm:arith-density}
Let $W \subset S_{\bar\rho}$ be a Zariski closed subset satisfying $\Phi^b(W) = W$ for some integer $b \ge 1$. Then arithmetic points are Zariski dense in $W$. More precisely, for every irreducible component $Z$ of $W$ there exists an integer $m_0 \ge 1$ such that, for every multiple $m$ of $m_0$ and every nonempty Zariski open subset $V \subset Z$,
\begin{equation}
\label{eq:density-count}
  \#\bigl(V \cap S_{\bar\rho}^{\Phi^{m\ell^s}}\bigr) \gg_{V, m_0} \ell^{s \dim Z} \qquad (s \gg 0),
\end{equation}
where the count is of distinct isomorphism classes. Both the implicit lower constant and the threshold for $s$ may be chosen uniformly in $m$.
\end{theorem}

In rank one, Esnault and Kerz established strong density for smooth proper varieties and tori~\cite[Theorem~1.7 and Lemma~3.1]{EK21}. For curves, they proved density in the full deformation space when $\bar\rho$ is absolutely irreducible and $\ell > 2$, as well as strong density for tame rank-two residual representations on $\mathbb{P}^1 \setminus \{0,1,\infty\}$~\cite[Theorems~3.7 and~3.8]{EK22}. For smooth projective curves, B\"ockle and Khare studied towers of deformations with fixed Teichm\"uller determinant under the hypotheses that $\bar\rho$ is geometrically absolutely irreducible, $\ell \nmid n$, and $\ell > 2$ whenever $n > 2$~\cite[Theorem~2.7]{BK17}; in~\cite[Remark~2.8]{BK17} they raised the question of the asymptotic growth of the $\Ql$-dimensions of the corresponding generic deformation algebras. Estimate~\eqref{eq:density-count} establishes exponential growth in $s$ with exponent $\dim Z$ for geometric points on any prescribed $\Phi$-periodic closed locus $Z$, without smoothness, irreducibility, or characteristic restrictions on $\ell \neq p$.

\subsection{Proper direct images and relative hard Lefschetz}
\label{subsec:proper-direct-images}

Let $f \colon X \to Y$ be a morphism of separated schemes of finite type over an algebraically closed field $k$ of characteristic $p$. Throughout, we work with the middle perversity and normalize intersection complexes so that they lie in the heart of the perverse $t$-structure.

\begin{theorem}[Decomposition theorem]
\label{thm:decomp}
Suppose that $f \colon X \to Y$ is proper and that $P$ is a semisimple $\Qlb$-perverse sheaf on $X$. Then there is a noncanonical isomorphism in $D_c^b(Y,\Qlb)$,
\[
  Rf_* P \simeq \bigoplus_{a \in \ZZ} \pH^a(Rf_* P)[-a],
\]
and each perverse cohomology sheaf $\pH^a(Rf_* P)$ is semisimple. Equivalently, each $\pH^a(Rf_* P)$ is a finite direct sum of intersection complexes of irreducible lisse $\Qlb$-sheaves on smooth connected locally closed subvarieties of $Y$.
\end{theorem}

When $f$ is projective, fix an $f$-ample line bundle $\cM$ on $X$ and let $\eta = c_1(\cM) \in H^2(X,\Zl(1))$ denote its first Chern class.

\begin{theorem}[Relative hard Lefschetz]
\label{thm:rhl}
Suppose that $f \colon X \to Y$ is projective. For every semisimple $\Qlb$-perverse sheaf $P$ on $X$ and every integer $a \ge 0$, iterated cup product with $\eta$ induces an isomorphism
\begin{equation}
\label{eq:lefschetz}
  \eta^a \colon \pH^{-a}(Rf_* P) \xrightarrow{\;\sim\;} \pH^{a}(Rf_* P)(a).
\end{equation}
\end{theorem}

Theorems~\ref{thm:decomp} and~\ref{thm:rhl} establish the $\Qlb$-coefficient versions of the proper direct image and Lefschetz assertions in Drinfeld's $\ell$-adic formulation of Kashiwara's conjecture~\cite[\S\S1.2, 1.7--1.8]{Dri01}. In Remark~\ref{rem:finite-ext} we deduce the corresponding statements with coefficients in any finite extension $E/\Ql$. We note that the semisimplicity of the graded pieces of the monodromy filtration on nearby cycles is a separate question not addressed here. For Theorem~\ref{thm:rhl}, Esnault and Kerz~\cite[Proposition~9.1]{EK22} already showed how strong arithmetic density implies relative hard Lefschetz modulo a constructibility statement~\cite[Claim~9.2]{EK22}, which we establish below as Proposition~\ref{prop:B-constructible}. For Theorem~\ref{thm:decomp}, the additional difficulty is to detect nonsplit extensions in perverse cohomology within families of local systems. The analogous constructibility problem for Betti perverse sheaves over $\mathbb{C}$ was treated by Drinfeld~\cite[\S\S3.8--3.11]{Dri01} and by Budur and Wang~\cite[proof of Theorem~10.3.3]{BW}.

\subsection{Overview of the proofs}
\label{subsec:overview}

The proof naturally divides into two parts: the quantitative arithmetic density theorem (Sections~\ref{sec:fixed-points} and~\ref{sec:frobenius-det}) and the constructibility, specialization, and decomposition arguments (Sections~\ref{sec:constructibility} and~\ref{sec:specialization}).

\subsubsection*{Counting fixed points (Sections~\ref{sec:fixed-points}--\ref{sec:frobenius-det})}
To count arithmetic points on a $\Phi$-periodic closed subset $W \subset S_{\bar\rho}$, we study the fixed-point quotients $R/I_m(R)$ of the powers of Frobenius acting on the universal determinant deformation ring $R$. Two inputs govern the geometry of these fixed schemes.

First, we show that $R/I_m(R)$ is finite over the coefficient ring $\cO$ (Lemma~\ref{lem:finite-quotients}). This relies on de Jong's finite geometric monodromy theorem~\cite[Theorem~1.1]{Ven}, which asserts that any continuous representation of the arithmetic fundamental group of a normal integral variety over a finite field of characteristic $p$, with coefficients in a finite extension of $\Fl((t))$, has finite geometric image. (In rank at most two this is due to de Jong~\cite[Proposition~2.4 and Corollary~4.10]{dJ01}; for odd $\ell$ see Gaitsgory~\cite[Theorems~3.5--3.6]{Gai07} and the discussion in~\cite[\S1]{dJE}.) If the special fiber of $R/I_m(R)$ had positive dimension, normalizing a one-dimensional prime quotient would produce a nonconstant $\Phi^m$-invariant determinant over $\kappa'[[u]]$. Realizing its generic fiber by a semisimple representation, we apply~\cite[Theorem~1.1]{Ven} to force all geometric characteristic polynomials to be constant, a contradiction.

Second, in characteristic zero we show that every geometric point of $(R/I_m(R))[1/\ell]$ has vanishing Zariski tangent space (Lemma~\ref{lem:zero-tangent}), so the generic fiber is finite étale. 

Even though $A/I_m(A)$ is finite over $\cO$ with reduced generic fiber, its special fiber can suffer from excess length caused by $\varpi$-power (\emph{vertical}) torsion, which disappears upon inverting $\varpi$. Section~\ref{sec:fixed-points} resolves this purely in commutative algebra on an arbitrary complete local domain $(A,\fm)$ equipped with an automorphism $\sigma$ (Theorem~\ref{thm:fixed-point-est}). 
\subsubsection*{Extensions in the direct image and specialization (Sections~\ref{sec:constructibility}--\ref{sec:specialization})}
For a projective morphism $f \colon X \to Y$, Deligne's splitting criterion~\cite{Del68} reduces Theorem~\ref{thm:decomp} to two ingredients: relative hard Lefschetz (Theorem~\ref{thm:rhl}) and the semisimplicity of every perverse cohomology sheaf $\pH^a(Rf_* P)$. 

In Section~\ref{sec:constructibility}, working over an arbitrary algebraically closed field of characteristic $p$, we prove that both failure loci $\cB$ (for Lefschetz) and $\cB_{\ssimp}$ (for semisimplicity) are constructible in $S_{\bar\rho}$ (Propositions~\ref{prop:B-constructible} and~\ref{prop:Bss-constructible}). 

In Section~\ref{sec:specialization}, Theorem~\ref{thm:arith-density} combines with Frobenius stability of $\cB \cup \cB_{\ssimp}$ and purity over finite fields to establish both assertions over $\Fpb$ (Proposition~\ref{prop:Fpb-case}). 

\section{Fixed points on a complete local domain}
\label{sec:fixed-points}

When counting characteristic-zero points of a fixed scheme $\Spec(A/I_m(A))$, the length of the special fiber $A/(I_m(A),\varpi)$ can grossly overcount the generic fiber because of $\varpi$-power (\emph{vertical}) torsion in $A/I_m(A)$. Furthermore, to prove Zariski density we must count distinct points that survive on a prescribed nonempty principal open $D(h)$. The aim of this section is to establish an exponential lower bound on the number of such points purely in the setting of a complete local domain.

Let $\cO$ be the ring of integers of a finite extension $K/\Ql$, with uniformizer $\varpi$ and finite residue field $\kappa$, and fix an algebraic closure $\overline{K}$ of $K$. Let $(A,\fm)$ be a complete Noetherian local $\cO$-algebra with residue field $\kappa$. Given a continuous $\cO$-algebra automorphism $\sigma \colon A \to A$ and an integer $m \ge 1$, define the fixed-point ideal and the set of $\overline{K}$-valued fixed points by
\[
  I_m(A) = \bigl(\sigma^m(a) - a \mid a \in A\bigr) \subset A,
  \qquad
  F_m(A) = \Hom_{\cO\text{-}\mathrm{alg}}\bigl(A/I_m(A), \overline{K}\bigr).
\]
For any element $h \in A$, let $F_m(A, h) \subset F_m(A)$ consist of those $\cO$-algebra homomorphisms sending $h$ to a nonzero element of $\overline{K}$.

\begin{theorem}[Fixed-point estimate]
\label{thm:fixed-point-est}
Suppose that $A$ is an integral domain with $\varpi \neq 0$, and that for every $m \ge 1$ the quotient $A/I_m(A)$ is finite over $\cO$ with reduced generic fiber $(A/I_m(A))[1/\varpi]$. Suppose also that $\sigma^{m_0}$ acts trivially on $\fm/\fm^2$ for some integer $m_0 \ge 1$. Setting $d = \dim A - 1$, we have for every nonzero $h \in A$,
\[
  \# F_{m_0 \ell^s}(A, h) \gg_{h, m_0} \ell^{sd} \qquad (s \gg 0).
\]
\end{theorem}

\begin{remark*}
An integer $m_0 \ge 1$ for which $\sigma^{m_0}$ acts trivially on $\fm/\fm^2$ always exists, because $\fm/\fm^2$ is a finite-dimensional vector space over the finite field $\kappa$ and hence $\GL(\fm/\fm^2)$ is finite. Moreover, under the finiteness hypothesis of Theorem~\ref{thm:fixed-point-est}, every homomorphism $\varphi \in F_m(A)$ takes values in the ring of integers of a finite extension of $K$ and is automatically continuous for the $\fm$-adic topology. Indeed, the image $\varphi(A/I_m(A)) \subset \overline{K}$ is a finitely generated $\cO$-submodule, so it lies in the ring of integers of a finite extension of $K$; furthermore, since $A/I_m(A)$ is a finite local $\cO$-algebra, its maximal-ideal topology and its $\varpi$-adic topology coincide.
\end{remark*}

\subsection{A simultaneous projection}
\label{subsec:simul-proj}

We first pass to a faithfully flat generic base change $A \to A'$ over which a single system of parameters $y_1, \dots, y_d$ serves simultaneously to exhibit $A'$ as finite over a regular power series ring $B = \cO'[[Y_1,\dots,Y_d]]$ and to make $(\varpi, \sigma^m(y_1)-y_1, \dots, \sigma^m(y_d)-y_d)$ a parameter ideal of $A'$ for every $m \ge 1$.

Choose generators $a_1, \dots, a_e$ of the maximal ideal $\fm$. Since $A/\fm = \kappa = \cO/\varpi\cO$, lifting residue classes to $\cO$ and performing successive approximation in powers of $\fm$ shows that $a_1, \dots, a_e$ topologically generate $A$ as a complete $\cO$-algebra. For any polynomial $f \in \cO[X_1,\dots,X_e]$, writing $f(x_1,\dots,x_e) - f(y_1,\dots,y_e)$ as a linear combination of the differences $x_j - y_j$ shows that $\sigma^m(f(a_1,\dots,a_e)) - f(a_1,\dots,a_e)$ lies in the ideal $(\sigma^m(a_1)-a_1, \dots, \sigma^m(a_e)-a_e)$. Because $\sigma^m$ is continuous and every ideal of the complete Noetherian local ring $A$ is closed in the $\fm$-adic topology, it follows that
\begin{equation}
\label{eq:Im-generators}
  I_m(A) = \bigl(\sigma^m(a_1) - a_1, \dots, \sigma^m(a_e) - a_e\bigr)
\end{equation}
for every $m \ge 1$.

Since $A$ is a complete Noetherian local domain, it is catenary; as $\varpi \in \fm$ is nonzero, Krull's principal ideal theorem yields $\dim(A/\varpi A) = \dim A - 1 = d \ge 0$.

Introduce $de$ independent indeterminates $T = (T_{ij})_{1 \le i \le d,\, 1 \le j \le e}$ and set
\[
  \cO' = \widehat{\cO[T]_{(\varpi)}}, \qquad
  A' = \widehat{A[T]_{\fm A[T]}}, \qquad
  y_i = \sum_{j=1}^e T_{ij} a_j \quad (1 \le i \le d),
\]
where completions are taken at the maximal ideals of the respective localizations. (When $d = 0$, the sets of indeterminates $T$ and elements $y_i$ are empty, so $\cO' = \cO$ and $A' = A$.) The ring $\cO'$ is a complete discrete valuation ring with uniformizer $\varpi$ and residue field $\kappa(T)$. Because $\fm \cap \cO = \varpi\cO$ and $A/\fm = \kappa$, we have $\fm A[T] \cap \cO[T] = \varpi\cO[T]$, so every element of $\cO[T] \setminus \varpi\cO[T]$ becomes a unit in $A[T]_{\fm A[T]}$. Consequently $A'$ is naturally a complete Noetherian local $\cO'$-algebra with maximal ideal $\fm' = \fm A'$ and residue field $\kappa(T)$. Extending $\sigma$ to $A[T]$ by fixing every indeterminate $T_{ij}$ preserves $\fm A[T]$ and hence extends uniquely to a continuous $\cO'$-algebra automorphism of $A'$, which we still denote by $\sigma$.

The natural homomorphism $A \to A'$ is a composite of flat local homomorphisms (polynomial extension, localization, and completion) and is therefore faithfully flat. Passing to associated graded rings yields an isomorphism
\[
  \gr_{\fm'}(A') \simeq \gr_{\fm}(A) \otimes_\kappa \kappa(T),
\]
and hence $\dim A' = \dim A = d + 1$.

Let $\widetilde{A}$ denote the normalization of $A$ in $\Frac(A)$. Because $A$ is a complete Noetherian local ring, it is excellent, so $\widetilde{A}$ is a finite $A$-algebra; because $A$ is henselian and $\widetilde{A}$ is a domain, $\widetilde{A}$ is local, with residue field $\widetilde{\kappa}$ finite over $\kappa$. Localizing $\widetilde{A}[T]$ at the multiplicative set $A[T] \setminus \fm A[T]$ yields a finite normal excellent algebra $C$ over $A[T]_{\fm A[T]}$. Its reduced closed fiber over $\kappa(T)$ is $\widetilde{\kappa} \otimes_\kappa \kappa(T) \simeq \widetilde{\kappa}(T)$, which is a field since $\widetilde{\kappa}/\kappa$ is finite and $T$ consists of indeterminates. Hence $C$ has a unique maximal ideal, and the $\fm C$-adic and maximal-ideal topologies on $C$ coincide. By excellence~\cite[Tag~0C23]{SP}, the completion $\widehat{C}$ is a normal local domain. Since completion of finite modules over the Noetherian local ring $A[T]_{\fm A[T]}$ is exact, the injection $A[T]_{\fm A[T]} \hookrightarrow C$ completes to an injection $A' \hookrightarrow \widehat{C}$, proving that $A'$ is a domain.

For each $m \ge 1$, define the $d$-generated ideal
\[
  J_m = \bigl(\sigma^m(y_1) - y_1, \dots, \sigma^m(y_d) - y_d\bigr) \subset A'.
\]
We claim that both $(\varpi, y_1, \dots, y_d)$ and $(\varpi, J_m)$ are parameter ideals of $A'$ for every $m \ge 1$. For $d = 0$ this is immediate from $\dim(A'/\varpi A') = 0$. Suppose now that $d \ge 1$, and write $R = A/\varpi A$, $\fn = \fm R$, and $R' = A'/\varpi A'$. Let $L \subset R$ be either $\fn$ or $I_m(A)R$, with its respective generating tuple
\[
  (g_j)_{j=1}^e = (\bar{a}_j)_{j=1}^e
  \qquad\text{or}\qquad
  (g_j)_{j=1}^e = \bigl(\overline{\sigma^m(a_j) - a_j}\bigr)_{j=1}^e.
\]
In both cases $L$ is $\fn$-primary, because $(A/I_m(A))/\varpi$ is finite over $\kappa$ and hence Artinian. Consider the fiber cone
\[
  \cF(L) = \bigoplus_{r \ge 0} L^r / \fn L^r.
\]
Since $L \subseteq \fn$, the algebra $\cF(L)$ is a quotient of the associated graded ring $\gr_L(R) = \bigoplus_{r \ge 0} L^r/L^{r+1}$, and therefore $\dim \cF(L) \le \dim \gr_L(R) = \dim R = d$. Base-changing $\cF(L)$ to the infinite field $\bar{\kappa}$, successive prime avoidance in degree $1$ produces $d$ linear forms in the classes $[g_1], \dots, [g_e] \in \cF(L)_1$ whose quotient of $\cF(L) \otimes_\kappa \bar{\kappa}$ has Krull dimension $0$ and therefore vanishes in some sufficiently large degree $u \ge 1$. Now consider the generic linear forms $\sum_{j=1}^e T_{ij} [g_j]$ for $1 \le i \le d$. Multiplication by these $d$ forms defines a morphism of finite free $\kappa[T]$-modules
\[
  \bigl(\cF(L)_{u-1} \otimes_\kappa \kappa[T]\bigr)^{\oplus d} \longrightarrow \cF(L)_u \otimes_\kappa \kappa[T],
\]
which becomes surjective upon specializing $T$ to the chosen $\bar{\kappa}$-point of the coefficient space. Consequently, some minor of full row size of the representing matrix is a nonzero polynomial in $\kappa[T]$. Although both this minor and the degree $u$ depend on $L$ (and hence on $m$), every nonzero polynomial in $\kappa[T]$ becomes a unit in the single field $\kappa(T)$.

In $R'$, set $y'_i = \sum_{j=1}^e T_{ij} g_j$, so that $y'_i = \bar{y}_i$ for the first generating list and $y'_i = \overline{\sigma^m(y_i) - y_i}$ for the second. By flat base change from $R$ to $R'$, the surjectivity over $\kappa(T)$ just established yields
\[
  (LR')^u = (y'_1, \dots, y'_d)(LR')^{u-1} + \fm'(LR')^u.
\]
Applying Nakayama's lemma to the finite $R'$-module $(LR')^u$ removes the term $\fm'(LR')^u$, leaving $(LR')^u \subseteq (y'_1, \dots, y'_d) \subseteq LR'$. Since $L$ is $\fn$-primary, $(y'_1, \dots, y'_d)$ is $\fm' R'$-primary. Lifting back to $A'$, we conclude that $(\varpi, y_1, \dots, y_d)$ and $(\varpi, J_m)$ are $\fm'$-primary ideals generated by $d + 1 = \dim A'$ elements, hence parameter ideals of $A'$, as claimed.

Consider now the continuous $\cO'$-algebra homomorphism
\[
  B = \cO'[[Y_1, \dots, Y_d]] \longrightarrow A', \qquad Y_i \longmapsto y_i.
\]
Choose a finite set of elements in $A'$ lifting a $\kappa(T)$-basis of the Artinian quotient $A'/(\varpi, y_1, \dots, y_d)$. Since the parameter ideal $(\varpi, y_1, \dots, y_d)$ defines the $\fm'$-adic topology on the complete local ring $A'$, successive approximation expresses every element of $A'$ as a $B$-linear combination of these lifts. Thus $A'$ is a finite $B$-module. Because $B$ is a domain of Krull dimension $d + 1 = \dim A'$, a nonzero kernel would force $\dim A' \le d$, so $B \to A'$ is injective. Applying the exact same successive-approximation argument to the parameter ideal $(\varpi, J_m)$ shows that $A'/J_m$ is a finite $\cO'$-module for every $m \ge 1$.

Next, observe that $I_m(A') = I_m(A)A'$. Indeed, the inclusion $I_m(A)A' \subseteq I_m(A')$ is clear, while $\sigma^m$ acts as the identity modulo $I_m(A)A'$ on the localized polynomial ring $A[T]_{\fm A[T]}$ and therefore also on its completion $A'$, since $I_m(A)A'$ is closed. Moreover, we have a canonical isomorphism
\begin{equation}
\label{eq:Im-base-change}
  A'/I_m(A)A' \simeq (A/I_m(A)) \otimes_{\cO} \cO'.
\end{equation}
To verify~\eqref{eq:Im-base-change}, set $R_m = A/I_m(A)$, which is finite over $\cO$. Localizing $R_m[T]$ at the multiplicative set $\cO[T] \setminus \varpi\cO[T]$ gives a finite algebra over the discrete valuation ring $\cO[T]_{(\varpi)}$. Its closed fiber $(R_m/\varpi R_m) \otimes_\kappa \kappa(T)$ has nilpotent radical and residue field $\kappa(T)$, so this localized ring is already local and agrees with the localization of $R_m[T]$ at the extended maximal ideal $\fm R_m[T]$; furthermore, its maximal-ideal and $\varpi$-adic topologies coincide. Completing this finite $\cO[T]_{(\varpi)}$-module therefore computes both sides of~\eqref{eq:Im-base-change}.

\subsection{Vertical torsion and the diagonal}
\label{subsec:vert-torsion}

Write $(A'/J_m)[\varpi^\infty] = \bigcup_{v \ge 1} (A'/J_m)[\varpi^v]$ for the $\varpi$-power torsion submodule of $A'/J_m$. Our first key algebraic lemma bounds the annihilator of this vertical torsion uniformly across all iterates $m \ge 1$.

\begin{lemma}
\label{lem:uniform-torsion}
There exists a nonzero element $c \in B$ such that $c \cdot (A'/J_m)[\varpi^\infty] = 0$ for every $m \ge 1$.
\end{lemma}

\begin{proof}
Since $A'$ is a finite domain over $B$, the vector space $A' \otimes_B \Frac(B)$ has finite dimension $r \ge 1$ over $\Frac(B)$. Choose a $\Frac(B)$-basis $e_1, \dots, e_r$ of $A' \otimes_B \Frac(B)$ consisting of elements of $A'$. Expressing finitely many $B$-module generators of $A'$ in this basis and clearing all denominators in $B$ produces a nonzero element $b \in B$ together with $B$-linear maps
\[
  A' \xrightarrow{\;\alpha\;} B^r \xrightarrow{\;\beta\;} A'
\]
whose composite $\beta \circ \alpha$ is multiplication by $b$ on $A'$. Explicitly, $\beta$ sends the standard basis of $B^r$ to $e_1, \dots, e_r$, and $\alpha$ records the $b$-multiples of the basis coordinates; the equality $\beta \circ \alpha = b \cdot \id_{A'}$ holds in $A' \otimes_B \Frac(B)$ and hence in $A'$ because $A'$ is $B$-torsion-free.

Let $\fm_B = (\varpi, Y_1, \dots, Y_d)$ be the maximal ideal of $B$. Because $(\varpi, y_1, \dots, y_d)$ is a parameter ideal of $A'$, we have $\sqrt{\fm_B A'} = \fm'$. As $B$ is a regular local ring of dimension $d + 1$, its local cohomology vanishes below the top degree: $H^j_{\fm_B}(B) = 0$ for all $0 \le j \le d$. Applying the functor $H^j_{\fm_B}(-)$ to the factorization $b \cdot \id_{A'} = \beta \circ \alpha$ yields
\[
  b \cdot H^j_{\fm_B}(A') = 0 \qquad (0 \le j \le d).
\]

Now fix integers $m, v \ge 1$, and let $K_\bullet$ be the homological Koszul complex of $A'$ associated with the system of parameters
\[
  \varpi^v,\; \sigma^m(y_1) - y_1,\; \dots,\; \sigma^m(y_d) - y_d,
\]
placed in homological degrees $0 \le i \le d + 1$. Let $\check{C}^\bullet$ denote the extended \v{C}ech complex of $B$ on the generators $\varpi, Y_1, \dots, Y_d$ of $\fm_B$, placed in cohomological degrees $0 \le j \le d + 1$. Form the double complex $K_\bullet \otimes_B \check{C}^\bullet$, assigning total homological degree $i - j$ to bidegree $(i, j)$. We compare its two spectral sequences.
\begin{enumerate}[label=(\roman*), leftmargin=2em]
  \item Taking Koszul homology first: since each term of $\check{C}^\bullet$ is a localization of $B$ and hence flat over $B$, the first page computes $H_i(K_\bullet) \otimes_B \check{C}^j$, and the second page has entries $H^j_{\fm_B}(H_i(K_\bullet))$. Because $K_\bullet$ is the Koszul complex on a system of parameters of $A'$, each homology module $H_i(K_\bullet)$ is finitely generated over $A'$ and supported at the closed point $\fm'$, hence has finite length and is $\fm_B$-power torsion. Therefore $H^j_{\fm_B}(H_i(K_\bullet)) = 0$ for all $j > 0$, while for $j = 0$ we obtain $H^0_{\fm_B}(H_i(K_\bullet)) = H_i(K_\bullet)$. The spectral sequence collapses at $E_2$, identifying the $i$-th total homology with $H_i(K_\bullet)$.
  \item Taking \v{C}ech cohomology first: the first page has entries $H^j_{\fm_B}(K_i)$ in bidegree $(i,j)$, converging to the total homology $H_{i-j}(K_\bullet)$. Along the diagonal $i - j = 1$, since $1 \le i \le d + 1$, the index $j = i - 1$ ranges over $0 \le j \le d$. Every module $K_i$ is a finite direct sum of copies of $A'$, so $b$ annihilates $H^j_{\fm_B}(K_i)$ for every $(i,j)$ on this diagonal, and therefore annihilates every subquotient in the induced filtration on $H_1(K_\bullet)$.
\end{enumerate}
Since this filtration on $H_1(K_\bullet)$ has at most $d + 1$ graded pieces, the element $c = b^{d+1} \in B \setminus \{0\}$ annihilates $H_1(K_\bullet)$, independently of both $m$ and $v$.

Finally, consider the projection of a Koszul $1$-cycle $(x_0, x_1, \dots, x_d) \in K_1 = (A')^{d+1}$ (satisfying $\varpi^v x_0 + \sum_{i=1}^d (\sigma^m(y_i)-y_i) x_i = 0$) onto the class of $x_0$ in $A'/J_m$. Every $1$-boundary in $K_1$ has zeroth coordinate of the form $\sum_{i=1}^d (\sigma^m(y_i)-y_i) z_{0i} \in J_m$, so this projection descends to a well-defined $A'$-linear map
\[
  H_1(K_\bullet) \longrightarrow (A'/J_m)[\varpi^v].
\]
It is surjective: given any $x_0 \in A'$ with $\varpi^v x_0 \in J_m$, writing $-\varpi^v x_0 = \sum_{i=1}^d (\sigma^m(y_i)-y_i) x_i$ produces a $1$-cycle $(x_0, x_1, \dots, x_d)$ mapping to $x_0 \bmod J_m$. (When $d = 0$, both $H_1(K_\bullet)$ and $(A'/J_m)[\varpi^v]$ vanish because $A'$ is a domain and $\varpi \neq 0$.) It follows that $c \cdot (A'/J_m)[\varpi^v] = 0$ for every $m, v \ge 1$. Taking the union over $v \ge 1$ completes the proof.
\end{proof}

Next, because $J_m \subseteq I_m(A')$ is generally a strict inclusion, we use the diagonal idempotent of the separable extension $\Frac(A')/\Frac(B)$ to manufacture elements $P_m \in A'/J_m$ that convert $A'/J_m$-modules into $A'/I_m(A')$-modules without losing control of their reductions.

\begin{lemma}
\label{lem:diagonal-ann}
There exist a nonzero element $\delta \in A'$ and, for every $m \ge 1$, an element $P_m \in A'/J_m$ such that
\begin{equation}
\label{eq:Pm-props}
  I_m(A') P_m = 0 \quad \text{in } A'/J_m,
  \qquad\text{and}\qquad
  P_m \equiv \delta \pmod{I_m(A')}.
\end{equation}
\end{lemma}

\begin{proof}
Let $\mu \colon A' \otimes_B A' \to A'$ be the multiplication homomorphism. Because $B$ is a domain of characteristic zero ($\varpi \neq 0$ in the complete DVR $\cO'$ of mixed characteristic $(0,\ell)$), the finite field extension $\Frac(A')/\Frac(B)$ is separable. Consequently, $\Frac(A') \otimes_{\Frac(B)} \Frac(A')$ is a finite étale $\Frac(B)$-algebra, and the multiplication map $\mu_{\Frac(B)}$ splits onto a direct factor. Let $e \in \Frac(A') \otimes_{\Frac(B)} \Frac(A')$ be the corresponding diagonal idempotent, characterized by $\mu_{\Frac(B)}(e) = 1$ and $e \cdot \ker(\mu_{\Frac(B)}) = 0$.

Clearing a common denominator in $B$ produces an element $D_1 \in A' \otimes_B A'$ such that $\mu(D_1) \neq 0$ and the submodule $D_1 \ker(\mu) \subset A' \otimes_B A'$ vanishes after tensoring with $\Frac(B)$. Since $A'$ is a finite $B$-module, $A' \otimes_B A'$ is finite over $B$, and hence the $B$-torsion submodule $D_1 \ker(\mu)$ is finitely generated over $B$ and therefore annihilated by a single nonzero element $b_0 \in B$. Setting $D = b_0 D_1 \in A' \otimes_B A'$ gives $D \ker(\mu) = 0$ and $\delta \coloneqq \mu(D) = b_0 \mu(D_1) \neq 0$ in the domain $A'$.

Fix $m \ge 1$. Consider the two continuous $\cO'$-algebra homomorphisms $B \to A'/J_m$ given respectively by the inclusion $B \hookrightarrow A'$ and by the restriction of $\sigma^m$ to $B$, each followed by reduction modulo $J_m$. They agree on $\cO'$ (which $\sigma$ fixes pointwise) and on every generator $Y_i$ (since $\sigma^m(y_i) - y_i \in J_m$). By continuity and the closedness of $J_m$ in $A'$, they agree on all of $B$. Therefore we obtain a well-defined ring homomorphism
\[
  \psi_m \colon A' \otimes_B A' \longrightarrow A'/J_m, \qquad x \otimes y \longmapsto x \sigma^m(y) \bmod J_m.
\]
Put $P_m = \psi_m(D) \in A'/J_m$. For every $a \in A'$, the element $1 \otimes a - a \otimes 1$ belongs to $\ker(\mu)$, so $(1 \otimes a - a \otimes 1) D = 0$ in $A' \otimes_B A'$. Applying $\psi_m$ yields
\[
  \bigl(\sigma^m(a) - a\bigr) P_m = 0 \qquad \text{in } A'/J_m,
\]
which shows that $I_m(A') P_m = 0$ in $A'/J_m$. Finally, since $J_m \subseteq I_m(A')$ and $\sigma^m$ acts as the identity modulo $I_m(A')$, the composite $A' \otimes_B A' \xrightarrow{\psi_m} A'/J_m \twoheadrightarrow A'/I_m(A')$ coincides with $\mu$ followed by reduction modulo $I_m(A')$. Thus $P_m \equiv \mu(D) = \delta \pmod{I_m(A')}$, establishing~\eqref{eq:Pm-props}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:fixed-point-est}}
\label{subsec:proof-thm-2.1}

We now combine Lemmas~\ref{lem:uniform-torsion} and~\ref{lem:diagonal-ann} with an $\ell$-adic congruence bound for $\sigma^{m_0 \ell^s} - 1$ to prove Theorem~\ref{thm:fixed-point-est}.

\begin{proof}[Proof of Theorem~\ref{thm:fixed-point-est}]
Fix a nonzero element $h \in A$. For each $m \ge 1$, let $L_m$ denote the image of the principal $A'$-submodule $h P_m A' \subseteq A'/J_m$ under the localization map $A'/J_m \to (A'/J_m)[1/\varpi]$. Since $A'/J_m$ is finite over the discrete valuation ring $\cO'$, the submodule $L_m$ is finitely generated and torsion-free over $\cO'$, hence finite free over $\cO'$.

By~\eqref{eq:Pm-props}, the action of $A'$ on $h P_m A'$ factors through $A'/I_m(A')$. Combined with $I_m(A') = I_m(A)A'$ and the base-change isomorphism~\eqref{eq:Im-base-change}, multiplication by $P_m$ induces a $\Frac(\cO')$-linear surjection
\[
  h\bigl((A/I_m(A)) \otimes_{\cO} \Frac(\cO')\bigr) \twoheadrightarrow L_m[1/\varpi].
\]
By hypothesis, $(A/I_m(A)) \otimes_{\cO} K$ is a finite reduced algebra over the characteristic-zero field $K$, hence finite étale over $K$. Over $\overline{K}$, it splits as $\prod_{\varphi \in F_m(A)} \overline{K}$, and the principal ideal generated by $h$ has dimension $1$ on each factor where $\varphi(h) \neq 0$ and dimension $0$ on all remaining factors, hence total $\overline{K}$-dimension $\# F_m(A, h)$. Because field extensions preserve vector space dimension, we obtain the upper bound
\begin{equation}
\label{eq:Lm-upper}
  \rank_{\cO'} L_m = \dim_{\Frac(\cO')} L_m[1/\varpi] \le \# F_m(A, h).
\end{equation}

Next we bound $\rank_{\cO'} L_m$ from below for $m = m_0 \ell^s$. Fix an integer $N \ge 1$, to be chosen below independently of $s$, and for every integer $s \ge N$ set
\[
  m = m_0 \ell^s, \qquad Q = \ell^{s - N + 1}, \qquad \fb_s = \varpi^N A' + (\fm')^Q.
\]
Consider the additive operator $\Delta = \sigma^{m_0} - 1$ on $A'$. By hypothesis, $\sigma^{m_0}$ acts trivially on $\fm/\fm^2$, and by construction it acts trivially on $\kappa(T)$. Hence $\sigma^{m_0}$ acts trivially on $\fm'/(\fm')^2 \simeq (\fm/\fm^2) \otimes_\kappa \kappa(T)$ and therefore on the entire associated graded algebra $\gr_{\fm'}(A')$, which is generated in degree $1$ over $\kappa(T)$. Consequently $\Delta((\fm')^j) \subseteq (\fm')^{j+1}$ for all $j \ge 1$. Moreover, every element of $A'$ is congruent modulo $\fm'$ to an element of the $\sigma$-fixed subring $\cO'$, whence $\Delta(A') = \Delta(\fm') \subseteq (\fm')^2$. By induction on $i \ge 1$,
\[
  \Delta^i(A') \subseteq (\fm')^{i+1} \qquad (i \ge 1).
\]
Now expand $\sigma^m - 1 = (1 + \Delta)^{\ell^s} - 1 = \sum_{i=1}^{\ell^s} \binom{\ell^s}{i} \Delta^i$. If $1 \le i < Q = \ell^{s - N + 1}$, then $v_\ell(i) \le s - N$, so the identity $i\binom{\ell^s}{i} = \ell^s \binom{\ell^s - 1}{i - 1}$ yields
\[
  v_\ell\binom{\ell^s}{i} = s - v_\ell(i) + v_\ell\binom{\ell^s - 1}{i - 1} \ge N.
\]
Thus for $1 \le i < Q$ the binomial coefficient $\binom{\ell^s}{i}$ lies in $\ell^N \cO \subseteq \varpi^N \cO$, whereas for $i \ge Q$ we have $\Delta^i(A') \subseteq (\fm')^{i+1} \subseteq (\fm')^Q$. It follows that
\[
  J_m \subseteq I_m(A') \subseteq \fb_s.
\]
In particular, by~\eqref{eq:Pm-props}, the element $P_m \in A'/J_m$ maps to the class of $\delta$ in $A'/\fb_s$.

Let $c \in B \setminus \{0\}$ be the uniform torsion annihilator furnished by Lemma~\ref{lem:uniform-torsion}. We define a map
\[
  L_m \longrightarrow (ch\delta)(A'/\fb_s)
\]
by sending the image in $L_m$ of an element $x h P_m \in h P_m A'$ (with $x \in A'$) to $x c h \delta \bmod \fb_s$. To see that this is well defined, suppose that $x h P_m$ vanishes in $(A'/J_m)[1/\varpi]$. Then $x h P_m \in (A'/J_m)[\varpi^\infty]$, so $c x h P_m = 0$ in $A'/J_m$ by Lemma~\ref{lem:uniform-torsion}. Reducing modulo $\fb_s$ (which contains $J_m$) and using $P_m \equiv \delta \pmod{\fb_s}$ gives $x c h \delta \equiv 0 \pmod{\fb_s}$. Because $\varpi^N \in \fb_s$, this surjection factors through $L_m/\varpi^N L_m$, yielding an $\cO'$-linear surjection
\[
  L_m/\varpi^N L_m \twoheadrightarrow (ch\delta)(A'/\fb_s).
\]

Set $a = ch\delta \in A'$. Since $A'$ is a domain and each of $c$, $h$, and $\delta$ is nonzero, $a$ is a nonzero element of $A'$ independent of both $s$ and $N$. Choose a minimal prime ideal $\fp$ of $A'$ over $\varpi A'$. By Krull's principal ideal theorem and the catenarity of the complete local domain $A'$, we have $\operatorname{ht}(\fp) = 1$ and $\dim(A'/\fp) = \dim A' - 1 = d$. Since $A'$ is a domain, $a$ remains nonzero in the local ring $A'_\fp$. By Krull's intersection theorem in $A'_\fp$, we may fix an integer $N \ge 1$ such that $a \notin \varpi^N A'_\fp$.

Define the finitely generated $A'$-module
\[
  M = a(A'/\varpi^N A') \subseteq A'/\varpi^N A'.
\]
By our choice of $N$, the localization $M_\fp \neq 0$, so $\fp$ lies in the support of $M$. Since every prime in the support of $M$ contains $\varpi A'$, it follows that $\dim M = \dim(A'/\fp) = d$. By the Artin--Rees lemma applied to the submodule $M \subseteq A'/\varpi^N A'$ and the ideal $\fm'$, there exists an integer $u \ge 0$, independent of $s$, such that
\[
  M \cap (\fm')^Q (A'/\varpi^N A') \subseteq (\fm')^{Q - u} M \qquad (Q \ge u).
\]
Observing that
\[
  a(A'/\fb_s) \simeq M \big/ \bigl(M \cap (\fm')^Q (A'/\varpi^N A')\bigr),
\]
we obtain a surjection $a(A'/\fb_s) \twoheadrightarrow M / (\fm')^{Q - u} M$ for all $Q \ge u$. Because $A'$ and $\cO'$ share the same residue field $\kappa(T)$, any finite-length $A'$-module has the same length over $A'$ and over $\cO'$. Choose $s$ large enough that $Q \ge 2u + 1$ and that $Q - u$ lies in the range where the Hilbert--Samuel function $n \mapsto \length_{A'}(M/(\fm')^n M)$ agrees with the Hilbert--Samuel polynomial of $M$ (which has degree $\dim M = d$ and positive leading coefficient). Since $Q - u \ge Q/2$, we obtain
\begin{align*}
  N \rank_{\cO'} L_m
  &= \length_{\cO'}(L_m / \varpi^N L_m)
  \ge \length_{A'}\bigl(a(A'/\fb_s)\bigr) \\
  &\ge \length_{A'}\bigl(M / (\fm')^{Q-u} M\bigr)
  \gg_{a, N} Q^d.
\end{align*}
(When $d = 0$, the module $M$ itself has finite positive length over $A'$, so the right-hand side stabilizes at the positive constant $\length_{A'} M$.) Since $N$ is fixed and $Q = \ell^{1 - N} \ell^s$, combining this lower bound with~\eqref{eq:Lm-upper} gives $\# F_{m_0 \ell^s}(A, h) \gg_{h, m_0} \ell^{sd}$ for all sufficiently large $s$, completing the proof.
\end{proof}

\section{Frobenius on the determinant space}
\label{sec:frobenius-det}

We now apply Theorem~\ref{thm:fixed-point-est} to the universal determinant deformation ring of the geometric fundamental group $\Gamma = \pi_1^{\et}(U)$. After recalling the construction of this ring and the induced Frobenius action, we verify its two key hypotheses: finiteness of the fixed-point quotients over $\cO$ (Lemma~\ref{lem:finite-quotients}) and vanishing of Zariski tangent spaces on their characteristic-zero fibers (Lemma~\ref{lem:zero-tangent}).

\subsection{The universal determinant}
\label{subsec:univ-det}

We return to the notation $k = \Fq$, $U_0$, $U = U_0 \otimes_k \bar{k}$, $\Gamma = \pi_1^{\et}(U)$, and $\bar\rho \colon \Gamma \to \GL_n(\Flb)$ of Section~\ref{subsec:arith-density}. Since $\Gamma$ is profinite and $\bar\rho$ is continuous, the image of $\bar\rho$ is finite, so its matrix entries lie in a finite subfield $\kappa \subset \Flb$. Choose a finite extension $K/\Ql$ inside $\Qlb$ with residue field $\kappa$, ring of integers $\cO$, and uniformizer $\varpi$.

Let $\bar{D} = \det(\bar\rho)$ denote the degree-$n$ determinant on $\kappa[\Gamma]$ associated with $\bar\rho$, i.e., a multiplicative homogeneous polynomial law of degree $n$ in the sense of Chenevier~\cite{Che14}. Since $\ell \neq p$, every finite étale cover $U'$ of $U$ has finite cohomology group $H^1_{\et}(U', \Fl)$, which means that the profinite group $\Gamma$ satisfies Mazur's $\ell$-finiteness condition. By~\cite[Proposition~4.1(1)--(2)]{EK22}, the functor of continuous deformations of $\bar{D}$ to complete Noetherian local $\cO$-algebras with residue field $\kappa$ is representable by a complete Noetherian local $\cO$-algebra $(R, \fm_R)$ with residue field $\kappa$. Writing $D$ for the universal degree-$n$ determinant on $R[\Gamma]$, we expand its characteristic polynomial at $\gamma \in \Gamma$ as
\[
  D(1 + T\gamma) = \sum_{i=0}^n \Lambda_i(\gamma) T^i \qquad (\gamma \in \Gamma).
\]
The complete $\cO$-algebra $R$ is topologically generated over $\cO$ by finitely many elements of the form $\Lambda_i(\gamma) - c_{i,\gamma}$, where $c_{i,\gamma} \in \cO$ lifts the corresponding residual coefficient of $\bar{D}(1 + T\gamma)$. Recall that Amitsur's formula~\cite[Lemma~1.12(ii) and~(1.5)]{Che14} expresses every characteristic coefficient of a finite linear combination of group elements as a universal polynomial in the characteristic coefficients evaluated on finite words in those elements.

Because $R$ is a complete Noetherian local $\cO$-algebra with finite residue field $\kappa$, it is a quotient of a power series ring $\cO[[x_1,\dots,x_t]]$. Since $\cO$ is finite free over $\Zl$, we have $\cO[[x_1,\dots,x_t]] \otimes_{\cO} \Qlb \simeq \Zl[[x_1,\dots,x_t]] \otimes_{\Zl} \Qlb$. Consequently, by~\cite[Propositions~A.2.2.2 and~A.2.2.3]{GL96}, the ring $R \otimes_{\cO} \Qlb$ is Noetherian and Jacobson, and its residue field at every closed point is $\Qlb$. Sending a continuous semisimple representation $\rho \in S_{\bar\rho}$ to the kernel of the homomorphism $R \otimes_{\cO} \Qlb \to \Qlb$ classifying $\det(\rho)$ induces a homeomorphism
\[
  S_{\bar\rho} \xrightarrow{\;\sim\;} \MaxSpec(R \otimes_{\cO} \Qlb)
\]
for the Zariski topology~\cite[Remark~4.2, Proposition~4.3, and~\S5]{EK22}. As explained in Section~\ref{subsec:arith-density}, conjugation by a lift of geometric Frobenius acts on $\Gamma$ while fixing $\bar{D}$, and therefore induces a continuous $\cO$-algebra automorphism $\Phi \colon R \to R$ recovering the Frobenius action on $S_{\bar\rho}$. Since any two lifts of geometric Frobenius differ by an element of $\Gamma$, and inner automorphisms act trivially on determinants, $\Phi$ is independent of the choice of lift.

\subsection{Finiteness of the fixed quotients}
\label{subsec:finiteness-quotients}

For each integer $m \ge 1$, put $I_m(R) = (\Phi^m(a) - a \mid a \in R) \subset R$. In order to apply the finite geometric monodromy theorem~\cite[Theorem~1.1]{Ven} to a putative positive-dimensional family of fixed points, we first record a general arithmetic extension lemma for Frobenius-fixed absolutely irreducible representations over an arbitrary nonarchimedean local field (of either characteristic). We will also reuse this lemma in characteristic zero when invoking weights.

\begin{lemma}
\label{lem:arith-ext}
Let $U_0$ be a smooth geometrically connected variety over $k = \Fq$, set $U = U_0 \otimes_k \bar{k}$ and $\Gamma = \pi_1^{\et}(U)$, and let $V$ be an absolutely irreducible continuous representation of $\Gamma$ over a nonarchimedean local field $F$. Let $\Phi$ act on isomorphism classes of $\Gamma$-representations via conjugation by a lift of geometric Frobenius. If $\Phi^m[V] = [V]$ for some $m \ge 1$, then $V$ extends continuously to $\pi_1^{\et}(U_0 \otimes_k \FF_{q^m})$ after replacing $F$ by a finite extension.
\end{lemma}

\begin{proof}
Choose a lift $\varphi \in \pi_1^{\et}(U_0 \otimes_k \FF_{q^m})$ of geometric $q^m$-Frobenius. Sending $1 \in \widehat{\ZZ}$ to $\varphi$ splits the canonical projection $\pi_1^{\et}(U_0 \otimes_k \FF_{q^m}) \twoheadrightarrow \Gal(\bar{k}/\FF_{q^m}) \simeq \widehat{\ZZ}$, giving a semidirect product decomposition
\[
  \pi_1^{\et}(U_0 \otimes_k \FF_{q^m}) \simeq \Gamma \rtimes \widehat{\ZZ}.
\]
Write $\rho \colon \Gamma \to \GL(V)$ for the given representation. The intertwining condition
\[
  B \rho(\gamma) = \rho(\varphi \gamma \varphi^{-1}) B \qquad (\gamma \in \Gamma)
\]
is a system of homogeneous $F$-linear equations on the finite-dimensional $F$-vector space $\End_F(V)$, so some finite subsystem defines the same solution space. By hypothesis, this linear system admits a nonzero solution over an algebraic closure of $F$, hence also a nonzero solution $B \in \End_F(V)$ over $F$. By irreducibility of $V$ (Schur's lemma), $B$ is invertible.

Choose a finite extension $F'/F$ containing all eigenvalues of $B$. Because $V$ is absolutely irreducible, Burnside's theorem implies that $\rho(\Gamma)$ spans $\End_{F'}(V \otimes_F F')$ and hence contains an $F'$-basis $e_1, \dots, e_r$ of $\End_{F'}(V \otimes_F F')$. For every $j \in \ZZ$, the intertwining relation shows that $\Ad(B)^j(\rho(\gamma)) = \rho(\varphi^j \gamma \varphi^{-j}) \in \rho(\Gamma)$. Since $\rho(\Gamma)$ is compact, the iterates $\{\Ad(B)^j(e_i) \mid j \in \ZZ\}$ remain bounded for both positive and negative $j$. Consequently, the operators $\Ad(B)^j$ ($j \in \ZZ$) are bounded in both directions on $\End_{F'}(V \otimes_F F')$, which forces every eigenvalue of $\Ad(B)$ to have absolute value $1$. As the eigenvalues of $\Ad(B)$ are precisely the pairwise ratios of the eigenvalues of $B$, all eigenvalues of $B$ share a common absolute value. Dividing $B$ by any one of its eigenvalues yields an intertwiner $B_0 \in \GL(V \otimes_F F')$ all of whose eigenvalues belong to $\cO_{F'}^\times$.

In a suitable $F'$-basis of $V \otimes_F F'$, the operator $B_0$ is block diagonal with Jordan blocks of the form $\mu(1 + N)$, where $\mu \in \cO_{F'}^\times$ and $N$ is a standard nilpotent Jordan block (strictly upper triangular with entries in $\{0,1\}$). For a block of size $r$ and every integer $j \in \ZZ$, the binomial expansion gives
\[
  \bigl(\mu(1 + N)\bigr)^j = \mu^j \sum_{a=0}^{r-1} \binom{j}{a} N^a.
\]
Because the generalized binomial coefficients $\binom{j}{a}$ are integers for all $j \in \ZZ$ (including $j < 0$), their images lie in $\cO_{F'}$ regardless of whether $\operatorname{char}(F')$ is $0$ or positive. Hence every power $B_0^j$ ($j \in \ZZ$) lies in a fixed conjugate of $\GL_{\dim V}(\cO_{F'})$, which is compact and profinite. The closure $\overline{\langle B_0 \rangle}$ is therefore a profinite group, so the homomorphism $\ZZ \to \GL(V \otimes_F F')$, $j \mapsto B_0^j$, extends uniquely to a continuous homomorphism $\widehat{\ZZ} \to \GL(V \otimes_F F')$, $z \mapsto B_0^z$. Since the intertwining relation $B_0^j \rho(\gamma) B_0^{-j} = \rho(\varphi^j \gamma \varphi^{-j})$ holds for all $j \in \ZZ$ and both sides are continuous in $j$, it extends by density of $\ZZ \subset \widehat{\ZZ}$ to all $z \in \widehat{\ZZ}$. The formula $(\gamma, z) \mapsto \rho(\gamma) B_0^z$ therefore defines the desired continuous extension of $V \otimes_F F'$ to $\pi_1^{\et}(U_0 \otimes_k \FF_{q^m})$.
\end{proof}

\begin{lemma}
\label{lem:finite-quotients}
For every integer $m \ge 1$, the quotient $R/I_m(R)$ is finite over $\cO$.
\end{lemma}

\begin{proof}
Suppose for contradiction that the special fiber $R/(I_m(R), \varpi)$ has positive Krull dimension. Choose a prime ideal of $R/(I_m(R), \varpi)$ whose quotient has Krull dimension $1$, and let $S$ be the normalization of this one-dimensional complete local domain in its fraction field. Because $R/(I_m(R), \varpi)$ is a complete Noetherian local ring, it is excellent, so $S$ is finite over this prime quotient and hence complete. Moreover, a finite algebra over a henselian local ring decomposes as a finite product of local rings; since $S$ is a domain, $S$ is local. Thus $S$ is a one-dimensional complete normal local domain—that is, a complete discrete valuation ring—of equal characteristic $\ell$, with residue field $\kappa'$ finite over $\kappa$. By Cohen's structure theorem, we may identify $S \simeq \kappa'[[u]]$. Pushing forward the universal determinant along $R \twoheadrightarrow R/(I_m(R),\varpi) \to \kappa'[[u]]$ produces a continuous degree-$n$ determinant $D$ of $\Gamma$ over $\kappa'[[u]]$ which is fixed by $\Phi^m$. This determinant is nonconstant (i.e., its characteristic coefficients do not all lie in $\kappa'$): otherwise, since $R$ is topologically generated over $\cO$ by translates $\Lambda_i(\gamma) - c_{i,\gamma} \in \fm_R$, every such generator would map into $\kappa' \cap u\kappa'[[u]] = \{0\}$, forcing the one-dimensional prime quotient to be a field, a contradiction.

\medskip
\noindent\emph{Step 1: Continuity of the realization.}
Set $\Omega = \overline{\kappa'((u))}$. By Chenevier's theorem~\cite[Theorem~2.12]{Che14}, the determinant $D$ over $\Omega$ is realized by a semisimple representation
\[
  \rho = \bigoplus_i \rho_i^{\oplus m_i} \colon \Gamma \longrightarrow \GL_n(\Omega),
\]
where the $\rho_i$ are pairwise nonisomorphic absolutely irreducible representations of dimensions $n_i = \dim \rho_i$ with multiplicities $m_i \ge 1$. By the Wedderburn--Burnside simultaneous density theorem, the $\Omega$-algebra homomorphism
\[
  \Omega[\Gamma] \longrightarrow \prod_i M_{n_i}(\Omega)
\]
is surjective. For each index $i$ and each standard matrix unit $E_{ab} \in M_{n_i}(\Omega)$, pick a preimage $v = \sum_t c_t \gamma_t \in \Omega[\Gamma]$ whose image is $E_{ab}$ in the $i$-th block and $0$ in all other blocks. For any $\gamma \in \Gamma$, the element $v\gamma$ acts on the $i$-th block via the matrix $E_{ab}\rho_i(\gamma)$ (which has rank at most $1$ and trace $(\rho_i(\gamma))_{ba}$) and acts as $0$ on all other blocks. The rank-one determinant identity therefore yields
\[
  D(1 + X v\gamma) = \bigl(1 + X (\rho_i(\gamma))_{ba}\bigr)^{m_i} \qquad (\gamma \in \Gamma).
\]
Since there are only finitely many indices $i, a, b$, all the scalars $c_t \in \Omega$ appearing in the chosen preimages $v$ lie in a single finite field extension $F / \kappa'((u))$. By Amitsur's formula~\cite[Lemma~1.12(ii) and~(1.5)]{Che14}, each coefficient of $X^k$ on the left-hand side is a polynomial over $F$ in the continuous characteristic coefficients of $D$ evaluated on finitely many words formed from $\gamma$ and the fixed elements $\gamma_t$. Hence every coefficient of $D(1 + X v\gamma)$ is a continuous $F$-valued function of $\gamma \in \Gamma$.

Now factor each multiplicity as $m_i = e_i q_i$, where $e_i = \ell^{v_\ell(m_i)}$ and $\ell \nmid q_i$. In characteristic $\ell$, we have
\[
  (1 + X c)^{m_i} = \bigl(1 + X^{e_i} c^{e_i}\bigr)^{q_i},
\]
so the coefficient of $X^{e_i}$ in $D(1 + X v\gamma)$ is precisely $q_i \bigl((\rho_i(\gamma))_{ba}\bigr)^{e_i}$, with $q_i \in \Fl^\times$. Consequently, $\gamma \mapsto \bigl((\rho_i(\gamma))_{ba}\bigr)^{e_i}$ is a continuous $F$-valued function on $\Gamma$. Set $e = \max_i e_i$, so that every $e_i$ divides $e$. As $F$ is a finite extension of $\kappa'((u))$, we may write $F \simeq \kappa_F((t))$ with $\kappa_F$ finite, and form the finite purely inseparable extension $L_0 = F^{1/e} \simeq \kappa_F((t^{1/e}))$. In characteristic $\ell$, the Frobenius power is additive, so $(x^{1/e_i} - y^{1/e_i})^{e_i} = x - y$ and hence $|x^{1/e_i} - y^{1/e_i}| = |x - y|^{1/e_i}$ for the unique normalized absolute value on $L_0$. Thus extracting the unique $e_i$-th root in $L_0$ is continuous, which proves that every $\rho_i$ takes values in $\GL_{n_i}(L_0)$ and is continuous on $\Gamma$.

\medskip
\noindent\emph{Step 2: Finite geometric image.}
Because $D$ is fixed by $\Phi^m$, the uniqueness of the semisimple realization $\rho$ implies that $\Phi^m$ permutes the isomorphism classes $[\rho_i]$ while preserving their multiplicities. Choose a positive multiple $m'$ of $m$ such that $\Phi^{m'}$ fixes each class $[\rho_i]$ individually, and set $U_1 = U_0 \otimes_k \FF_{q^{m'}}$. Applying Lemma~\ref{lem:arith-ext} to each $\rho_i$, we extend all $\rho_i$ simultaneously to continuous representations of $\pi_1^{\et}(U_1)$ over a common finite extension $L_1 / L_0$.

The variety $U_1$ over $\FF_{q^{m'}}$ is smooth and geometrically connected, hence normal and integral, and the nonarchimedean local field $L_1$ is a finite extension of $\Fl((u))$. By de Jong's finite geometric monodromy theorem~\cite[Theorem~1.1]{Ven}, the geometric image $\rho_i(\Gamma)$ is finite for every $i$. (Note that we only invoke~\cite[Theorem~1.1]{Ven} in ranks at most $n$ for arithmetic representations whose geometric restrictions are absolutely irreducible.)

Consequently, for every $\gamma \in \Gamma$, the image $\rho(\gamma)$ has finite order, so every eigenvalue of $\rho(\gamma)$ in $\Omega$ is a root of unity and therefore belongs to $\Flb$. (This holds equally when the order of $\rho(\gamma)$ is divisible by $\ell$, since $\lambda^N = 1$ in $\Omega$ implies $\lambda \in \Flb$.) All coefficients of the characteristic polynomial $D(1 + X\gamma)$ are elementary symmetric functions of these eigenvalues and hence lie in $\kappa'[[u]] \cap \Flb = \kappa'$, contradicting the nonconstancy of $D$.

We conclude that $R/(I_m(R), \varpi)$ is zero-dimensional, i.e., Artinian. Since $R/I_m(R)$ is a complete Noetherian local $\cO$-algebra whose quotient by $\varpi$ is finite over $\kappa$, its maximal-ideal and $\varpi$-adic topologies coincide, and lifting a finite $\kappa$-basis of $R/(I_m(R), \varpi)$ proves by completeness that $R/I_m(R)$ is finite over $\cO$.
\end{proof}

\subsection{Tangent vectors at semisimple points}
\label{subsec:tangent-vectors}

We next establish that the characteristic-zero fiber of every fixed-point quotient is reduced, by showing that every geometric point has trivial Zariski tangent space.

\begin{lemma}
\label{lem:zero-tangent}
For every integer $m \ge 1$, every geometric point of $(R/I_m(R))[1/\ell]$ has zero Zariski tangent space.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:finite-quotients}, the generic fiber $(R/I_m(R))[1/\ell]$ is a finite $K$-algebra, so it suffices to check that every $\Qlb$-point has vanishing Zariski tangent space. Such a point together with a tangent vector is defined over some finite extension $L/K$ and corresponds to a $K$-algebra homomorphism
\[
  \theta \colon (R/I_m(R))[1/\ell] \longrightarrow L[\epsilon]/(\epsilon^2).
\]
Write $D_\epsilon$ for the pushforward of the universal determinant along $\theta$, let $D_0$ be its reduction modulo $\epsilon$ (valued in $L$), and write
\[
  T = T_0 + \epsilon t \colon L[\Gamma] \longrightarrow L[\epsilon]/(\epsilon^2)
\]
for the trace of $D_\epsilon$, which is invariant under $\Phi^m$. Because $R/I_m(R)$ is finite over $\cO$, its maximal-ideal topology and $\varpi$-adic topology coincide, and $\theta$ maps the finite $\cO$-module $R/I_m(R)$ into a bounded $\cO$-submodule of $L[\epsilon]/(\epsilon^2)$. Therefore $\theta$ is continuous on $R/I_m(R)$, and consequently $t \colon \Gamma \to L$ is continuous.

By~\cite[Theorem~2.12]{Che14} and the matrix-unit continuity argument in Step~1 of Lemma~\ref{lem:finite-quotients}, after replacing $L$ by a finite extension we may realize $D_0$ by a semisimple representation
\[
  \rho_0 = \bigoplus_i V_i^{\oplus m_i}
\]
over $L$, where the $V_i$ are continuous, absolutely irreducible, and pairwise nonisomorphic. (In characteristic zero the continuity extraction is even simpler: taking the coefficient of $X$ in $D_0(1 + X v\gamma) = (1 + X (\rho_i(\gamma))_{ba})^{m_i}$ directly recovers $m_i (\rho_i(\gamma))_{ba}$, and $m_i$ is invertible in $L$.)

Choose a positive multiple $m'$ of $m$ such that $\Phi^{m'}$ fixes each isomorphism class $[V_i]$ and the base-changed variety $U_1 = U_0 \otimes_k \FF_{q^{m'}}$ possesses an $\FF_{q^{m'}}$-rational point $x_0$. Let $\varphi = \Fr_{x_0} \in \pi_1^{\et}(U_1)$ be a geometric Frobenius element at $x_0$. After enlarging $L$ finitely, Lemma~\ref{lem:arith-ext} extends each $V_i$ continuously to $\pi_1^{\et}(U_1)$. By Deligne's theorem~\cite[Proposition~1.3.4]{Del80}, $\det(V_i)$ has finite geometric image. Enlarging $L$ once more, twist each $V_i$ by the unramified character of $\pi_1^{\et}(U_1)$ sending $\varphi$ to a $(\dim V_i)$-th root of $\det(\varphi \mid V_i)^{-1}$. Since $\det(V_i)$ is continuous on the profinite group $\pi_1^{\et}(U_1)$, the value $\det(\varphi \mid V_i)$ is a unit in $\cO_L^\times$, so its $(\dim V_i)$-th root is again a unit and defines a continuous unramified character. This twist leaves $V_i|_\Gamma$ unchanged while making the arithmetic determinant of $V_i$ of finite order. By~\cite[Corollary~4.5 and Appendix~B]{EK12}, the twisted representation—which we continue to denote by $V_i$—is pure of weight $0$ on $U_1$. Write $B_i \in \GL_L(V_i)$ for the action of $\varphi$ on $V_i$.

Introduce the split semisimple $L$-algebra and kernel
\[
  B = \prod_i \End_L(V_i), \qquad I = \ker\bigl(L[\Gamma] \longrightarrow B\bigr).
\]
By simultaneous density, the natural map $L[\Gamma] \to B$ is surjective. Moreover, $I = \ker(D_0)$: indeed, $D_0$ factors through $B$, and the trace pairing on $B$ given by
\[
  (u, v) \longmapsto T_0(uv) = \sum_i m_i \tr(u_i v_i)
\]
is nondegenerate because $\operatorname{char}(L) = 0$ and every $m_i \neq 0$. Let $Q_\epsilon$ be the Cayley--Hamilton quotient of $(L[\epsilon]/(\epsilon^2))[\Gamma]$ associated with $D_\epsilon$. By~\cite[Lemma~1.21]{Che14}, the trace $T$ descends to $Q_\epsilon$. Every element in the image of $I$ inside $Q_\epsilon / \epsilon Q_\epsilon$ satisfies $X^n = 0$ (since its characteristic polynomial modulo $\epsilon$ is $X^n$ as $I = \ker(D_0)$). Because $\operatorname{char}(L) = 0$, the Nagata--Higman theorem implies that this nil ideal of bounded index $n$ is nilpotent of some index $N \ge 1$. Consequently $I^N$ maps into $\epsilon Q_\epsilon$, so $I^{2N}$ maps into $\epsilon^2 Q_\epsilon = 0$ in $Q_\epsilon$. In particular, $t(I^{2N}) = 0$, just as in~\cite[Lemma~2.26]{Che14}.

\medskip
\noindent\emph{The first graded piece.}
Consider $W = I/I^2$ with its natural $B$-bimodule structure inherited from $L[\Gamma]/I \simeq B$. Because $B \simeq \prod_i M_{\dim V_i}(L)$ is a split semisimple (hence separable) $L$-algebra, $B$ is projective as a $(B \otimes_L B^{\op})$-module. Therefore the Hochschild cohomology groups $\HH^i_L(B, W) = \Ext^i_{B \otimes_L B^{\op}}(B, W)$ vanish for all $i > 0$, without any finite-dimensionality assumption on $W$. In degree $i = 2$, the vanishing $\HH^2_L(B, W) = 0$ guarantees that the square-zero algebra extension
\[
  0 \longrightarrow W \longrightarrow L[\Gamma]/I^2 \longrightarrow B \longrightarrow 0
\]
admits an $L$-algebra section $\bar{s} \colon B \to L[\Gamma]/I^2$. Choose an $L$-linear lift $s \colon B \to L[\Gamma]$ of $\bar{s}$, and for $\gamma \in \Gamma$ write $b_\gamma \in B$ for its image in $B$.

Define $D \subset W^* = \Hom_L(W, L)$ to be the subspace of $L$-linear functionals $v \colon W \to L$ such that, for every $a, b \in B$, the function
\[
  \Gamma \longrightarrow L, \qquad \gamma \longmapsto v\bigl(s(a)(\gamma - s(b_\gamma)) s(b) \bmod I^2\bigr)
\]
is continuous. Note that $D$ is independent of both $s$ and $\bar{s}$: changing the lift $s$ of $\bar{s}$ alters $s(a)$ and $s(b_\gamma)$ by elements of $I^2$ and leaves the class modulo $I^2$ untouched, while replacing $\bar{s}$ by another algebra section $\bar{s}'$ replaces $\gamma - \bar{s}(b_\gamma)$ by $\gamma - \bar{s}'(b_\gamma) = (\gamma - \bar{s}(b_\gamma)) + (\bar{s} - \bar{s}')(b_\gamma)$, which adds to each test function a linear function of $b_\gamma$ on the finite-dimensional space $B$, automatically continuous in $\gamma$.

Conjugation by $\varphi$ on $\Gamma$ preserves $I$ and induces conjugation by the tuple $(B_i)_i$ on $B$. We denote all of these actions, as well as the induced action on $W = I/I^2$, by $\varphi$. For any $v \in D$, its contragredient $(\varphi v)(x) \coloneqq v(\varphi^{-1} x)$ again belongs to $D$, because changing the section to $\varphi \bar{s} \varphi^{-1}$ does not alter $D$.

Now set $M = (B \otimes_L B)^* = \Hom_L(B \otimes_L B, L)$. We endow $M$ with a $B$-bimodule structure and actions of $\Gamma$ and $\varphi$ by the formulas
\begin{align*}
  (a f b)(c, d) &= f(ca, bd), \\
  (\gamma \cdot f)(c, d) &= (b_\gamma f b_\gamma^{-1})(c, d) = f(c b_\gamma, b_\gamma^{-1} d), \\
  (\varphi_M f)(c, d) &= f(\varphi^{-1} c, \varphi^{-1} d)
\end{align*}
for $a, b, c, d \in B$, $f \in M$, and $\gamma \in \Gamma$. Since the matrices $B_i$ come from continuous representations of $\pi_1^{\et}(U_1)$ and $\varphi$ splits the constant-field quotient, these actions assemble into a continuous representation of $\pi_1^{\et}(U_1)$ on the finite-dimensional $L$-vector space $M$.

We construct a $\varphi$-equivariant $L$-linear injection
\[
  D \hookrightarrow H^1_{\cont}(\Gamma, M).
\]
Given $v \in D$, define $\tilde{v} \colon W \to M$ by $\tilde{v}(x)(c, d) = v(c x d)$ for $x \in W$ and $c, d \in B$. A direct check gives $\tilde{v}(a x b)(c, d) = v(c a x b d) = (a \tilde{v}(x) b)(c, d)$, so $\tilde{v}$ is a homomorphism of $B$-bimodules. For $z \in L[\Gamma]$, denote its image in $B$ by $\bar{z}$. Because $W = I/I^2$ is square-zero in $L[\Gamma]/I^2$, the assignment $z \mapsto z - \bar{s}(\bar{z}) \bmod I^2$ is an $L$-linear derivation $L[\Gamma] \to W$: indeed,
\[
  z_1 z_2 - \bar{s}(\bar{z}_1 \bar{z}_2)
  = \bigl(z_1 - \bar{s}(\bar{z}_1)\bigr) z_2 + \bar{s}(\bar{z}_1)\bigl(z_2 - \bar{s}(\bar{z}_2)\bigr)
  \equiv \bigl(z_1 - \bar{s}(\bar{z}_1)\bigr)\bar{z}_2 + \bar{z}_1\bigl(z_2 - \bar{s}(\bar{z}_2)\bigr) \pmod{I^2}.
\]
Composing this derivation with the $B$-bimodule map $\tilde{v}$ yields a derivation $d_v \colon L[\Gamma] \to M$, satisfying $d_v(z_1 z_2) = d_v(z_1)\bar{z}_2 + \bar{z}_1 d_v(z_2)$. Defining $z_v \colon \Gamma \to M$ by $z_v(\gamma) = d_v(\gamma) b_\gamma^{-1}$, we verify the $1$-cocycle identity:
\[
  z_v(\gamma\gamma')
  = d_v(\gamma\gamma') b_{\gamma'}^{-1} b_\gamma^{-1}
  = d_v(\gamma) b_\gamma^{-1} + b_\gamma \bigl(d_v(\gamma') b_{\gamma'}^{-1}\bigr) b_\gamma^{-1}
  = z_v(\gamma) + \gamma \cdot z_v(\gamma').
\]
To check continuity of $z_v \colon \Gamma \to M$, evaluate on basis pairs $(c, d) \in B \times B$:
\[
  z_v(\gamma)(c, d) = \tilde{v}\bigl(\gamma - \bar{s}(b_\gamma)\bigr)(c, b_\gamma^{-1} d)
  = v\bigl(s(c)(\gamma - s(b_\gamma)) s(b_\gamma^{-1} d) \bmod I^2\bigr).
\]
Expanding $b_\gamma^{-1} d$ in a fixed $L$-basis of $B$ with coefficients that vary continuously in $\gamma$, the defining continuity tests for $v \in D$ show that $z_v$ is continuous.

To verify injectivity of $v \mapsto [z_v]$, suppose that $z_v$ is a coboundary, so $z_v(\gamma) = b_\gamma u b_\gamma^{-1} - u$ for some $u \in M$ and all $\gamma \in \Gamma$. Multiplying on the right by $b_\gamma$ gives $d_v(\gamma) = b_\gamma u - u b_\gamma$, and by $L$-linearity we obtain $d_v(z) = \bar{z} u - u \bar{z}$ for all $z \in L[\Gamma]$. Restricting to $z \in I$ (where $\bar{z} = 0$) gives $0 = d_v(z) = \tilde{v}(z \bmod I^2)$. Evaluating at $(c, d) = (1, 1)$ yields $v(x) = \tilde{v}(x)(1, 1) = 0$ for all $x \in W$, so $v = 0$.

To verify $\varphi$-equivariance on cohomology, observe that the transported cocycle $(\varphi z_v)(\gamma) \coloneqq \varphi_M\bigl(z_v(\varphi^{-1}\gamma)\bigr)$ satisfies
\[
  (\varphi z_v)(\gamma)(c, d)
  = v\bigl((\varphi^{-1} c) \bigl(\varphi^{-1}\gamma - \bar{s}(\varphi^{-1} b_\gamma)\bigr) (\varphi^{-1}(b_\gamma^{-1} d))\bigr)
  = (\varphi v)\bigl(c (\gamma - \bar{s}'(b_\gamma)) b_\gamma^{-1} d\bigr),
\]
so $\varphi z_v$ is precisely the cocycle associated with $\varphi v$ using the conjugated algebra section $\bar{s}' = \varphi \bar{s} \varphi^{-1} \colon B \to L[\Gamma]/I^2$. The difference $\bar{s}' - \bar{s} \colon B \to W$ is an $L$-linear derivation of $B$ into $W$. By the vanishing $\HH^1_L(B, W) = 0$, every such derivation is inner: there exists $w \in W$ such that $(\bar{s}' - \bar{s})(a) = aw - wa$ for all $a \in B$. Setting $u = \widetilde{\varphi v}(w) \in M$, we compute
\[
  (z_{\varphi v} - \varphi z_v)(\gamma)
  = \widetilde{\varphi v}\bigl((\bar{s}' - \bar{s})(b_\gamma)\bigr) b_\gamma^{-1}
  = (b_\gamma u - u b_\gamma) b_\gamma^{-1}
  = b_\gamma u b_\gamma^{-1} - u,
\]
which is a coboundary. Hence $D \hookrightarrow H^1_{\cont}(\Gamma, M)$ is $\varphi$-equivariant.

We now determine the weight of $M$ as an arithmetic representation of $\pi_1^{\et}(U_1)$. Under the trace duality on $B = \prod_i \End_L(V_i)$, a pure tensor on the $(i, j)$-block of $M = (B \otimes_L B)^*$ is represented by a pair $(P, Q) \in \End_L(V_i) \times \End_L(V_j)$ via $f(c, d) = \tr(P c_i)\tr(Q d_j)$. A direct calculation using cyclicity of trace shows that $\gamma \cdot f$ corresponds to $(b_{\gamma,i} P, Q b_{\gamma,j}^{-1})$, while $\varphi_M f$ corresponds to $(B_i P B_i^{-1}, B_j Q B_j^{-1})$. Using $\End_L(V_i) \simeq V_i \otimes_L V_i^\vee$ and rearranging tensor factors yields an isomorphism of representations of $\pi_1^{\et}(U_1)$,
\[
  M \simeq \bigoplus_{i,j} (V_i \otimes_L V_j^\vee) \otimes_L (V_i^\vee \otimes_L V_j)_{\const},
\]
where the factor $(V_i^\vee \otimes_L V_j)_{\const}$ is geometrically constant (trivial on $\Gamma$) with $\varphi$ acting by $(B_i^{-1})^t \otimes B_j$. Because the point $x_0$ is rational over $\FF_{q^{m'}}$ and each $V_i$ is pure of weight $0$ on $U_1$, all eigenvalues of each $B_i$ have weight $0$ relative to $\FF_{q^{m'}}$. It follows that the constant factors $(V_i^\vee \otimes_L V_j)_{\const}$ are pure of weight $0$, and therefore $M$ is pure of weight $0$ on $U_1$.

Next we compare continuous group cohomology with étale cohomology: there is a $\varphi$-equivariant isomorphism $H^1_{\et}(U, M) \simeq H^1_{\cont}(\Gamma, M)$. Indeed, fixing a $\pi_1^{\et}(U_1)$-stable $\cO_L$-lattice $M_0 \subset M$, for every finite quotient $M_0 / \varpi_L^r M_0$ the comparison $H^1_{\et}(U, M_0 / \varpi_L^r M_0) \simeq H^1_{\cont}(\Gamma, M_0 / \varpi_L^r M_0)$ holds Frobenius-equivariantly by classifying torsors. At finite levels, the reduction maps on continuous $M_0$-cochains are surjective (since a locally constant function on $\Gamma^a$ takes only finitely many values, each of which lifts). Because the finite invariant groups $(M_0/\varpi_L^r M_0)^\Gamma$ satisfy the Mittag-Leffler condition, their $\varprojlimone$ vanishes, and the isomorphism passes to the inverse limit $H^1_{\et}(U, M_0) \simeq H^1_{\cont}(\Gamma, M_0)$. Since $\Gamma^a$ is compact, every continuous $M$-valued cochain has bounded image and therefore lands in $\varpi_L^{-r} M_0$ for some $r$; inverting $\ell$ thus yields $H^1_{\et}(U, M) \simeq H^1_{\cont}(\Gamma, M)$.

Set $d_U = \dim U$. If $d_U = 0$, then $U = \Spec \bar{k}$ and $H^1_{\et}(U, M) = 0$. If $d_U \ge 1$, Poincar\'e duality on the smooth variety $U$ gives a Frobenius-equivariant isomorphism
\[
  H^1_{\et}(U, M) \simeq H^{2d_U - 1}_c\bigl(U, M^\vee(d_U)\bigr)^\vee.
\]
Since $M^\vee(d_U)$ is pure of weight $-2d_U$, Deligne's theorem~\cite[Corollaires~3.3.4--3.3.5]{Del80} implies that $H^{2d_U - 1}_c(U, M^\vee(d_U))$ is finite-dimensional and mixed of weights at most $(2d_U - 1) - 2d_U = -1$. Dualizing, $H^1_{\et}(U, M)$ is finite-dimensional and mixed of weights at least $1$. The same holds for its $\varphi$-stable subspace $D$.

\medskip
\noindent\emph{Vanishing of $t$.}
We first prove that $t(I) = 0$. Suppose to the contrary that $t(I) \neq 0$. Since $t(I^{2N}) = 0$, there is a largest integer $j \ge 1$ such that $t(I^j) \neq 0$. Consider the $j$-linear form
\[
  (x_1, \dots, x_j) \longmapsto t(x_1 \cdots x_j) \qquad (x_1, \dots, x_j \in I).
\]
Whenever any argument $x_r$ belongs to $I^2$, the product $x_1 \cdots x_j$ lies in $I^{j+1}$, on which $t$ vanishes by maximality of $j$. Hence this map descends to a nonzero $j$-linear form $\Psi \colon W^{\times j} \to L$.

We claim that every one-variable contraction of $\Psi$ (fixing $j - 1$ arguments $w_1, \dots, \widehat{w}_r, \dots, w_j \in W$ and viewing the remaining slot as a functional on $W$) belongs to $D$. Indeed, lift the fixed $j - 1$ arguments to elements $x_1, \dots, \widehat{x}_r, \dots, x_j \in I \subset L[\Gamma]$. For any $a, b \in B$, the fixed elements $x_k$, $s(a)$, and $s(b)$ are finite $L$-linear combinations of group elements. Expanding $x_1 \cdots s(a) (\gamma - s(b_\gamma)) s(b) \cdots x_j$ produces a finite linear combination of group elements depending continuously on $\gamma$ (via $\gamma$ itself and via the continuous coordinates of $b_\gamma$ in a finite basis of $B$). Since $t \colon \Gamma \to L$ is continuous, the contracted test function is continuous on $\Gamma$, proving the claim.

Set $D^\perp = \bigcap_{v \in D} \ker(v) \subset W$. Because every one-variable contraction of $\Psi$ belongs to $D$, $\Psi$ vanishes whenever any argument lies in $D^\perp$ and hence factors through a nonzero $j$-linear form on $(W / D^\perp)^j$. The canonical evaluation map $W / D^\perp \to D^*$ is injective by definition of $D^\perp$, and is surjective because $D$ is finite-dimensional and no nonzero element of $D$ vanishes on $W$ (equivalently, its dual $D \hookrightarrow (W/D^\perp)^*$ is injective). Thus $W / D^\perp \xrightarrow{\sim} D^*$ is an isomorphism, and $\Psi$ defines a nonzero element of $((D^*)^{\otimes j})^* \simeq D^{\otimes j}$. Because $t$ is invariant under $\Phi^{m'}$ (which acts on $\Gamma$ by conjugation by $\varphi$) and under inner conjugation, this element of $D^{\otimes j}$ is fixed by $\varphi$. However, since $D$ has weights at least $1$, the tensor power $D^{\otimes j}$ has weights at least $j \ge 1$ and cannot contain a nonzero $\varphi$-invariant vector. This contradiction establishes that $t(I) = 0$.

It remains to show that $t$ vanishes on all of $L[\Gamma]$. Let $e \in L[\Gamma]$ be any lift of an idempotent in $B$. Then $e^k - e \in I$ for every $k \ge 1$, so $t(I) = 0$ and $T_0(I) = 0$ imply $T(e^k) = T(e)$ for all $k \ge 1$. Moreover, $r \coloneqq T_0(e) \in \ZZ_{\ge 0}$ is a nonnegative integer (the sum of $m_i$ times the rank of the $i$-th block of the idempotent). By the characteristic-zero trace-determinant identity~\cite[Example~1.11(ii) and~(1.3)]{Che14}, we have in $(L[\epsilon]/(\epsilon^2))[[X]]$:
\begin{align*}
  D_\epsilon(1 + Xe)
  &= \exp\!\left(\sum_{k \ge 1} \frac{(-1)^{k-1}}{k} T(e^k) X^k\right) \\
  &= \exp\!\bigl((r + \epsilon t(e)) \log(1 + X)\bigr)
  = (1 + X)^r \bigl(1 + \epsilon\, t(e) \log(1 + X)\bigr).
\end{align*}
Since $D_\epsilon$ is a degree-$n$ determinant, $D_\epsilon(1 + Xe)$ is a polynomial in $X$ of degree at most $n$, so the coefficient of $\epsilon$, namely $t(e) (1 + X)^r \log(1 + X)$, must be a polynomial in $X$. Differentiating this expression $r + 1$ times with respect to $X$ yields $t(e)\, r! / (1 + X)$, which is a polynomial only if $t(e) = 0$.

In each matrix block $M_{d_i}(L)$ of $B$, the idempotents $E_{aa}$ ($1 \le a \le d_i$) and $E_{aa} + E_{ab}$ ($a \neq b$) span the entire block over $L$. Lifting these idempotents to $L[\Gamma]$ and combining with $t(I) = 0$ shows that $t = 0$ on all of $L[\Gamma]$. By Newton's identities in characteristic zero, every characteristic coefficient $\Lambda_i(\gamma)$ of $D_\epsilon$ is a universal polynomial in $T(\gamma), T(\gamma^2), \dots, T(\gamma^i)$, and therefore has vanishing $\epsilon$-part. Since $R$ is topologically generated over $\cO$ by translates of the $\Lambda_i(\gamma)$ and $\theta$ is continuous, $\theta$ factors through $L \subset L[\epsilon]/(\epsilon^2)$, proving that the tangent vector vanishes.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:arith-density}}
\label{subsec:proof-thm-1.1}

We now assemble Theorem~\ref{thm:fixed-point-est} and Lemmas~\ref{lem:finite-quotients}--\ref{lem:zero-tangent} to prove Theorem~\ref{thm:arith-density}.

\begin{proof}[Proof of Theorem~\ref{thm:arith-density}]
For every integer $b \ge 1$, Lemma~\ref{lem:finite-quotients} shows that $R/I_b(R)$ is finite over $\cO$. By Lemma~\ref{lem:zero-tangent}, every local factor of the finite geometric generic fiber $(R/I_b(R)) \otimes_{\cO} \Qlb$ has vanishing cotangent space, so its maximal ideal is zero by Nakayama's lemma. Hence $(R/I_b(R))[1/\ell]$ is a finite reduced $K$-algebra, i.e., a finite product of finite separable field extensions of $K$.

Let $W \subset S_{\bar\rho}$ be a Zariski closed subset with $\Phi^b(W) = W$, and let $Z$ be an irreducible component of $W$. Since $\Phi^b$ permutes the finitely many irreducible components of $W$, $Z$ is $\Phi$-periodic. Choose a positive integer $m_0 \ge 1$ divisible both by a period of $Z$ under $\Phi$ and by the order of the automorphism induced by $\Phi$ on the finite $\kappa$-vector space $\fm_R / \fm_R^2$. Fix any multiple $m$ of $m_0$. Every nonempty Zariski open subset $V \subset Z$ contains a nonempty principal open subset $D(h) \subset Z$, which we now fix.

Under the identification $S_{\bar\rho} \simeq \MaxSpec(R \otimes_{\cO} \Qlb)$, let $\fq \subset R \otimes_{\cO} \Qlb$ be the prime ideal defining the irreducible closed subset $Z$. Choose a finite extension $K_1 / K$ inside $\Qlb$ over which both a representative of $h$ (modulo $\fq$) and finitely many generators of $\fq$ are defined, and write $\cO_1$, $\varpi_1$, $\kappa_1$ for the ring of integers, uniformizer, and residue field of $K_1$. Set $R' = R \otimes_{\cO} \cO_1$, let $\fq' \subset R'$ be the preimage of $\fq$ under the canonical map $R' \to R \otimes_{\cO} \Qlb$, and define $A = R'/\fq'$.

Because $\cO_1$ is finite over $\cO$, the ring $R'$ is finite over $R$. Its closed fiber modulo $\fm_R$ is $\cO_1 / \varpi \cO_1$, which is local with residue field $\kappa_1$. Thus $R'$ is a complete Noetherian local $\cO_1$-algebra with maximal ideal $\fm_R R' + \varpi_1 R'$ and residue field $\kappa_1$. Since $\fq'$ is the preimage of a prime ideal of $R \otimes_{\cO} \Qlb$, the quotient $A = R'/\fq'$ is a complete Noetherian local domain with residue field $\kappa_1$ and $\varpi_1 \neq 0$ in $A$. Clearing scalar denominators in the chosen $K_1$-generators of $\fq$ shows that they lie in $\fq'$, so $\fq' \cdot (R \otimes_{\cO} \Qlb) = \fq$. Therefore
\[
  Z = \MaxSpec(A \otimes_{\cO_1} \Qlb).
\]

Set $d = \dim A - 1 = \dim(A/\varpi_1 A)$. We first check that $\dim Z = d$. Lifting a system of parameters of $A/\varpi_1 A$ to $A$ defines a finite injection $\cO_1[[Y_1,\dots,Y_d]] \hookrightarrow A$ by completeness and equality of Krull dimensions (as in Section~\ref{subsec:simul-proj}). After inverting $\varpi_1$, the ring $\cO_1[[Y_1,\dots,Y_d]][1/\varpi_1]$ has Krull dimension $d$: the chain of prime ideals $(0) \subsetneq (Y_1) \subsetneq \cdots \subsetneq (Y_1,\dots,Y_d)$ survives localization and has length $d$, while no chain of length $d + 1$ can survive because every such chain in the $(d+1)$-dimensional local ring $\cO_1[[Y_1,\dots,Y_d]]$ must terminate at the maximal ideal $(\varpi_1, Y_1, \dots, Y_d)$, which contains $\varpi_1$. Because $\cO_1[[Y_1,\dots,Y_d]][1/\varpi_1] \hookrightarrow A[1/\varpi_1]$ is a finite integral extension, it preserves Krull dimension, giving $\dim A[1/\varpi_1] = d$. Likewise, the base change $A[1/\varpi_1] \to A \otimes_{\cO_1} \Qlb$ is integral and faithfully flat, so $\dim(A \otimes_{\cO_1} \Qlb) = d$. Since $A \otimes_{\cO_1} \Qlb$ is a quotient of the Jacobson ring $R \otimes_{\cO} \Qlb$, it is itself Jacobson, and its maximal spectrum has the same dimension as its prime spectrum; hence $\dim Z = d$.

Because $R \otimes_{\cO} \Qlb$ is Jacobson and $\Phi^m$ preserves $Z = V(\fq)$, the automorphism $\Phi^m$ preserves the radical ideal $\fq$, hence also its preimage $\fq' \subset R'$. Consequently $\Phi^m$ induces a continuous $\cO_1$-algebra automorphism $\sigma$ of $A$. Since $\fm_A$ is generated by the images of $\fm_R$ and $\varpi_1$, while $\Phi^m$ acts trivially on $\fm_R / \fm_R^2$ (as $m_0 \mid m$) and fixes $\varpi_1$, the automorphism $\sigma$ acts trivially on $\fm_A / \fm_A^2$. For every integer $j \ge 1$, forming $I_j(A) = (\sigma^j(a) - a \mid a \in A)$, the surjection $R' \twoheadrightarrow A$ induces a surjection
\[
  (R / I_{mj}(R)) \otimes_{\cO} \cO_1 \twoheadrightarrow A / I_j(A).
\]
It follows that $A / I_j(A)$ is finite over $\cO_1$, and its generic fiber $(A / I_j(A))[1/\varpi_1]$ is reduced, being a quotient of the finite product of separable fields $(R / I_{mj}(R))[1/\ell] \otimes_K K_1$.

Clearing the denominator of our representative of $h$ by multiplying by a nonzero scalar in $K_1$, we may take $h \in A \setminus \{0\}$ without altering the principal open $D(h) \subset Z$. For each $s \ge 0$, the $\cO_1$-algebra homomorphisms $A / I_{\ell^s}(A) \to \Qlb$ correspond bijectively to the geometric points of $Z$ fixed by $\Phi^{m \ell^s}$ (each giving a distinct isomorphism class in $S_{\bar\rho}$), and requiring the image of $h$ to be nonzero restricts this bijection to $D(h) \cap Z^{\Phi^{m\ell^s}}$. Applying Theorem~\ref{thm:fixed-point-est} to $(A, \sigma)$ with initial exponent $1$ gives
\[
  \#\bigl(D(h) \cap Z^{\Phi^{m\ell^s}}\bigr) = \# F_{\ell^s}(A, h) \gg_{h, m} \ell^{s \dim Z} \qquad (s \gg 0).
\]
Taking $m = m_0$ establishes~\eqref{eq:density-count} for $m_0$, and since $S_{\bar\rho}^{\Phi^{m_0 \ell^s}} \subseteq S_{\bar\rho}^{\Phi^{m \ell^s}}$ whenever $m_0 \mid m$, both the lower constant and the threshold for $s$ obtained for $m_0$ remain valid uniformly for all multiples $m$ of $m_0$.

Finally, we verify that a class $[\rho] \in S_{\bar\rho}$ is arithmetic if and only if it is periodic under $\Phi$. The ``only if'' direction is immediate: any continuous extension of $\rho$ to $\pi_1^{\et}(U_0 \otimes_k \FF_{q^b})$ shows that conjugation by geometric $q^b$-Frobenius preserves $[\rho]$, so $\Phi^b([\rho]) = [\rho]$. Conversely, suppose that $\Phi^b([\rho]) = [\rho]$ for some $b \ge 1$. Write $\rho = \bigoplus_i V_i^{\oplus m_i}$ with the $V_i$ pairwise nonisomorphic irreducible representations of $\Gamma$ over $\Qlb$. By uniqueness of the decomposition, $\Phi^b$ permutes the isomorphism classes $[V_i]$ and preserves multiplicities along each orbit. For each $\Phi^b$-orbit of size $e$ among the distinct simple constituents, pick one constituent $V$ in the orbit. Then $\Phi^{be}([V]) = [V]$, so Lemma~\ref{lem:arith-ext} yields a continuous extension $\widetilde{V}$ of $V$ to $\pi_1^{\et}(U_0 \otimes_k \FF_{q^{be}})$ (defined over a finite extension of $\Ql$ inside $\Qlb$). Forming the induced representation $\operatorname{Ind}_{\pi_1^{\et}(U_0 \otimes_k \FF_{q^{be}})}^{\pi_1^{\et}(U_0 \otimes_k \FF_{q^b})} \widetilde{V}$, Mackey's formula implies that its restriction to $\Gamma$ is isomorphic to the direct sum of the $e$ distinct conjugates of $V$ in its $\Phi^b$-orbit, each with multiplicity $1$. Taking the direct sum of these induced representations over all orbits, weighted by the constant multiplicity on each orbit, produces a continuous extension of $\rho$ to $\pi_1^{\et}(U_0 \otimes_k \FF_{q^b})$. Thus~\eqref{eq:density-count} yields Zariski density of arithmetic points in every irreducible component $Z$ of $W$, and hence in $W$.
\end{proof}

\section{Constructibility in families of local systems}
\label{sec:constructibility}

In order to apply Theorem~\ref{thm:arith-density} to the relative hard Lefschetz theorem and the decomposition theorem, we must show that both failure loci are constructible subsets of $S_{\bar\rho}$. Indeed, once a locus is known to be constructible, any nonempty failure locus contains a nonempty Zariski open subset of its closure, to which our quantitative density theorem applies.

Throughout this section and through Section~\ref{subsec:proj-k}, let $k$ be an arbitrary algebraically closed field of characteristic $p$, and let $f \colon X \to Y$ be a projective morphism of separated schemes of finite type over $k$. Fix an $f$-ample line bundle $\cM$ on $X$ and write $\eta = c_1(\cM)$. We continue to work with the middle perversity throughout.

Let $U \subset X$ be a smooth connected locally closed subscheme of dimension $d_U$, and let
\[
  U \xrightarrow{\;j\;} W \xrightarrow{\;h\;} X
\]
be its factorization through its reduced closure $W = \overline{U}_{\red} \subset X$, so that $j$ is a dense open immersion and $h$ is a closed immersion. Set $\Gamma = \pi_1^{\et}(U)$ and fix a continuous semisimple representation $\bar\rho \colon \Gamma \to \GL_n(\Flb)$. For any lisse $\Qlb$-sheaf $\cL$ on $U$, form the perverse sheaf
\[
  P(\cL) = h_* j_{!*}(\cL[d_U]) \in \operatorname{Perv}(X, \Qlb);
\]
this object is perverse because $U$ is smooth of pure dimension $d_U$ (so $\cL[d_U]$ is perverse on $U$) and closed pushforward $h_*$ is perverse $t$-exact. For each class $\rho \in S_{\bar\rho}$, denote by $\cL_\rho$ the corresponding semisimple lisse $\Qlb$-sheaf on $U$, and define the Lefschetz failure locus
\[
  \cB = \bigl\{\rho \in S_{\bar\rho} \;\big|\; \text{\eqref{eq:lefschetz} fails for } P(\cL_\rho) \text{ for some } a \ge 0\bigr\}.
\]

\begin{proposition}[Esnault--Kerz, {\cite[Claim~9.2]{EK22}}]
\label{prop:B-constructible}
The subset $\cB \subset S_{\bar\rho}$ is constructible.
\end{proposition}

By Noetherian induction on the Noetherian topological space $S_{\bar\rho}$, to prove Proposition~\ref{prop:B-constructible} it suffices to show that for every irreducible Zariski closed subset $Z \subset S_{\bar\rho}$, membership in $\cB$ is constant on some nonempty Zariski open subset of $Z$. Observe that for a \emph{semisimple} lisse sheaf $\cL$ on $U$, the validity of~\eqref{eq:lefschetz} for $P(\cL)$ depends only on the set of distinct isomorphism classes of simple constituents of $\cL$, and not on their positive multiplicities: indeed, intermediate extension, derived direct image, and perverse cohomology are additive functors, and cup product acts summand by summand. This observation allows us to replace the universal determinant over an open subset of $Z$ by the fibers of a single finitely generated module carrying a continuous $\Gamma$-action.

\subsection{A family with the prescribed simple constituents}
\label{subsec:family-module}

Fix an irreducible closed subset $Z \subset S_{\bar\rho}$. Because $\ell \neq p$, every connected finite étale cover $U'$ of $U$ has finite group $H^1_{\et}(U', \Fl)$, so the representability and finiteness theorems~\cite[Propositions~4.1 and~4.3]{EK22} remain valid for $\Gamma = \pi_1^{\et}(U)$ over our arbitrary algebraically closed field $k$ of characteristic $p$. Neither the construction of the universal determinant space $S_{\bar\rho} \simeq \MaxSpec(R \otimes_{\cO} \Qlb)$ in Section~\ref{subsec:univ-det} nor the descent of the defining prime ideal of $Z$ in Section~\ref{subsec:proof-thm-1.1} relies on any Frobenius action. Therefore, after replacing the coefficient field $K_{\coeff}/\Ql$ (with ring of integers $\cO$, uniformizer $\varpi$, and finite residue field $\kappa$) by a finite extension, we obtain
\[
  Z = \MaxSpec(A \otimes_{\cO} \Qlb),
\]
where $(A, \fm_A)$ is a complete Noetherian local domain over $\cO$ with residue field $\kappa$ and $\varpi \neq 0$ in $A$. Let $D$ be the induced degree-$n$ determinant of $\Gamma$ over $A$, and write $T \colon \Gamma \to A$ for its continuous trace.

Set $e = \dim A - 1 = \dim(A/\varpi A)$. Choosing lifts to $A$ of a system of parameters of $A/\varpi A$ defines a continuous $\cO$-algebra homomorphism
\begin{equation}
\label{eq:Noether-norm}
  B = \cO[[x_1, \dots, x_e]] \hookrightarrow A, \qquad e = \dim A - 1,
\end{equation}
which is finite and injective: the images of $\varpi, x_1, \dots, x_e$ generate an $\fm_A$-primary ideal, so completeness of $A$ yields finiteness, and equality of Krull dimensions $\dim B = e + 1 = \dim A$ forces injectivity since $B$ is a domain.

Because $\operatorname{char}(\Frac(B)) = 0$, the finite field extension $\Frac(A)/\Frac(B)$ is separable. Since $A \otimes_B \Frac(B) = \Frac(A)$, multiplying any primitive element of $\Frac(A)/\Frac(B)$ by a suitable nonzero element of $B$ produces a primitive element $\alpha \in A$. As $A$ is integral over $B$ and the regular local ring $B$ is normal, the monic minimal polynomial $q(t)$ of $\alpha$ over $\Frac(B)$ has coefficients in $B$, and its discriminant $\disc(q) \in B$ is nonzero. Furthermore, the finite $B$-module $A / B[\alpha]$ is torsion, hence annihilated by a nonzero element of $B$. Inverting a suitable nonzero element $b \in B$ therefore yields
\begin{equation}
\label{eq:Ab-primitive}
  A_b = B_b[\alpha] \simeq B_b[t]/(q), \qquad \disc(q) \in B_b^\times.
\end{equation}
Throughout the arguments that follow, we will repeatedly replace $b$ by a nonzero multiple in $B$ (finitely many times). Note that any nonzero element $c \in A$ becomes a unit in $A_b$ after such a replacement, because $A/cA$ is a finite torsion $B$-module and is therefore annihilated by some nonzero element of $B$. For each point $z \in Z$, write $\rho_z$ for the corresponding semisimple representation of $\Gamma$, and for any $A$-module $M$ write $M_z = M \otimes_{A,z} \Qlb$ for its fiber at $z$.

\begin{lemma}
\label{lem:family-module}
There exists a finitely generated $A$-module $M$ equipped with a continuous $A$-linear action of $\Gamma$ such that, for every $z$ in a nonempty Zariski open subset of $Z$, the representation $M_z$ is semisimple and has the exact same set of distinct simple constituents as $\rho_z$.
\end{lemma}

\begin{proof}
Set $\Omega = \overline{\Frac(A)}$. By~\cite[Theorem~2.12]{Che14}, the determinant $D_\Omega$ over $\Omega$ is realized by a semisimple representation $\rho_\xi \colon \Gamma \to \GL_n(\Omega)$, which we decompose as
\[
  \rho_\xi = \bigoplus_i V_i^{\oplus m_i},
\]
with the $V_i$ pairwise nonisomorphic simple $\Omega[\Gamma]$-modules and $m_i \ge 1$. By the simultaneous density theorem, the $\Omega$-subalgebra $\cA_\xi \subset \End_\Omega(\Omega^n)$ spanned by $\rho_\xi(\Gamma)$ is naturally isomorphic to $\prod_i \End_\Omega(V_i)$. The bilinear trace pairing on $\cA_\xi$ induced by $\rho_\xi$,
\[
  (u, v) \longmapsto \sum_i m_i \tr(u_i v_i),
\]
is nondegenerate because $\operatorname{char}(\Omega) = 0$ and every $m_i \neq 0$.

Choose group elements $g_1, \dots, g_m \in \Gamma$ whose images $\rho_\xi(g_1), \dots, \rho_\xi(g_m)$ form an $\Omega$-basis of $\cA_\xi$. By nondegeneracy of the trace pairing, the Gram determinant
\[
  \Delta = \det\bigl(T(g_i g_j)\bigr)_{1 \le i,j \le m}
\]
is a nonzero element of $A$. Define the $A$-submodule
\[
  M = \sum_{g \in \Gamma} A\, \rho_\xi(g) \subset \cA_\xi.
\]
Clearly $M$ is a unital $A$-subalgebra of $\cA_\xi$ on which $\Gamma$ acts by left multiplication. For any $g \in \Gamma$, write $\rho_\xi(g) = \sum_{i=1}^m c_i(g) \rho_\xi(g_i)$ with coordinates $c_i(g) \in \Omega$. Pairing with $\rho_\xi(g_j)$ gives the linear system
\begin{equation}
\label{eq:Gram-coords}
  \sum_{i=1}^m c_i(g) T(g_i g_j) = T(g g_j) \qquad (1 \le j \le m).
\end{equation}
By Cramer's rule, every $c_i(g)$ belongs to $\Delta^{-1} A$, so identifying $A^m$ with $\bigoplus_{i=1}^m A \rho_\xi(g_i)$ yields inclusions
\[
  A^m \subset M \subset \Delta^{-1} A^m.
\]
Since $A$ is Noetherian, $M$ is finitely generated over $A$, and $M[1/\Delta]$ is free of rank $m$ over $A[1/\Delta]$. Moreover, the Cramer's rule formulas express each $c_i(g)$ as $\Delta^{-1}$ times a polynomial in the continuous functions $g \mapsto T(g g_j)$, so the map $g \mapsto \rho_\xi(g)$ is continuous from $\Gamma$ into $\Delta^{-1} A^m$ endowed with its $\fm_A$-adic topology. By the Artin--Rees lemma, the subspace topology induced on $M \subset \Delta^{-1} A^m$ coincides with the $\fm_A$-adic topology on $M$, which in turn coincides with the $\fm_B$-adic topology by~\eqref{eq:Noether-norm}. Since ring multiplication on $M$ is continuous for the $\fm_A$-adic topology, the left $\Gamma$-action on $M$ is continuous.

Now let $z \in Z$ be any point with $\Delta(z) \neq 0$, and let $\cA_z \subset \End_{\Qlb}(\Qlb^n)$ be the $\Qlb$-algebra spanned by $\rho_z(\Gamma)$. Because $\rho_z$ is semisimple in characteristic zero, the trace pairing on $\cA_z$ induced by $\rho_z$ is again nondegenerate. Consequently, $\dim_{\Qlb} \cA_z$ equals the rank of the infinite matrix $(T(gh)(z))_{g, h \in \Gamma}$, which is the largest order of a nonvanishing finite minor. Every minor of order $m + 1$ of the matrix $(T(gh))_{g, h \in \Gamma}$ vanishes over $\Omega$ (as $\dim_\Omega \cA_\xi = m$) and hence vanishes identically in the domain $A$, so it vanishes at $z$ as well. On the other hand, the $m \times m$ minor $\Delta(z) = \det(T(g_i g_j)(z))$ is nonzero. Thus $\dim_{\Qlb} \cA_z = m$, and the elements $\rho_z(g_1), \dots, \rho_z(g_m)$ form a $\Qlb$-basis of $\cA_z$.

Since $M[1/\Delta]$ is free over $A[1/\Delta]$ with basis $\rho_\xi(g_1), \dots, \rho_\xi(g_m)$, specializing the coordinate relations~\eqref{eq:Gram-coords} for $g_i g_j$ and for $g g_i$ to $z$ identifies both the algebra multiplication on $M_z$ and the left $\Gamma$-action on $M_z$ with those on the left regular module of $\cA_z$. Writing $V_{z,i}$ for the pairwise nonisomorphic simple constituents of $\rho_z$, we have $\cA_z \simeq \prod_i \End_{\Qlb}(V_{z,i})$, whose left regular module decomposes as
\[
  M_z \simeq \bigoplus_i V_{z,i}^{\oplus \dim V_{z,i}}.
\]
Thus $M_z$ is semisimple and has the exact same distinct simple constituents as $\rho_z$. Enlarging $b \in B$ so that $\Delta \in A_b^\times$ completes the proof.
\end{proof}

\subsection{Change of coefficients}
\label{subsec:change-coeff}

To work with families of sheaves parametrized by the regular complete local ring $B = \cO[[x_1,\dots,x_e]]$, we use the constructible derived category $D_{\cons}(-, \widehat{B})$ on the pro-étale site of Bhatt and Scholze~\cite[\S\S6.5--6.7]{BS15}, where $\widehat{B} = \varprojlim_s B/\fm_B^s$ as a sheaf of rings and pullbacks are completed pullbacks. We work inside the underlying stable $\infty$-category of constructible complexes~\cite[Propositions~5.1, 7.1, and~7.6]{HRS}, so that taking fibers and cofibers is strictly functorial on finite diagrams.

By~\cite[Proposition~A.2.2.3(i)]{GL96}, every closed point $y \in \MaxSpec(B \otimes_{\cO} \Qlb)$ is induced by a local $\cO$-algebra homomorphism $B \to \cO'$ into the ring of integers $\cO'$ of a finite field extension $K' / K_{\coeff}$ inside $\Qlb$. For any object $K \in D_{\cons}(-, \widehat{B})$, we define its \emph{specialization} at $y$ to be the object $K_y \in D_c^b(-, \Qlb)$ obtained by forming the derived tensor product $K \otimesL_{\widehat{B}} \widehat{\cO'}$, inverting $\ell$, and extending scalars from $K'$ to $\Qlb$. By transitivity of scalar extension, $K_y$ does not depend on the choice of finite extension $K'$ over which $y$ is defined.

\begin{lemma}
\label{lem:spec-commutes}
On schemes of finite type over $k$, specialization $(-)_y$ commutes with pullbacks along locally closed immersions, derived direct images along morphisms of finite type, shifts, Tate twists, fibers, and cofibers. Furthermore, if $V$ is a connected smooth affine stratum on which $K \in D_{\cons}(V, \widehat{B})$ is locally constant with perfect values, then the ordinary truncations $\tau_{\le a} K$ and $\tau_{> a} K$ lie in $D_{\cons}(V, \widehat{B})$ and commute with specialization on a dense principal open subset $D(b) \subset \MaxSpec(B \otimes_{\cO} \Qlb)$.
\end{lemma}

\begin{proof}
First note that locally closed restrictions and derived direct images preserve constructibility in $D_{\cons}(-, \widehat{B})$ by~\cite[Lemmas~6.5.8, 6.5.9, and~6.7.2]{BS15}: indeed, the schemes under consideration are quasi-compact, quasi-separated, and excellent (being of finite type over the field $k$), the morphisms are finitely presented, and $\ell$ is invertible on the targets.

For any finitely generated $B$-module $N$, write $\widehat{N} = \varprojlim_s N/\fm_B^s N$ for the inverse limit of the constant finite sheaves on the pro-étale site. We observe that the functor $N \mapsto \widehat{N}$ is exact on finitely generated $B$-modules. Indeed, given a short exact sequence $0 \to N_1 \to N_2 \to N_3 \to 0$ of finitely generated $B$-modules, reducing modulo $\fm_B^s$ gives short exact sequences
\[
  0 \longrightarrow N_1 / (N_1 \cap \fm_B^s N_2) \longrightarrow N_2 / \fm_B^s N_2 \longrightarrow N_3 / \fm_B^s N_3 \longrightarrow 0.
\]
The transition maps on the left-hand system are surjective, so repleteness of the pro-étale topos implies that passing to the inverse limit preserves exactness~\cite[Propositions~3.1.10, 3.2.3, and~4.2.8]{BS15}. By the Artin--Rees lemma, the filtrations $\{N_1 \cap \fm_B^s N_2\}_s$ and $\{\fm_B^s N_1\}_s$ are cofinal, identifying the left-hand limit with $\widehat{N}_1$.

Now consider the local homomorphism $B \to \cO'$ associated with $y$. Since $\cO'$ is finite over $\cO$, it is also finite as a $B$-module. Moreover, $\fm_B \cO'$ is a nonzero proper ideal of the discrete valuation ring $\cO'$, so its powers are cofinal with the powers of the maximal ideal of $\cO'$. Because $B$ is a regular local ring, $\cO'$ admits a finite free $B$-resolution; applying the exact completion functor to this resolution exhibits $\widehat{\cO'}$ as a perfect $\widehat{B}$-complex. Tensoring with $\widehat{\cO'}$ therefore preserves derived completeness over $B$ (being built by finite cones and direct summands from $\widehat{B}$), and cofinality of the ideals gives derived completeness over $\cO'$. On the strata furnished by~\cite[Proposition~6.6.11]{BS15}, a local perfect model $D \otimesL_B \widehat{B}$ maps under $-\otimesL_{\widehat{B}} \widehat{\cO'}$ to the completed model of the perfect $\cO'$-complex $D \otimesL_B \cO'$, so the converse direction of~\cite[Proposition~6.6.11]{BS15} implies constructibility over $\cO'$.

For any morphism $g$ of finite type over $k$, applying~\cite[Lemma~6.5.9(3)]{BS15} to the perfect coefficient complex $\widehat{\cO'}$ yields a canonical isomorphism
\[
  (Rg_* K) \otimesL_{\widehat{B}} \widehat{\cO'} \xrightarrow{\;\sim\;} Rg_*(K \otimesL_{\widehat{B}} \widehat{\cO'}).
\]
Coefficient change along $\widehat{B} \to \widehat{\cO'}$ likewise commutes with completed pullback and carries the adjunction unit $\id \to Rg_* g^*$ to the corresponding adjunction unit over $\cO'$; both compatibilities are tautological for the free coefficient $\widehat{B}$ and follow for $\widehat{\cO'}$ by resolving $\widehat{\cO'}$ by a bounded complex of finite free $\widehat{B}$-modules. Scalar extension is exact in the stable $\infty$-categories (commuting with shifts, fibers, and cofibers) and respects Tate twists and the $\Zl$-Kummer classes: on any scheme $X$ of finite type over $k$, the compatible finite Kummer classes determine a unique integral class in $H^2(X, \Zl(1))$ because the cohomology groups $H^1(X, \mu_{\ell^n})$ are finite, so $\varprojlimone_n H^1(X, \mu_{\ell^n}) = 0$. Tensoring with this Kummer class commutes with both coefficient change and direct image.

Passing to rational coefficients is achieved by localizing the pullback--pushforward adjunction at $\ell$; passing to finite field extensions commutes with derived direct image because finite scalar extension is finite free; and passing to $\Qlb$ is verified by testing the adjunction against constructible objects defined over finite extensions and taking the filtered colimit of $\Hom$ groups~\cite[Proposition~6.8.14 and Remark~6.8.15]{BS15}, \cite[Lemma~7.9]{HRS}. This identifies the specialization of $Rg_*$ with the usual derived direct image in $D_c^b(-, \Qlb)$, including for open immersions.

Finally, suppose $K \in D_{\cons}(V, \widehat{B})$ is locally constant with perfect values on a connected smooth affine stratum $V$. Its reduction modulo $\fm_B$ is lisse with discrete coefficients and hence étale locally constant with perfect values~\cite[Proposition~7.1]{HRS}. Since $V$ is connected and affine,~\cite[Lemma~6.6.8]{BS15} yields a pro-étale cover of $V$ on which $K \simeq D \otimesL_B \widehat{B}$ for a single perfect $B$-complex $D$. Because completion is exact on finitely generated $B$-modules, the $t$-th cohomology sheaf of this model is $\widehat{H^t(D)}$ for every $t \in \ZZ$. Consequently, the ordinary truncations $\tau_{\le a} K$ and $\tau_{> a} K$ restrict on this cover to the completed models of $\tau_{\le a} D$ and $\tau_{> a} D$, both of which are perfect $B$-complexes because $B$ is regular local. By~\cite[Proposition~6.6.11]{BS15}, both $\tau_{\le a} K$ and $\tau_{> a} K$ belong to $D_{\cons}(V, \widehat{B})$.

Choose a nonzero element $b \in B$ such that for all of the finitely many degrees $t$ with $H^t(D) \neq 0$, the localized module $H^t(D)_b$ is free over $B_b$. Since $b$ remains a nonzerodivisor in $B \otimes_{\cO} \Qlb$, the principal open subset $D(b) \subset \MaxSpec(B \otimes_{\cO} \Qlb)$ is dense~\cite[Proposition~A.2.2.3(ii)]{GL96}. For every $y \in D(b)$, write $k_y = \Qlb$ viewed as a $B$-algebra via $y$. In the universal coefficient spectral sequence
\[
  E_2^{t,-s} = \Tor^B_s\bigl(H^t(D), k_y\bigr) \Longrightarrow H^{t-s}(D \otimesL_B k_y),
\]
all terms with $s > 0$ vanish because $H^t(D)_b$ is free over $B_b$, and the same vanishing holds with $D$ replaced by $\tau_{\le a} D$ or $\tau_{> a} D$. Therefore the specialized triangle $(\tau_{\le a} K)_y \to K_y \to (\tau_{> a} K)_y \xrightarrow{+1}$ satisfies $(\tau_{\le a} K)_y \in D^{\le a}$ and $(\tau_{> a} K)_y \in D^{> a}$ on the pro-étale cover, and hence on $V$. By uniqueness of truncation triangles in $D_c^b(V, \Qlb)$, this specialized triangle is naturally isomorphic to the ordinary truncation triangle of $K_y$.
\end{proof}

\subsection{Gluing perverse truncations}
\label{subsec:gluing-trunc}

Using Lemma~\ref{lem:spec-commutes} and the inductive gluing formula for the perverse $t$-structure, we construct integral models of perverse truncations that are functorial on arbitrary finite diagrams.

\begin{lemma}
\label{lem:gluing-truncations}
Let $D$ be a separated scheme of finite type over $k$, and let $a \in \ZZ$. For any finite diagram (indexed by a finite simplicial set—in particular, an endomorphism or a commuting square whose two horizontal edges are identified) in $D_{\cons}(D, \widehat{B})$, there exist distinguished triangles, natural in the diagram,
\[
  T_{\le a} K \longrightarrow K \longrightarrow T_{> a} K \longrightarrow (T_{\le a} K)[1],
\]
which specialize on a common dense principal open subset $D(b) \subset \MaxSpec(B \otimes_{\cO} \Qlb)$ to the perverse truncation triangles of $K_y$ at degree $a$.
\end{lemma}

\begin{proof}
We work inside the stable $\infty$-category of diagrams of the given finite shape in $D_{\cons}(D, \widehat{B})$, and proceed by induction on $\dim D$, the base case $D = \emptyset$ being vacuous.

At every finite coefficient level $B/\fm_B^s$, the étale site is invariant under nilpotent thickenings; passing to the inverse limit~\cite[Propositions~5.1 and~7.6]{HRS}, we may replace $D$ by its reduction $D_{\red}$. By~\cite[Proposition~6.6.11]{BS15}, since the diagram has only finitely many vertices, there is a common dense open subscheme of $D$ on which every entry of the diagram is locally constant with perfect values. Removing the intersections of irreducible components and using the perfection of $k$ (so that the smooth locus is dense), we may shrink further to a dense open immersion $v \colon V \hookrightarrow D$ such that $V = \bigsqcup_r V_r$ is a finite disjoint union of connected smooth affine subschemes $V_r$ of pure dimensions $d_r$. Let $i \colon C \hookrightarrow D$ be the reduced closed complement of $V$ in $D$, so that $\dim C < \dim D$.

Denote the locally constant function $d_r$ on $V_r$ simply by $d$. Using the ordinary truncation on $V$ (Lemma~\ref{lem:spec-commutes}) and the induction hypothesis applied to the diagram $i^* K_0$ on $C$, we define functorially on diagrams:
\begin{align*}
  K_0 &= \fib\bigl(K \longrightarrow Rv_* \tau_{> a - d} v^* K\bigr), \\
  T_{\le a} K &= \fib\bigl(K_0 \longrightarrow i_* T_{> a} i^* K_0\bigr), \\
  T_{> a} K &= \cofib\bigl(T_{\le a} K \longrightarrow K\bigr).
\end{align*}
Here the first morphism is the adjunction unit $K \to Rv_* v^* K$ followed by $Rv_*$ applied to the ordinary truncation projection $v^* K \to \tau_{> a - d} v^* K$; the second morphism is the adjunction unit $K_0 \to i_* i^* K_0$ followed by $i_*$ applied to the truncation projection $i^* K_0 \to T_{> a} i^* K_0$ furnished by induction on $C$; and the map $T_{\le a} K \to K$ is the composite $T_{\le a} K \to K_0 \to K$.

By Lemma~\ref{lem:spec-commutes} and the induction hypothesis on $C$, multiplying together the finitely many nonzero denominators in $B$ yields a single dense principal open $D(b) \subset \MaxSpec(B \otimes_{\cO} \Qlb)$ on which specialization $(-)_y$ commutes with every step of the construction above. Fix $y \in D(b)$. On each smooth connected component $V_r$ of dimension $d_r$, the specialized complex $v^* K_y$ has lisse cohomology sheaves, so the ordinary cutoff $a - d_r$ coincides with the perverse cutoff $a$. Applying $v^*$ and $i^*$ to the specialized fibers and using $v^* i_* = 0$, $v^* Rv_* \simeq \id$, and $i^* i_* \simeq \id$, we find
\begin{align*}
  v^*(T_{\le a} K)_y &\simeq v^*(K_0)_y \simeq \tau_{\le a - d} v^* K_y \in \pD^{\le a}(V), \\
  i^*(T_{\le a} K)_y &\simeq \ptau_{\le a} i^*(K_0)_y \in \pD^{\le a}(C).
\end{align*}
By the gluing characterization of $\pD^{\le a}(D)$~\cite[\S\S1.4 and~2.2]{BBD82}, it follows that $(T_{\le a} K)_y \in \pD^{\le a}(D)$.

On the other hand, applying the octahedral axiom to the composite $(T_{\le a} K)_y \to (K_0)_y \to K_y$ yields a distinguished triangle
\[
  i_* \ptau_{> a} i^*(K_0)_y \longrightarrow (T_{> a} K)_y \longrightarrow Rv_* \tau_{> a - d} v^* K_y \xrightarrow{\;+1\;}.
\]
The left-hand term lies in $\pD^{> a}(D)$ by perverse $t$-exactness of $i_*$, and the right-hand term lies in $\pD^{> a}(D)$ by left perverse $t$-exactness of $Rv_*$ (since $\tau_{> a - d} v^* K_y \in \pD^{> a}(V)$). Hence the middle term $(T_{> a} K)_y$ also belongs to $\pD^{> a}(D)$. By the uniqueness and functoriality of truncation triangles for a $t$-structure, the specialized triangle is naturally isomorphic to the perverse truncation triangle of $K_y$ at $a$ across the entire diagram.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:B-constructible}}
\label{subsec:proof-prop-4.1}

Applying Lemma~\ref{lem:gluing-truncations} twice produces a functorial model $(T_{> a - 1} T_{\le a} K)[a]$ for the perverse cohomology sheaf $\pH^a(K_y)$ on a dense principal open $D(b)$. We also require a description of intermediate extension solely in terms of pushforwards and perverse truncations. Let $i \colon W \setminus U \hookrightarrow W$ denote the reduced closed complement of $j \colon U \hookrightarrow W$, and let $Q$ be a perverse $\Qlb$-sheaf on $U$. Then there is a natural isomorphism
\begin{equation}
\label{eq:intermed-ext}
  j_{!*} Q \simeq \fib\bigl(Rj_* Q \longrightarrow i_* \ptau_{\ge 0} i^* Rj_* Q\bigr).
\end{equation}
Indeed, write $C = i^* Rj_* Q$ and let $F$ denote the fiber on the right-hand side of~\eqref{eq:intermed-ext}, formed with respect to the adjunction unit $Rj_* Q \to i_* i^* Rj_* Q$ followed by the truncation projection $i_* C \to i_* \ptau_{\ge 0} C$. Applying $j^*$ yields $j^* F \simeq Q$; applying $i^*$ yields $i^* F \simeq \ptau_{\le -1} C \in \pD^{\le -1}(W \setminus U)$; and applying $i^!$ while using $i^! Rj_* = 0$ yields $i^! F \simeq (\ptau_{\ge 0} C)[-1] \in \pD^{\ge 1}(W \setminus U)$. By~\cite[Corollary~1.4.24 and Proposition~2.1.9]{BBD82}, these strict perverse bounds on $i^* F$ and $i^! F$ uniquely characterize the intermediate extension $j_{!*} Q$.

\begin{proof}[Proof of Proposition~\ref{prop:B-constructible}]
Fix an irreducible closed subset $Z \subset S_{\bar\rho}$, together with $A$, $B$, $b \in B \setminus \{0\}$, and the primitive element $\alpha \in A$ satisfying~\eqref{eq:Noether-norm}--\eqref{eq:Ab-primitive}. Let $M$ be the finitely generated $A$-module with continuous $\Gamma$-action provided by Lemma~\ref{lem:family-module}. By~\eqref{eq:Noether-norm}, $M$ is finite over $B$, and since $B$ is regular local, $M$ is perfect as a $B$-complex.

For each $s \ge 1$, let $\cD_s$ be the finite locally constant étale sheaf on $U$ associated with the finite continuous $\Gamma$-module $M / \fm_B^s M$, and set $\cD = \varprojlim_s \cD_s$ on $U_{\proet}$. The open kernels of the $\Gamma$-actions on the finite quotients $M / \fm_B^s M$ define a tower of finite étale Galois covers of $U$; its inverse limit $\widetilde{U} \to U$ is a pro-étale cover on which all $\cD_s$ are compatibly trivialized. Applying the exactness of completion on finite $B$-modules (Lemma~\ref{lem:spec-commutes}) to a finite free $B$-resolution of $M$ identifies the restriction of $\cD$ to this cover as
\[
  \cD|_{\widetilde{U}} \simeq \widehat{M} \simeq M \otimesL_B \widehat{B}.
\]
Thus $\cD \in D_{\cons}(U, \widehat{B})$ by~\cite[Proposition~6.6.11]{BS15}. Since multiplication by $\alpha \in A$ on $M$ commutes with the $A$-linear $\Gamma$-action, it induces compatible endomorphisms of the inverse system $(\cD_s)_s$ and hence an endomorphism $\alpha \in \End_{D_{\cons}(U, \widehat{B})}(\cD)$.

Enlarge $b \in B$ so that $M_b$ is free over $B_b$. Then for every $y \in D(b) \subset \MaxSpec(B \otimes_{\cO} \Qlb)$, we have $\Tor^B_s(M, k_y) = 0$ for all $s > 0$. Write $z \mid y$ to indicate a point $z \in Z$ lying over $y$ under the finite morphism $Z \to \MaxSpec(B \otimes_{\cO} \Qlb)$. By~\eqref{eq:Ab-primitive}, $\disc(q) \in B_b^\times$, so the roots $z(\alpha)$ ($z \mid y$) of the specialized polynomial $q_y(t)$ are pairwise distinct, yielding the product decomposition and fiber splitting
\begin{equation}
\label{eq:fiber-split}
  A \otimes_{B,y} \Qlb \simeq \prod_{z \mid y} \Qlb, \qquad
  \cD_y \simeq \bigoplus_{z \mid y} \cL_{M_z}, \qquad
  \alpha|_{\cL_{M_z}} = z(\alpha) \cdot \id.
\end{equation}
Indeed, the orthogonal idempotents of the product $A \otimes_{B,y} \Qlb \simeq \prod_{z \mid y} \Qlb$ decompose $M \otimes_{B,y} \Qlb$ into the fibers $M_z$. On $\widetilde{U} \times_U \widetilde{U}$, the descent datum for $\cD_s$ is given by the action of the finite quotient of $\Gamma$ on $M / \fm_B^s M$. Passing to the limit and specializing at $y$ recovers the induced $\Gamma$-action on $M \otimes_{B,y} \Qlb$, which commutes with the orthogonal idempotents because $\alpha$ commutes with $\Gamma$; hence each summand descends to $\cL_{M_z}$ with $\alpha$ acting by the scalar $z(\alpha)$.

We now form an integral model of $P(\cD_y)$. Apply the construction on the right-hand side of~\eqref{eq:intermed-ext} to the shifted object $\cD[d_U]$ on $U$, replacing $\ptau_{\ge 0}$ by the model $T_{> -1}$ of Lemma~\ref{lem:gluing-truncations}, and push forward along $h_*$, keeping track of the endomorphism $\alpha$ at every step. By Lemmas~\ref{lem:spec-commutes} and~\ref{lem:gluing-truncations}, after enlarging $b$, the resulting object $\cP \in D_{\cons}(X, \widehat{B})$ equipped with its endomorphism $\alpha$ specializes at every $y \in D(b)$ to $P(\cD_y)$ compatibly with $\alpha$. Set $K = Rf_* \cP \in D_{\cons}(Y, \widehat{B})$.

Observe that for any perverse $\Qlb$-sheaf $P$ on $X$, we have $P \in D^{\ge -\dim X}(X)$, hence $Rf_* P \in D^{\ge -\dim X}(Y) \subset \pD^{\ge -\dim X}(Y)$. Because $f$ is proper, Verdier duality also gives $Rf_* P \in \pD^{\le \dim X}(Y)$. Therefore $\pH^a(Rf_* P) = 0$ for $|a| > \dim X$, so it suffices to test the Lefschetz isomorphisms~\eqref{eq:lefschetz} for the finitely many integers $0 \le a \le \dim X$.

For each $0 \le a \le \dim X$, iterated cup product with $\eta^a$ defines a morphism $K \to K[2a](a)$ in $D_{\cons}(Y, \widehat{B})$ that commutes with the endomorphism $\alpha$ by naturality of the Kummer class action. Applying the functorial model $(T_{> -a - 1} T_{\le -a}(-))[-a]$ of Lemma~\ref{lem:gluing-truncations} to this commuting square and taking the horizontal cofiber produces an object $\cC_a \in D_{\cons}(Y, \widehat{B})$ endowed with an induced endomorphism $\alpha$. For any lisse sheaf $\cL$ on $U$, write $C_a(\cL)$ for the cofiber of the Lefschetz morphism~\eqref{eq:lefschetz} for $P(\cL)$. Enlarging $b$ for these finitely many diagrams, the horizontal morphism specializes at each $y \in D(b)$ to
\[
  \pH^{-a}(K_y) \xrightarrow{\;\eta^a\;} \pH^a(K_y)(a),
\]
using $\pH^{-a}(K_y[2a](a)) = \pH^a(K_y)(a)$. By~\eqref{eq:fiber-split} and additivity, this specialized arrow is the direct sum over $z \mid y$ of the Lefschetz arrows for $P(\cL_{M_z})$, with $\alpha$ acting on both source and target of the $z$-summand by the scalar $z(\alpha)$. Because negative $\Ext$ groups vanish between objects in the heart of a $t$-structure, the mapping spaces between objects of $\operatorname{Perv}(Y, \Qlb)$ are discrete; consequently, the specialized commuting square in the stable $\infty$-category is completely determined by its underlying morphisms in the perverse heart and splits as the direct sum of the corresponding scalar squares. Functoriality of taking cofibers therefore yields
\[
  (\cC_a)_y \simeq \bigoplus_{z \mid y} C_a(\cL_{M_z}), \qquad \alpha|_{C_a(\cL_{M_z})} = z(\alpha) \cdot \id.
\]

Using~\cite[Proposition~6.6.11]{BS15} and passing to a common refinement, choose a finite stratification of $Y$ into connected smooth affine locally closed strata on which every $\cC_a$ ($0 \le a \le \dim X$) is locally constant with perfect values. Select one $k$-point $w$ in each stratum. By~\cite[Example~6.5.2]{BS15}, every stalk $(\cC_a)_w$ is a perfect $B$-complex. For each triple $(a, w, i)$, set $N = H^i((\cC_a)_w)$; only finitely many triples yield a nonzero $B$-module $N$. Enlarging $b$ so that all these modules become free over $B_b$, the $\Tor$-vanishing argument of Lemma~\ref{lem:spec-commutes} ensures that formation of $H^i((- )_w)$ commutes with specialization for all $y \in D(b)$. Writing $u \in \End_{B_b}(N_b)$ for the action of $\alpha$, we obtain for every $y \in D(b)$ an isomorphism of $\Qlb$-vector spaces with endomorphism:
\begin{equation}
\label{eq:stalk-split}
  (N_b \otimes_{B_b, y} \Qlb,\; u_y) \simeq \bigoplus_{z \mid y} \bigl(H^i(C_a(\cL_{M_z})_w),\; z(\alpha) \cdot \id\bigr).
\end{equation}

In particular, since $q_y(z(\alpha)) = 0$ for every $z \mid y$, we have $q(u_y) = 0$ for every $y \in D(b)$. Recall that $B \otimes_{\cO} \Qlb$ embeds into $\Qlb[[x_1,\dots,x_e]]$ (as can be seen over every finite coefficient extension by choosing a basis), so $B \otimes_{\cO} \Qlb$ is a reduced Jacobson ring, and its localization $(B \otimes_{\cO} \Qlb)_b$ is a reduced Jacobson ring containing $B_b$. Representing $q(u)$ as a matrix in a $B_b$-basis of $N_b$, every matrix entry vanishes at every maximal ideal $y \in D(b) = \MaxSpec((B \otimes_{\cO} \Qlb)_b)$, hence vanishes identically in $B_b$. Thus $q(u) = 0$ in $\End_{B_b}(N_b)$. By~\eqref{eq:Ab-primitive}, this endows $N_b$ with the structure of a finitely generated $A_b$-module on which $\alpha$ acts by $u$. Choosing a $\Frac(A)$-basis of $N_b \otimes_{A_b} \Frac(A)$ and clearing denominators in $B$ (using $A \otimes_B \Frac(B) = \Frac(A)$) produces an $A_b$-linear map $A_b^r \to N_b$ whose kernel and cokernel are finitely generated torsion $B_b$-modules. Enlarging $b$ once more across all finitely many triples $(a, w, i)$, every $N_b$ becomes free over $A_b$ (allowing rank $0$).

For any $y \in D(b)$ and any $z \mid y$, the Lagrange interpolation operator
\[
  \prod_{\substack{z' \mid y \\ z' \neq z}} \frac{u_y - z'(\alpha)\cdot \id}{z(\alpha) - z'(\alpha)}
\]
projects onto the $z$-summand of~\eqref{eq:stalk-split} and coincides with the action of the corresponding orthogonal idempotent in~\eqref{eq:fiber-split}. Consequently,
\[
  H^i\bigl(C_a(\cL_{M_z})_w\bigr) \simeq N_b \otimes_{A_b, z} \Qlb,
\]
whose $\Qlb$-dimension is equal to $\rank_{A_b} N_b$, independently of $z$ in the preimage of $D(b)$ in $Z$. Because~\eqref{eq:Noether-norm} is a finite injective homomorphism, the preimage of the dense open $D(b)$ is a nonempty Zariski open subset of $Z$. Finally, on each connected stratum of $Y$, the cohomology sheaf $\cH^i(C_a(\cL_{M_z}))$ is lisse, being a direct summand of the lisse sheaf $\cH^i((\cC_a)_y)$; its vanishing is therefore detected at the single chosen point $w$ of the stratum. Thus the simultaneous vanishing of all $C_a(\cL_{M_z})$ ($0 \le a \le \dim X$) is constant on this nonempty open subset of $Z$. By Lemma~\ref{lem:family-module} and the invariance of~\eqref{eq:lefschetz} under positive multiplicities on a semisimple input, membership in $\cB$ is constant on a nonempty open subset of $Z$. Noetherian induction completes the proof.
\end{proof}

\subsection{Splitting along a closed subset}
\label{subsec:splitting-closed}

We now turn to the second failure locus. For any lisse $\Qlb$-sheaf $\cL$ on $U$, put $K_a(\cL) = \pH^a(Rf_* P(\cL))$, and define
\[
  \cB_{\ssimp} = \bigl\{\rho \in S_{\bar\rho} \;\big|\; K_a(\cL_\rho) \text{ is not semisimple for some } a \in \ZZ\bigr\}.
\]

\begin{proposition}
\label{prop:Bss-constructible}
The subset $\cB_{\ssimp} \subset S_{\bar\rho}$ is constructible.
\end{proposition}

To recognize nonsplit extensions in families of perverse sheaves, we first separate extensions \emph{within} a smooth open stratum from extensions \emph{across} its boundary. As in Lemma~\ref{lem:gluing-truncations}, when choosing stratifications we freely pass to reduced subschemes by invariance of the étale site under nilpotent thickenings.

Let $K \in \operatorname{Perv}(Y, \Qlb)$ be a perverse sheaf on $Y$. Choose a dense open immersion $v \colon V \hookrightarrow Y$ where $V = \bigsqcup_r V_r$ is a finite disjoint union of smooth connected locally closed subschemes $V_r$ of dimensions $d_r$, such that $K|_{V_r} \simeq L_r[d_r]$ for lisse $\Qlb$-sheaves $L_r$ on $V_r$. Let $i \colon D \hookrightarrow Y$ be the reduced closed complement of $V$ in $Y$, and set
\[
  A_K = \pH^0 i^! K, \qquad B_K = \pH^0 i^* K, \qquad c_K \colon A_K \longrightarrow B_K,
\]
where $c_K$ is induced by the canonical comparison morphism $i^! K \to i^* K$ in $D_c^b(D, \Qlb)$.

\begin{lemma}
\label{lem:recollement-ss}
The perverse sheaf $K$ is semisimple if and only if $c_K \colon A_K \to B_K$ is an isomorphism, $A_K$ is semisimple on $D$, and every lisse sheaf $L_r$ is semisimple on $V_r$.
\end{lemma}

\begin{proof}
Because $i_*$ is perverse $t$-exact and $i^!$ (resp.\ $i^*$) is left (resp.\ right) perverse $t$-exact, perverse recollement~\cite[\S1.4]{BBD82} yields canonical morphisms in the abelian category $\operatorname{Perv}(Y, \Qlb)$,
\[
  i_* A_K \hookrightarrow K \twoheadrightarrow i_* B_K,
\]
exhibiting $i_* A_K$ as the largest perverse subobject of $K$ supported on $D$, and $i_* B_K$ as the largest perverse quotient of $K$ supported on $D$. Their composite is precisely $i_* c_K$.

Suppose first that $K$ is semisimple. Since $A_K$, $B_K$, $c_K$, and $v^* K$ are additive in $K$, it suffices to check the three conditions when $K$ is a simple perverse sheaf. If $K$ is supported on $D$, then $K \simeq i_* S$ for a simple perverse sheaf $S$ on $D$; both maps $i_* A_K \hookrightarrow K \twoheadrightarrow i_* B_K$ are isomorphisms, $A_K \simeq S$ is simple, and every $L_r = 0$. If $K$ is not supported on $D$, then $K$ has neither a nonzero subobject nor a nonzero quotient supported on $D$, so $A_K = B_K = 0$ and $c_K$ is trivially an isomorphism. Moreover, $v^* K$ is simple in $\operatorname{Perv}(V, \Qlb)$: any nonzero proper perverse subobject $Q \subsetneq v^* K$ would yield a nonzero proper perverse subobject of $K$ by taking the image of the perverse extension by zero $\pH^0 v_! Q \to K$ (whose restriction to $V$ is $Q$). Since $v^* K$ is supported on a single connected component $V_r$ and direct summands of shifted lisse sheaves are shifted lisse, $L_r$ is irreducible. This establishes necessity.

Conversely, suppose that $c_K$ is an isomorphism, $A_K$ is semisimple, and each $L_r$ is semisimple. Then the composite
\[
  K \twoheadrightarrow i_* B_K \xrightarrow{\;i_* c_K^{-1}\;} i_* A_K
\]
is a retraction of the inclusion $i_* A_K \hookrightarrow K$, splitting $K$ as $K \simeq i_* A_K \oplus K'$, where $K' = \ker(K \twoheadrightarrow i_* B_K)$. By the maximality of $i_* A_K$ and $i_* B_K$, the summand $K'$ possesses neither a nonzero subobject nor a nonzero quotient supported on $D$. By the characterization of intermediate extension~\cite[Proposition~2.1.9]{BBD82}, we have $K' \simeq v_{!*} v^* K' = v_{!*} v^* K$, and hence
\[
  K \simeq i_* A_K \oplus v_{!*} v^* K.
\]
Since $i_*$ and $v_{!*}$ preserve finite direct sums and carry simple perverse sheaves to simple perverse sheaves, and on each smooth connected variety $V_r$ a shifted irreducible lisse sheaf is a simple perverse sheaf, it follows that $K$ is semisimple.
\end{proof}

To test semisimplicity of the lisse sheaves $L_r$ across a family, we use the following linear-algebraic criterion on the span of the monodromy operators.

\begin{lemma}
\label{lem:trace-span}
Let $\sigma \colon G \to \GL(W)$ be a finite-dimensional representation of a group $G$ over $\Qlb$, and let $E \subset \End_{\Qlb}(W)$ be the $\Qlb$-linear span of $\sigma(G)$. Then $W$ is semisimple as a $G$-module if and only if the symmetric bilinear trace form $(a, b) \mapsto \tr_W(ab)$ is nondegenerate on $E$.
\end{lemma}

\begin{proof}
Since $1 \in \sigma(G)$ and $\sigma(G)$ is closed under multiplication, $E$ is a finite-dimensional unital $\Qlb$-subalgebra of $\End_{\Qlb}(W)$, and the $G$-stable subspaces of $W$ coincide with the $E$-stable subspaces. Let $\operatorname{rad}(E)$ denote the Jacobson radical of $E$; because $E$ is finite-dimensional, $\operatorname{rad}(E)$ is a nilpotent two-sided ideal. For any $x \in \operatorname{rad}(E)$ and any $b \in E$, the product $xb$ lies in $\operatorname{rad}(E)$ and is therefore nilpotent, so $\tr_W(xb) = 0$. Thus nondegeneracy of the trace form on $E$ forces $\operatorname{rad}(E) = 0$, meaning $E$ is semisimple and hence $W$ is a semisimple $E$-module (and $G$-module).

Conversely, suppose that $W$ is semisimple as an $E$-module (note that the zero module trivially satisfies both sides). Since $W$ is a faithful semisimple $E$-module, $\operatorname{rad}(E)$ annihilates $W$ and therefore $\operatorname{rad}(E) = 0$. By Wedderburn's theorem, $E \simeq \prod_i M_{n_i}(\Qlb)$, and $W$ decomposes as a direct sum of the simple $E$-modules, with each block $M_{n_i}(\Qlb)$ occurring with some positive multiplicity $m_i \ge 1$ by faithfulness. Distinct blocks are orthogonal for the trace pairing, and on the $i$-th block the pairing $(a, b) \mapsto \tr_W(ab)$ is $m_i$ times the standard matrix trace pairing $\tr(a_i b_i)$, which is nondegenerate because $\operatorname{char}(\Qlb) = 0$ and $m_i \ge 1$.
\end{proof}

\begin{example}
\label{ex:span-essential}
Retaining the actual linear span $E$ of the monodromy matrices—rather than merely the traces of group elements—is indispensable. For instance, let $G = \Zl$ act on $\Qlb^2$ by $t \mapsto 1 + tN$, where $N$ is a nilpotent $2 \times 2$ Jordan block. For every $t \in \Zl$, the trace of $1 + tN$ agrees with the trace of the trivial two-dimensional representation. In both cases the trace form on the group algebra has rank $1$, yet the image algebras $E$ have dimensions $2$ and $1$, respectively. Only by keeping track of $\dim E$ does the rank of the trace form detect non-semisimplicity.
\end{example}

\subsection{Monodromy in a family}
\label{subsec:monodromy-family}

Fix an irreducible closed subset $Z \subset S_{\bar\rho}$, and retain the rings $B \subset A$, the element $b \in B \setminus \{0\}$, and the primitive element $\alpha \in A$ from~\eqref{eq:Noether-norm}--\eqref{eq:Ab-primitive}. For a semisimple lisse sheaf $\cL$ on $U$, semisimplicity of $K_a(\cL) = \pH^a(Rf_* P(\cL))$ again depends only on the set of distinct simple constituents of $\cL$, since $K_a$ is additive and a finite direct sum is semisimple if and only if each summand is semisimple. We may therefore continue to work with the module $M$ of Lemma~\ref{lem:family-module}.

Take the complex $K = Rf_* \cP \in D_{\cons}(Y, \widehat{B})$ constructed in the proof of Proposition~\ref{prop:B-constructible}. For each integer $a$ with $|a| \le \dim X$, applying the functorial perverse cohomology model $(T_{> a - 1} T_{\le a}(-))[a]$ of Lemma~\ref{lem:gluing-truncations} together with the endomorphism $\alpha$ produces an object $\cD \in D_{\cons}(Y, \widehat{B})$ with endomorphism $\alpha$ such that, after enlarging $b$, every $y \in D(b)$ satisfies
\begin{equation}
\label{eq:D-perv-split}
  \cD_y \simeq \bigoplus_{z \mid y} K_a(\cL_{M_z}), \qquad \alpha|_{K_a(\cL_{M_z})} = z(\alpha) \cdot \id.
\end{equation}
We now refine the stalk calculation~\eqref{eq:stalk-split} so that it tracks the monodromy action of the étale fundamental group on each smooth stratum.

\begin{lemma}
\label{lem:monodromy-family}
Let $\cD \in D_{\cons}(Y, \widehat{B})$ be a constructible complex with an endomorphism $\alpha$ whose specializations at $y \in D(b)$ decompose as direct sums $\cD_y \simeq \bigoplus_{z \mid y} \cD_z$ of complexes $\cD_z$ (not necessarily concentrated in a single perverse degree) on which $\alpha$ acts by the pairwise distinct scalars $z(\alpha)$, as in~\eqref{eq:D-perv-split}. Let $T \subset Y$ be a smooth connected affine stratum on which $\cD$ is locally constant with perfect values, fix a geometric point $w$ of $T$, and fix an integer $t \in \ZZ$. After shrinking $D(b)$ (by enlarging $b$), there exists a finite free $A_b$-module $N_b$ endowed with an $A_b$-linear action of $\pi_1^{\et}(T, w)$ such that, for every $z$ lying over $D(b)$, there is a $\pi_1^{\et}(T, w)$-equivariant isomorphism
\[
  N_b \otimes_{A_b, z} \Qlb \simeq \cH^t(\cD_z|_T)_w.
\]
Moreover, after a further shrinking of $D(b)$, both $\dim_{\Qlb} \cH^t(\cD_z|_T)_w$ and the truth value of the statement that $\cH^t(\cD_z|_T)_w$ is semisimple as a $\pi_1^{\et}(T, w)$-representation are independent of $z$.
\end{lemma}

\begin{proof}
Because $T$ is connected and affine and $\cD|_T$ is locally constant with perfect values,~\cite[Lemma~6.6.8]{BS15} (as in the proof of Lemma~\ref{lem:spec-commutes}) provides a pro-étale cover $\widetilde{T} \to T$ on which $\cD|_T \simeq C \otimesL_B \widehat{B}$ for a single perfect $B$-complex $C$. Put $\cN = \cH^t(\cD|_T)$. By exactness of completion on finitely generated $B$-modules (Lemma~\ref{lem:spec-commutes}), $\cN|_{\widetilde{T}} \simeq \widehat{H^t(C)}$.

We claim that for every $s \ge 1$, the quotient sheaf $\cN / \fm_B^s \cN$ is a finite locally constant étale sheaf on $T$. Indeed, $\cN / \fm_B^s \cN$ is locally constant on $T_{\proet}$ with finite value $H^t(C) / \fm_B^s H^t(C)$. The continuous action of the pro-étale fundamental group on this finite set has open kernel, being the intersection of the finitely many open stabilizers of its elements; therefore $\cN / \fm_B^s \cN$ is étale locally constant by~\cite[Lemma~7.4.5]{BS15}, and full faithfulness of the pullback from $T_{\et}$ to $T_{\proet}$ descends its $B/\fm_B^s$-module structure and its endomorphism $\alpha$. Taking the inverse limit over $s$ of the geometric fibers at $w$ produces a finitely generated $B$-module $N = \varprojlim_s (\cN/\fm_B^s \cN)_w$ equipped with a continuous $B$-linear action of $\pi_1^{\et}(T, w)$ commuting with $\alpha$; choosing a lift of $w$ to $\widetilde{T}$ identifies $N$ as a $B$-module with $H^t(C)$.

Fix $y \in D(b)$, and let $B \to \cO'$ be the local homomorphism into the ring of integers of a finite extension of $\Frac(\cO)$ used in Lemma~\ref{lem:spec-commutes}. The canonical morphism
\[
  \cN = \cH^t(\cD|_T) \longrightarrow \cH^t\bigl(\cD|_T \otimesL_{\widehat{B}} \widehat{\cO'}\bigr)
\]
induces compatible morphisms on the quotients by the $s$-th powers of the respective maximal ideals. Passing to the inverse limit of geometric fibers at $w$ gives a $\pi_1^{\et}(T, w)$-equivariant map $N \to \varprojlim_s \bigl(\cH^t(\cD|_T \otimesL_{\widehat{B}} \widehat{\cO'}) / \fm_{\cO'}^s\bigr)_w$, and inverting $\ell$ and extending scalars to $\Qlb$ produces a $\pi_1^{\et}(T, w)$-equivariant comparison map
\begin{equation}
\label{eq:monodromy-comp}
  N \otimes_{B, y} \Qlb \longrightarrow \cH^t(\cD_y|_T)_w.
\end{equation}
Indeed, before inverting $\ell$, the target sheaf $\cH^t(\cD|_T \otimesL_{\widehat{B}} \widehat{\cO'})$ restricts on $\widetilde{T}$ to the completion of the finite $\cO'$-module $H^t(C \otimesL_B \cO')$, whose torsion-free quotient yields the usual lisse $\cO'$-lattice of $\cH^t(\cD_y|_T)$ by~\cite[Proposition~6.8.4(1)]{BS15}. On the trivializing cover $\widetilde{T}$, the map~\eqref{eq:monodromy-comp} is simply the natural cohomology base-change map $H^t(C) \otimes_{B,y} \Qlb \to H^t(C \otimesL_B \overline{\QQ}_{\ell, y})$, where $\overline{\QQ}_{\ell, y}$ denotes $\Qlb$ with $B$-action through $y$. Enlarging $b$ so that all finitely many nonzero modules $H^u(C)_b$ become free over $B_b$, the higher groups $\Tor^B_j(H^u(C), \overline{\QQ}_{\ell, y})$ vanish for all $j > 0$ and all $y \in D(b)$. Hence~\eqref{eq:monodromy-comp} is a $\pi_1^{\et}(T, w)$-equivariant isomorphism for every $y \in D(b)$. (Note that because we formed the finite quotients directly from the cohomology sheaf $\cN$ itself, this argument never requires cohomology to commute with reduction modulo $\fm_B^s$.)

Let $u \in \End_{B_b}(N_b)$ denote the endomorphism induced by $\alpha$. By the same argument as in the proof of Proposition~\ref{prop:B-constructible}, $q(u)$ vanishes on every fiber $N_b \otimes_{B_b, y} \Qlb$ for $y \in D(b)$. Expressing $q(u)$ in a $B_b$-basis of $N_b$ and using the embedding of $B_b$ into the reduced Jacobson ring $(B \otimes_{\cO} \Qlb)_b$, we obtain $q(u) = 0$ over $B_b$. Thus~\eqref{eq:Ab-primitive} upgrades $N_b$ to a finitely generated $A_b$-module on which $\pi_1^{\et}(T, w)$ acts $A_b$-linearly (since $\alpha$ commutes with the monodromy action). Choosing a $\Frac(A)$-basis of $N_b \otimes_{A_b} \Frac(A)$ and clearing denominators makes $N_b$ free over $A_b$ after a further shrinking of $D(b)$. The product splitting $A \otimes_{B,y} \Qlb \simeq \prod_{z \mid y} \Qlb$ then identifies the $z(\alpha)$-eigenspace of~\eqref{eq:monodromy-comp} equivariantly with $N_b \otimes_{A_b, z} \Qlb \simeq \cH^t(\cD_z|_T)_w$. In particular, its dimension equals $\rank_{A_b} N_b$, independent of $z$.

Finally, to test semisimplicity, if $N_b = 0$ then every fiber is zero and hence semisimple. Suppose $N_b \neq 0$, and fix an $A_b$-basis of $N_b$. Choose group elements $g_1, \dots, g_m \in \pi_1^{\et}(T, w)$ whose representing matrices in $\End_{\Frac(A)}(N_b \otimes_{A_b} \Frac(A))$ form a $\Frac(A)$-basis of the linear span of the image of $\pi_1^{\et}(T, w)$. Form the matrix whose columns list the entries of these $m$ operators, and enlarge $b$ so that one nonzero $m \times m$ minor becomes a unit in $A_b$. On the other hand, every $(m + 1) \times (m + 1)$ minor formed by adjoining any further group element $g \in \pi_1^{\et}(T, w)$ vanishes identically over $\Frac(A)$ and hence in the domain $A_b$. Consequently, at every remaining fiber $z$, the matrices of $g_1, \dots, g_m$ form a $\Qlb$-basis of the exact linear span $E_z$ of the monodromy image on $\cH^t(\cD_z|_T)_w$. Consider the Gram determinant
\[
  \det\bigl(\tr_{N_b/A_b}(g_i g_j)\bigr)_{1 \le i,j \le m} \in A_b.
\]
Since $A_b$ is a domain, this determinant is either identically zero (in which case the trace form on $E_z$ is degenerate for every remaining $z$) or nonzero (in which case one final shrinking of $D(b)$ makes it a unit in $A_b$, so the trace form on $E_z$ is nondegenerate for every remaining $z$). By Lemma~\ref{lem:trace-span}, semisimplicity of $\cH^t(\cD_z|_T)_w$ is constant on this nonempty open subset of $Z$.
\end{proof}

We now assemble Lemmas~\ref{lem:recollement-ss} and~\ref{lem:monodromy-family} to establish Proposition~\ref{prop:Bss-constructible}.

\begin{proof}[Proof of Proposition~\ref{prop:Bss-constructible}]
Fix an irreducible closed subset $Z \subset S_{\bar\rho}$ and an integer $a$ with $|a| \le \dim X$, and consider the integral model $\cD \in D_{\cons}(Y, \widehat{B})$ of~\eqref{eq:D-perv-split} whose specialization at $y \in D(b)$ is $\bigoplus_{z \mid y} K_a(\cL_{M_z})$. We prove by induction on $\dim Y$ that for any constructible $\widehat{B}$-complex $\cD$ on a separated finite-type scheme $Y$ over $k$ equipped with an endomorphism $\alpha$ whose specializations on $D(b)$ decompose as direct sums $\cD_y \simeq \bigoplus_{z \mid y} \cD_z$ of perverse sheaves with $\alpha|_{\cD_z} = z(\alpha) \cdot \id$, the truth value of the assertion ``$\cD_z$ is semisimple'' is independent of $z$ over a nonempty open subset $D(b') \subset D(b)$.

The base case $Y = \emptyset$ is vacuous. In general, replacing $Y$ by $Y_{\red}$ and refining a stratification on which $\cD$ is locally constant with perfect values~\cite[Proposition~6.6.11]{BS15}, choose a dense open immersion $v \colon V = \bigsqcup_r V_r \hookrightarrow Y$ where each $V_r$ is smooth, connected, and affine of dimension $d_r$. Let $i \colon D \hookrightarrow Y$ be the reduced closed complement, so $\dim D < \dim Y$. For every $y \in D(b)$ and $z \mid y$, the summand $\cD_z$ is perverse and its restriction to $V_r$ has lisse cohomology sheaves (as a direct summand of $\cD_y|_{V_r}$), so $\cD_z|_{V_r} \simeq L_{z,r}[d_r]$ for a lisse $\Qlb$-sheaf $L_{z,r}$ on $V_r$. Applying Lemma~\ref{lem:monodromy-family} on each stratum $V_r$ in cohomological degree $t = -d_r$ shows that, after shrinking $D(b)$, semisimplicity of every $L_{z,r}$ is independent of $z$.

To handle the closed complement $D$, consider the canonical morphism in $D_{\cons}(D, \widehat{B})$:
\[
  \fib\bigl(i^* \cD \longrightarrow i^* Rv_* v^* \cD\bigr) \longrightarrow i^* \cD,
\]
carrying the endomorphism $\alpha$ on both source and target. By the localization triangle for $V \xrightarrow{v} Y \xleftarrow{i} D$ and Lemma~\ref{lem:spec-commutes}, this arrow specializes at every $y \in D(b)$ to the comparison morphism $i^! \cD_y \to i^* \cD_y$ compatibly with $\alpha$. Applying the finite-diagram perverse cohomology model $(T_{> -1} T_{\le 0}(-))$ of Lemma~\ref{lem:gluing-truncations} (retaining $\alpha$) yields an arrow $\cA \to \cB_{\mathrm{bd}}$ in $D_{\cons}(D, \widehat{B})$ whose specialization at $y \in D(b)$ (after enlarging $b$) is the direct sum over $z \mid y$ of the boundary comparison maps
\[
  c_{\cD_z} \colon A_{\cD_z} = \pH^0 i^! \cD_z \longrightarrow B_{\cD_z} = \pH^0 i^* \cD_z,
\]
with $\alpha$ acting by $z(\alpha) \cdot \id$ on both source and target of the $z$-summand. Since this arrow lives in the perverse heart $\operatorname{Perv}(D, \Qlb)$, where mapping spaces are discrete, the specialized square with $\alpha$ is completely determined by its maps in the heart, and the cofiber $\cC = \cofib(\cA \to \cB_{\mathrm{bd}})$ specializes to $\bigoplus_{z \mid y} \cofib(c_{\cD_z})$ with $\alpha$ acting by $z(\alpha) \cdot \id$ on each summand.

Choose a finite stratification of $D$ into smooth connected affine strata on which $\cC$ is locally constant with perfect values. Whether $\cofib(c_{\cD_z}) = 0$ (i.e., whether $c_{\cD_z}$ is an isomorphism) is detected by the vanishing of the ordinary stalk dimensions $\dim_{\Qlb} \cH^t(\cofib(c_{\cD_z}))_w$ at one chosen point $w$ in each stratum and in the finitely many relevant degrees $t$. By the dimension assertion of Lemma~\ref{lem:monodromy-family}, the vanishing of $\cofib(c_{\cD_z})$ is independent of $z$ after shrinking $D(b)$.

Finally, the source $\cA \in D_{\cons}(D, \widehat{B})$ specializes on $D(b)$ to $\bigoplus_{z \mid y} A_{\cD_z}$, where each $A_{\cD_z}$ is a perverse sheaf on $D$ with $\alpha|_{A_{\cD_z}} = z(\alpha) \cdot \id$. Since $\dim D < \dim Y$, the induction hypothesis implies that after a further shrinking of $D(b)$, semisimplicity of $A_{\cD_z}$ is independent of $z$. By Lemma~\ref{lem:recollement-ss}, semisimplicity of $\cD_z$ is therefore independent of $z$ on a nonempty open subset of $Z$.

Applying this result to each of the finitely many degrees $|a| \le \dim X$ shows that simultaneous semisimplicity of all $K_a(\cL_{M_z})$ is constant on a nonempty open subset of $Z$. By Lemma~\ref{lem:family-module} and the independence of semisimplicity from positive input multiplicities, membership in $\cB_{\ssimp}$ is constant on a nonempty open subset of $Z$. Proposition~\ref{prop:Bss-constructible} now follows by Noetherian induction.
\end{proof}

\section{Specialization and the decomposition theorem}
\label{sec:specialization}

We retain the notation of Section~\ref{sec:constructibility} and assume first that $f \colon X \to Y$ is projective. By additivity, both Theorem~\ref{thm:rhl} and the semisimplicity of every $\pH^a(Rf_* P)$ reduce immediately to the case where $P$ is a simple perverse sheaf on $X$.

\subsection{The algebraic closure of a finite field}
\label{subsec:Fpb-case}

We first establish both assertions when the base field is $\Fpb$, where Theorem~\ref{thm:arith-density} and Deligne's weight theory apply directly.

\begin{proposition}
\label{prop:Fpb-case}
When $k = \Fpb$, Theorem~\ref{thm:rhl} holds, and for every semisimple $\Qlb$-perverse sheaf $P$ on $X$, each perverse cohomology sheaf $\pH^a(Rf_* P)$ is semisimple.
\end{proposition}

\begin{proof}
It suffices to treat a simple perverse sheaf $P$ on $X$, which has the form $P = h_* j_{!*}(\cL[d_U])$ for an irreducible lisse $\Qlb$-sheaf $\cL$ on a smooth connected dense open subscheme $U$ of its reduced support $W = \overline{U}_{\red} \subset X$. Let $\bar\rho$ denote the semisimplified modulo-$\ell$ reduction of the representation of $\Gamma = \pi_1^{\et}(U)$ corresponding to $\cL$. Spread out and descend the geometric data $X, Y, f, \cM, U, W, j, h$, together with the finite étale Galois cover of $U$ cut out by $\ker\bar\rho$ and its deck transformation action, to a sufficiently large finite subfield $k_0 = \Fq \subset \Fpb$. Enlarging $k_0$ further if necessary, we ensure that $f_0 \colon X_0 \to Y_0$ remains projective, $\cM_0$ remains $f_0$-ample, and $U_0$ is smooth and geometrically connected over $k_0$.

Suppose for contradiction that either relative hard Lefschetz~\eqref{eq:lefschetz} or the semisimplicity of some $\pH^a(Rf_* P)$ fails for $P$. Then the union of the two failure loci,
\[
  \cB' = \cB \cup \cB_{\ssimp} \subset S_{\bar\rho},
\]
contains the class of $\cL$ and is therefore nonempty. By Propositions~\ref{prop:B-constructible} and~\ref{prop:Bss-constructible}, $\cB'$ is a constructible subset of $S_{\bar\rho}$. Pullback by geometric Frobenius preserves semisimplicity of lisse sheaves and commutes with intermediate extension, proper derived direct image, perverse cohomology, and cup product with the first Chern class $\eta$ (together with its Tate twist). Hence $\cB'$ is $\Phi$-stable, and therefore its Zariski closure $\overline{\cB'} \subset S_{\bar\rho}$ is also $\Phi$-stable. Being constructible, $\cB'$ contains a nonempty relatively open subset of $\overline{\cB'}$. Applying Theorem~\ref{thm:arith-density} to $\overline{\cB'}$ produces an arithmetic point $\rho' \in \cB'$.

Enlarge the finite field $k_0 = \Fq$ so that geometric Frobenius fixes the isomorphism class of each distinct simple constituent of $\rho'$. By Lemma~\ref{lem:arith-ext}, each simple constituent $V$ of $\rho'$ extends continuously to $\pi_1^{\et}(U_0)$ over a finite extension of $\Ql$. By Deligne's theorem~\cite[Proposition~1.3.4]{Del80}, $\det(V)$ has finite geometric image. If $V$ has rank $r$, choose a lift $\varphi \in \pi_1^{\et}(U_0)$ of geometric Frobenius; its determinant $\det(\varphi \mid V)$ is a unit in the ring of integers of a finite extension of $\Ql$, so after a further finite coefficient extension we may twist $V$ by the continuous unramified character sending the generator of $\Gal(\Fpb/\Fq)$ to an $r$-th root of $\det(\varphi \mid V)^{-1}$. The twisted arithmetic local system $V'$ has finite arithmetic determinant and hence is pure of weight $0$ by~\cite[Corollary~4.5 and Appendix~B]{EK12}.

Its shifted intermediate extension followed by closed pushforward, $h_{0*} j_{0!*}(V'[d_U])$, is a pure perverse sheaf of weight $d_U$ on $X_0$~\cite[Corollary~5.4.3]{BBD82}. By the relative hard Lefschetz theorem for pure perverse sheaves over finite fields~\cite[Th\'eor\`eme~5.4.10]{BBD82}, the Lefschetz morphisms~\eqref{eq:lefschetz} are isomorphisms for $h_* j_{!*}(V'[d_U])$. Moreover, proper direct image preserves purity, so each perverse cohomology sheaf $\pH^a(Rf_{0*} h_{0*} j_{0!*}(V'[d_U]))$ is pure of weight $d_U + a$ and therefore geometrically semisimple over $\Fpb$~\cite[5.3.8, 5.4.1, and~5.4.3]{BBD82}. Upon restriction to $U = U_0 \otimes_{k_0} \Fpb$, the unramified twists disappear. Taking the direct sum over all simple constituents of $\rho'$ with their original multiplicities shows that both relative hard Lefschetz and semisimplicity of every $\pH^a(Rf_* P(\cL_{\rho'}))$ hold for $\rho'$, contradicting $\rho' \in \cB'$.
\end{proof}

\subsection{Models and change of coefficients}
\label{subsec:models}

Let $k$ now be an arbitrary algebraically closed field of characteristic $p$. To transfer the Lefschetz isomorphisms and the semisimplicity of $\pH^a(Rf_* P)$ from $\Fpb$ to $k$, we use Drinfeld's theory of very good models~\cite[\S4]{Dri01}. The specialization equivalence is controlled by two finite lists of residual absolutely simple perverse sheaves, which cut out integral subcategories over the strict henselization of a base scheme over $\Fp$.

\subsubsection*{A torsion-free lattice and finite residual lists}
Replacing $X$ by the reduced support of the simple perverse sheaf $P$ and restricting $f$ and $\cM$, we may assume that $X$ is integral and that $P = j_{!*}(\cL[d_U])$ for an irreducible lisse $\Qlb$-sheaf $\cL$ on a smooth connected dense open subscheme $j \colon U \hookrightarrow X$ of dimension $d_U$. Choose a finite extension $E/\Ql$ inside $\Qlb$ over which $\cL$ is defined, with ring of integers $\Lambda$, uniformizer $\lambda$, and residue field $\kappa$, and choose a $\pi_1^{\et}(U)$-stable $\Lambda$-lattice $\cL_\Lambda$ inside $\cL$. Endow $D_c^b(-, \Lambda)$ with the middle $p$-perverse $t$-structure for integral coefficients~\cite[\S\S3.3.4--3.3.5 and~4.0]{BBD82}, and define
\[
  P_\Lambda = \im\Bigl(\pH^0 j_!(\cL_\Lambda[d_U]) \longrightarrow \pH^0 Rj_*(\cL_\Lambda[d_U])\Bigr) \in \operatorname{Perv}(X, \Lambda).
\]
Consider the $\lambda$-torsion subobject $P_\Lambda[\lambda] \subset P_\Lambda$. Since $j^* P_\Lambda \simeq \cL_\Lambda[d_U]$ is torsion-free, $P_\Lambda[\lambda]$ is supported on the closed complement $X \setminus U$. However, by adjunction and the left perverse $t$-exactness of $Rj_*$, a perverse $\Lambda$-sheaf supported on $X \setminus U$ admits no nonzero morphism into $\pH^0 Rj_*(\cL_\Lambda[d_U])$. Hence $P_\Lambda[\lambda] = 0$, so $P_\Lambda$ is $\lambda$-torsion-free. Its rationalization $P_\Lambda \otimes_\Lambda E$ reproduces $P$ after extending scalars to $\Qlb$, and the multiplication-by-$\lambda$ distinguished triangle $P_\Lambda \xrightarrow{\lambda} P_\Lambda \to P_\Lambda \otimesL_\Lambda \kappa \xrightarrow{+1}$ shows that the derived reduction $\bar{P} = P_\Lambda \otimesL_\Lambda \kappa$ lies in $\operatorname{Perv}(X, \kappa)$.

Let $\cS_X$ be the finite set of isomorphism classes of simple perverse $\kappa$-sheaves appearing as composition factors of $\bar{P}$. Each simple perverse $\kappa$-sheaf is the intermediate extension of a shifted irreducible lisse $\kappa$-sheaf (which has finite monodromy) on a smooth locally closed subscheme; passing to a finite unramified extension of $E$ (which splits the finitely many finite-group representations and commutes with perverse images) and recomputing the composition factors over the enlarged residue field $\kappa$, we may assume that every $M_i \in \cS_X$ is \emph{absolutely simple}. Similarly, after a further finite unramified extension of $E$, let $\cS_Y$ be the finite set of isomorphism classes of absolutely simple perverse $\kappa$-sheaves appearing as composition factors of $\pH^b(Rf_* M_i)$ as $M_i$ ranges over $\cS_X$ and $b$ ranges over $\ZZ$. Perverse truncations and composition series produce finite sequences of distinguished triangles in $D_c^b(Y, \kappa)$ building each $Rf_* M_i$ out of the objects $N_j \in \cS_Y$.

\subsubsection*{Choice of very good models}
Choose finite stratifications of $X$ and $Y$ into smooth connected locally closed subschemes on which all ordinary cohomology sheaves of the objects in $\cS_X$ and $\cS_Y$ are lisse. Descend the schemes $X, Y, U$, the projective morphism $f$, the $f$-ample line bundle $\cM$, the strata, the finite lists $\cS_X$ and $\cS_Y$, and the finitely many distinguished triangles building $Rf_* M_i$ from the $N_j$ to a finitely generated subfield $K_0 \subset k$.

Every constructible étale $\kappa$-sheaf admits a finite presentation by extensions by zero of constant sheaves from quasi-compact étale schemes~\cite[Tag~095N]{SP}; iteratively presenting the successive constructible kernels produces a resolution by finite direct sums of such generators. For any sheaf $\cF$, the first-quadrant hyper-$\Ext$ spectral sequence computing $\Ext^*(-, \cF)$ from this resolution has $E_1^{a,b} = H^b(U_a, \cF)$, where $U_a$ is the disjoint union of the presenting quasi-compact étale schemes in degree $a$. In any fixed total degree $n$, only terms with $a \le n + 1$ can contribute to the abutment or differentials affecting total degree $n$. Consequently, continuity of étale cohomology under cofiltered limits of schemes~\cite[Tag~09YQ]{SP} yields continuity of $\Ext^n$ between constructible sheaves and, by ordinary truncation and the five lemma, continuity of $\Hom$ between bounded constructible complexes. We may therefore descend the attaching maps of the finitely many distinguished triangles successively and form their cones over $K_0$, enlarging $K_0$ finitely at each step. Finally, using proper base change, we descend the isomorphisms between these iterated cones and $Rf_* M_i$, together with their inverses.

For finite coefficients $\kappa$, extension of the ground field is conservative and perverse $t$-exact: choosing equidimensional stratifications adapted to both ordinary and exceptional restrictions, field extension preserves the dimensions of strata and commutes with both restrictions (for exceptional restriction this follows from the localization triangle and base change for the complementary open immersion~\cite[Tag~0F1C]{SP}). Thus the descended lists over $K_0$ consist of perverse sheaves. Moreover, any proper nonzero subobject over $\overline{K}_0$ (even after a finite extension of $\kappa$) would remain proper and nonzero after base change to $k$, so every member of either descended list is absolutely simple on the geometric generic fiber.

Now spread all of this data over a smooth connected affine scheme $S$ of finite type over $\Fp$ with function field $K_0$. Shrinking $S$ to a nonempty affine open, we ensure that $f_S \colon X_S \to Y_S$ is projective, $\cM_S$ is $f_S$-ample, the strata are smooth over $S$ of fixed relative dimensions, and the finite étale covers trivializing the finitely many lisse cohomology sheaves spread out over $S$. Because the geometric generic fibers of the strata are irreducible, by~\cite[Tag~0559]{SP} and openness of smooth morphisms we may shrink $S$ further so that every geometric fiber of every stratum is nonempty and geometrically connected.

Applying Drinfeld's existence theorem for very good models~\cite[\S\S4.1--4.2, 4.4, and~4.8]{Dri01} (following~\cite[\S6.1]{BBD82}), we shrink $S$ further so that both lists $\cS_X$ and $\cS_Y$ admit \emph{very good models} over $S$; in particular, the restrictions of these models to every geometric fiber of $S$ are absolutely simple perverse sheaves. We simultaneously shrink $S$ so that the auxiliary finite lists consisting of all ordinary cohomology sheaves of the generators in $\cS_X$ and $\cS_Y$ admit \emph{good models} over $S$. Recall that for either list, goodness over $S$ means that the two natural comparison maps of~\cite[Definition~4.2]{Dri01} for derived $\Hom$ over $\kappa$ are isomorphisms for every pair of entries in the list.

Fix a geometric closed point $s \to S$ with residue field $\Fpb$, let $S^{\mathrm{sh}}$ be the strict henselization of $S$ at $s$, and choose a geometric generic point $\bar\eta = \Spec \overline{K}_0 \to S^{\mathrm{sh}}$ equipped with an embedding $\overline{K}_0 \hookrightarrow k$ over $K_0$. For $D \in \{X, Y\}$ and $T \in \{S^{\mathrm{sh}}, \bar\eta, s, \Spec k\}$, write $D_T = D_S \times_S T$ for the base change to $T$. Notice that every stratum over $S^{\mathrm{sh}}$ is connected and meets both the special fiber $D_s$ and the geometric generic fiber $D_{\bar\eta}$: indeed, any decomposition of a stratum over $S^{\mathrm{sh}}$ into two nonempty disjoint open subsets would project, by smoothness and fiberwise connectedness, to two nonempty disjoint open subsets of $S^{\mathrm{sh}}$, contradicting the connectedness of $S^{\mathrm{sh}}$.

\subsubsection*{Comparison at finite coefficient levels}
For each integer $m \ge 1$, put $R_m = \Lambda/\lambda^m$. For $D \in \{X, Y\}$ and $T \in \{S^{\mathrm{sh}}, \bar\eta, s, \Spec k\}$, let $\cT_m(D_T)$ denote the thick triangulated subcategory of $D_c^b(D_T, R_m)$ generated by the pullbacks of the models of $\cS_D$, viewed as $R_m$-complexes via restriction of scalars along $R_m \twoheadrightarrow \kappa$. (Here $D_c^b(D_T, R_m)$ denotes the bounded constructible derived category without imposing a finite Tor-dimension condition.) Define the full subcategory
\[
  \cP_m(D_T) = \Bigl\{K \in \cT_m(D_T) \;\Big|\; K \text{ has finite Tor dimension over } R_m \text{ and } K \otimesL_{R_m} \kappa \in \cT_1(D_T)\Bigr\}.
\]
We work with the underlying stable $\infty$-categories so that all comparison functors are exact functors of stable $\infty$-categories, and we suppress $D$ from the notation when no confusion can arise.

\begin{lemma}
\label{lem:finite-level-equiv}
For every $m \ge 1$, restriction from $D_{S^{\mathrm{sh}}}$ to $D_s$ or $D_{\bar\eta}$, as well as pullback from $D_{\bar\eta}$ to $D_k$, induces equivalences of categories on $\cT_m$ and on $\cP_m$.
\end{lemma}

\begin{proof}
Let $i^*$ denote any one of the three pullback functors $D_{S^{\mathrm{sh}}} \leftarrow D_s$, $D_{S^{\mathrm{sh}}} \leftarrow D_{\bar\eta}$, or $D_{\bar\eta} \leftarrow D_k$.

\medskip
\noindent\emph{Step 1: Equivalence at level $m = 1$.}
For the two fiber restrictions from $S^{\mathrm{sh}}$ to $s$ or $\bar\eta$, the goodness of the models identifies all shifted $\Hom$ groups over $\kappa$ between any two generators of $\cT_1$, and likewise between any two ordinary cohomology sheaves in the auxiliary list: indeed, the stalk at $s$ (resp.\ $\bar\eta$) of the derived direct image to $S$ of the internal derived $\Hom$ computes the comparison over $S^{\mathrm{sh}}$ by the same continuity argument on étale neighborhoods of $s$~\cite[\S\S4.2--4.6]{Dri01}. For the extension of algebraically closed fields $\pi \colon D_k \to D_{\bar\eta}$, the exact same comparison follows from the adjunction unit isomorphism $A \xrightarrow{\sim} R\pi_* \pi^* A$ for every bounded constructible $\kappa$-complex $A$, obtained by applying~\cite[Tag~0F0B]{SP} on quasi-compact étale neighborhoods of $D_{\bar\eta}$. By exactness and closure under direct summands, $i^*$ is fully faithful on the thick subcategories generated by $\cS_D$ and by the auxiliary list. Because the essential image of $i^*$ on $\cT_1$ is thick and contains all target generators, $i^*$ is an equivalence on $\cT_1$.

\medskip
\noindent\emph{Step 2: Equivalence on $\cT_m$.}
Fix $m \ge 1$, write $R = R_m$, and denote by $\res \colon D_c^b(-, \kappa) \to D_c^b(-, R)$ the restriction-of-scalars functor along $R \twoheadrightarrow \kappa$. For any two ordinary sheaves $A, B$ in the auxiliary list and any integer $n \ge 0$, the extension--restriction adjunction yields
\begin{equation}
\label{eq:ext-adj}
  \Ext^n_R(\res A, \res B)
  \simeq \Hom_{D(\kappa)}\bigl(\kappa \otimesL_R \res A,\, B[n]\bigr)
  \simeq \Hom_{D(\kappa)}\Bigl(\tau_{\ge -n}(\kappa \otimesL_R \res A),\, B[n]\Bigr),
\end{equation}
where the second isomorphism holds because the truncated piece $\tau_{< -n}(\kappa \otimesL_R \res A)$ and its shift by $[1]$ both lie in $D^{\le -n - 1}$ and therefore admit no nonzero morphisms into $B[n]$.

For $m > 1$, the $2$-periodic free resolution of $\kappa$ over $R = \Lambda/\lambda^m$,
\[
  \cdots \xrightarrow{\;\lambda\;} R \xrightarrow{\;\lambda^{m-1}\;} R \xrightarrow{\;\lambda\;} R \longrightarrow \kappa \longrightarrow 0,
\]
has differentials alternating between multiplication by $\lambda$ and by $\lambda^{m-1}$. Tensoring the corresponding resolution of constant sheaves with $\res A$ (which is annihilated by $\lambda$) kills every differential. This computes the underlying $R$-module sheaves of the $\Tor$ sheaves—whose $\kappa$-module structures are uniquely determined via $R \twoheadrightarrow \kappa$—yielding functorially in $A$:
\[
  \cH^{-j}(\kappa \otimesL_R \res A) = \Tor^R_j(\kappa, \res A) \simeq A \qquad (j \ge 0).
\]
(When $m = 1$, only $j = 0$ is nonzero.) Consequently, the ordinary truncation filtration of $\tau_{\ge -n}(\kappa \otimesL_R \res A)$ is finite and has graded pieces equal to shifts of $A$, so $\tau_{\ge -n}(\kappa \otimesL_R \res A)$ lies in the thick $\kappa$-category generated by $A$. Because $i^*$ commutes with derived scalar extension $-\otimesL_R \kappa$ and with ordinary truncation $\tau_{\ge -n}$, Step~1 implies that $i^*$ induces an isomorphism on the right-hand side of~\eqref{eq:ext-adj}, hence on $\Ext^n_R(\res A, \res B)$ for all $n \ge 0$ (and trivially for $n < 0$, where $\Ext^n$ vanishes between ordinary sheaves). By d\'evissage in both variables—filtering each generator of $\cS_D$ by its ordinary cohomology sheaves, and then extending to triangles and direct summands—$i^*$ is fully faithful on $\cT_m$. Its essential image is thick and contains the generators, proving the equivalence on $\cT_m$ (compare~\cite[Lemma~4.6]{Dri01}).

\medskip
\noindent\emph{Step 3: Equivalence on $\cP_m$.}
Clearly $i^*$ preserves both finite Tor dimension over $R$ and membership of $K \otimesL_R \kappa$ in $\cT_1$, so $i^*$ carries $\cP_m$ into $\cP_m$. Because $i^*$ is already an equivalence on $\cT_m$, it remains to show that $i^*$ reflects membership in $\cP_m$: let $K \in \cT_m$ on the source satisfy $i^* K \in \cP_m$, and set $F = \kappa \otimesL_R K$.

We first observe that every cohomology sheaf $\cH^q(F)$ is lisse on each stratum of the chosen stratification. For any generator $G \in \cS_D$, filtering $G$ by its ordinary cohomology sheaves and applying the $\Tor$ calculation of Step~2 shows that $\kappa \otimesL_R \res G$ has lisse cohomology on each stratum; since this property is stable under distinguished triangles and direct summands, it holds for $F = \kappa \otimesL_R K$. Now $i^* F \simeq \kappa \otimesL_R i^* K$ lies in $\cT_1$ and is therefore bounded. For either fiber restriction from $S^{\mathrm{sh}}$, each stratum is connected and meets the target fiber, so the vanishing of $\cH^q(i^* F)$ outside a bounded interval $[c, d]$ propagates across the entire stratum on $D_{S^{\mathrm{sh}}}$. For the field extension $D_k \to D_{\bar\eta}$, the same conclusion follows because the projection $D_k \to D_{\bar\eta}$ is surjective on geometric points up to extension of algebraically closed fields. Hence $F$ is bounded with cohomology concentrated in $[c, d]$ and is constructible.

We deduce that $K$ has finite Tor dimension over $R$: for any sheaf of $R$-modules $N$, filter $N$ by the finite descending chain $\lambda^r N$ ($0 \le r \le m$). On each successive quotient $V = \lambda^r N / \lambda^{r+1} N$ (which is a sheaf of $\kappa$-modules, hence stalkwise flat over $\kappa$), we have
\[
  K \otimesL_R V \simeq F \otimesL_\kappa V,
\]
whose cohomology is concentrated in $[c, d]$. By the long exact sequence, $K \otimesL_R N$ has cohomology concentrated in $[c, d]$ as well, proving finite Tor dimension.

Finally, since $i^* F \in \cT_1$, essential surjectivity of $i^*$ at level $1$ (Step~1) yields an object $F_0 \in \cT_1$ on the source and an isomorphism $\alpha \colon i^* F \xrightarrow{\sim} i^* F_0$. Because $\res \cT_1 \subset \cT_m$, full faithfulness of $i^*$ on $\cT_m$ gives a chain of isomorphisms
\begin{equation}
\label{eq:lift-F-iso}
  \Hom_{D(\kappa)}(F, F_0) \simeq \Hom_{D(R)}(K, \res F_0)
  \xrightarrow{\;\sim\;} \Hom_{D(R)}(i^* K, \res i^* F_0) \simeq \Hom_{D(\kappa)}(i^* F, i^* F_0).
\end{equation}
Using~\eqref{eq:lift-F-iso}, lift $\alpha$ to a morphism $\tilde\alpha \colon F \to F_0$. The cone of $\tilde\alpha$ has lisse cohomology on every stratum and becomes zero after applying $i^*$; by the same stratum-detection argument as above, this cone is zero, so $F \simeq F_0 \in \cT_1$. Hence $K \in \cP_m$, completing the proof.
\end{proof}

\subsubsection*{Integral coefficients}
For every $m \ge 1$, derived coefficient change $-\otimesL_{R_{m+1}} R_m$ carries $\cP_{m+1}$ into $\cP_m$: clearly the derived reduction to $\kappa$ is unchanged and finite Tor dimension is preserved by base change. To see that $K' = K \otimesL_{R_{m+1}} R_m$ lies in $\cT_m$, filter $R_m$ as an $R_m$-module by the powers of $\lambda$; tensoring this finite filtration over $R_m$ with $K'$ builds $K'$ by finitely many extensions from copies of $K' \otimesL_{R_m} \kappa \simeq K \otimesL_{R_{m+1}} \kappa \in \cT_1$, each regarded in $\cT_m$ via restriction of scalars. More generally, the exact same filtration argument shows that \emph{every} bounded constructible $R_m$-complex of finite Tor dimension whose derived reduction modulo $\lambda$ belongs to $\cT_1$ automatically lies in $\cT_m$ (and hence in $\cP_m$).

Define the full integral subcategory
\[
  \cC_\Lambda(D_T) = \Bigl\{K \in D_c^b(D_T, \Lambda) \;\Big|\; K \otimesL_\Lambda \kappa \in \cT_1(D_T)\Bigr\}.
\]
Since the schemes $D_T$ are quasi-compact and quasi-separated, the constructible derived category $D_c^b(D_T, \Lambda)$ is equivalent to the limit of the finite Tor-dimension constructible categories over $R_m$, taken in the $\infty$-category of stable $\infty$-categories with derived reduction transition functors~\cite[Propositions~5.1, 7.1, and~7.6, Remark~7.2, and Theorem~7.7]{HRS}. Because the coefficient transitions $R_{m+1} \twoheadrightarrow R_m$ are surjective with nilpotent kernels and all levels of a compatible system share the same derived reduction to $\kappa$, the filtration observation above yields an equivalence
\[
  \cC_\Lambda(D_T) \xrightarrow{\;\sim\;} \varprojlim_m \cP_m(D_T).
\]
By Lemma~\ref{lem:finite-level-equiv}, each of the three pullbacks is exact, commutes with the reduction transitions, and induces isomorphisms on $\Hom$ in every shift at every level $m$, hence equivalences on mapping spectra at every level. Passing to the limit over $m$ yields $\Lambda$-linear equivalences of stable $\infty$-categories (compare~\cite[\S4.9]{Dri01}):
\begin{equation}
\label{eq:spec-equiv}
  \cC_\Lambda(D_k) \xleftarrow{\;\sim\;} \cC_\Lambda(D_{\bar\eta})
  \xleftarrow{\;\sim\;} \cC_\Lambda(D_{S^{\mathrm{sh}}})
  \xrightarrow{\;\sim\;} \cC_\Lambda(D_s).
\end{equation}

\begin{lemma}
\label{lem:C-Lambda-texact}
On the geometric fibers $D_k$ and $D_s$, the subcategories $\cC_\Lambda$ are stable under the perverse truncation functors. Moreover, the composite equivalence $\cC_\Lambda(D_k) \simeq \cC_\Lambda(D_s)$ of~\eqref{eq:spec-equiv} is perverse $t$-exact and is compatible with extending coefficients to the ring of integers $\Lambda'$ of any finite extension $E'/E$.
\end{lemma}

\begin{proof}
On either geometric fiber, $\cT_1$ coincides with the full subcategory of $D_c^b(-, \kappa)$ consisting of complexes all of whose perverse cohomology sheaves belong to the Serre subcategory of $\operatorname{Perv}(-, \kappa)$ generated by the specified simple objects $\cS_D$. Indeed, this subcategory is triangulated and closed under direct summands by the long exact sequence in perverse cohomology, and conversely any object in it is built from its perverse cohomology sheaves by perverse truncations and from the generators in $\cS_D$ by finite composition series. Because the level-$1$ equivalence $\cT_1(D_k) \simeq \cT_1(D_s)$ matches the generators of $\cS_D$, it matches their extension closures in the perverse hearts and is therefore perverse $t$-exact.

Let $G = \res_\Lambda \colon D_c^b(-, \kappa) \to D_c^b(-, \Lambda)$ denote restriction of scalars along $\Lambda \twoheadrightarrow \kappa$, and let $F = -\otimesL_\Lambda \kappa \colon D_c^b(-, \Lambda) \to D_c^b(-, \kappa)$ be its left adjoint. Since $\kappa$ is a perfect $\Lambda$-module, $G$ preserves constructibility, and it is clearly conservative. Moreover, $G$ commutes with both ordinary and exceptional restrictions to locally closed strata: for exceptional restriction, this follows from the localization triangle and the compatibility of derived direct image with $G$, which is obtained by taking right adjoints to the commutation of pullback with $F$. Hence $G = \res_\Lambda$ is perverse $t$-exact.

We claim that $G$ is fully faithful on perverse hearts. For any $Q \in \operatorname{Perv}(-, \kappa)$, applying $F$ to $GQ$ and using the resolution $0 \to \Lambda \xrightarrow{\lambda} \Lambda \to \kappa \to 0$ gives the distinguished triangle
\[
  GQ \xrightarrow{\;\lambda = 0\;} GQ \longrightarrow GF(GQ) \xrightarrow{\;+1\;},
\]
which shows that $F(GQ)$ has perverse cohomology concentrated in degrees $[-1, 0]$ and that the adjunction unit $GQ \to GF(GQ)$ induces an isomorphism on $\pH^0$. Since the counit $F(GQ) \to Q$ yields a retraction $GF(GQ) \to GQ$ of this unit, the counit induces an isomorphism after applying $G\pH^0$. By conservativity and exactness of $G$, the counit induces an isomorphism $\pH^0(F(GQ)) \xrightarrow{\sim} Q$. For any $Q_1, Q_2 \in \operatorname{Perv}(-, \kappa)$, adjunction and the vanishing of negative $\Ext$ in the perverse heart give
\begin{align*}
  \Hom_{\operatorname{Perv}(-, \Lambda)}(G Q_1, G Q_2)
  &\simeq \Hom_{D_c^b(-, \kappa)}(F G Q_1, Q_2) \\
  &\simeq \Hom_{\operatorname{Perv}(-, \kappa)}\bigl(\pH^0(F G Q_1), Q_2\bigr)
  \simeq \Hom_{\operatorname{Perv}(-, \kappa)}(Q_1, Q_2),
\end{align*}
proving full faithfulness of $G$ on hearts. For any perverse $\Lambda$-sheaf $A \in \operatorname{Perv}(-, \Lambda)$, the same multiplication-by-$\lambda$ triangle $A \xrightarrow{\lambda} A \to GF(A) \xrightarrow{+1}$ shows that $F(A)$ has perverse cohomology concentrated in $[-1, 0]$, with
\[
  \res_\Lambda \pH^{-1}(A \otimesL_\Lambda \kappa) \simeq A[\lambda], \qquad
  \res_\Lambda \pH^{0}(A \otimesL_\Lambda \kappa) \simeq A/\lambda A.
\]

Now take any $K \in \cC_\Lambda$, and put $A_b = \pH^b K$ and $\bar{K} = K \otimesL_\Lambda \kappa \in \cT_1$. The multiplication-by-$\lambda$ triangle $K \xrightarrow{\lambda} K \to \res_\Lambda \bar{K} \xrightarrow{+1}$ produces short exact sequences in $\operatorname{Perv}(-, \Lambda)$ for every $b \in \ZZ$:
\[
  0 \longrightarrow A_b/\lambda A_b \longrightarrow \res_\Lambda \pH^b \bar{K} \longrightarrow A_{b+1}[\lambda] \longrightarrow 0.
\]
All three terms lie in the essential image of $\res_\Lambda$ on perverse hearts, so by full faithfulness and exactness of $\res_\Lambda$ this sequence is the image under $\res_\Lambda$ of a short exact sequence in $\operatorname{Perv}(-, \kappa)$. Because $\pH^b \bar{K}$ belongs to the Serre subcategory generated by $\cS_D$ for every $b$, applying this in degrees $b$ and $b - 1$ places both $\pH^0(A_b \otimesL_\Lambda \kappa)$ and $\pH^{-1}(A_b \otimesL_\Lambda \kappa)$ inside this Serre subcategory. Hence $A_b \otimesL_\Lambda \kappa \in \cT_1$, i.e., $A_b \in \cC_\Lambda$ for every $b \in \ZZ$, proving that $\cC_\Lambda$ is stable under perverse truncations.

Next, for any $K \in \cC_\Lambda$, the condition $K \in \pD^{\le 0}$ is equivalent to $\bar{K} \in \pD^{\le 0}$: indeed, on each stalk, Nakayama's lemma implies that the top nonzero ordinary cohomology sheaf of $K$ is nonzero modulo $\lambda$ in the exact same degree. Since the level-$1$ equivalence preserves and reflects $\pD^{\le 0}$, the equivalence $\cC_\Lambda(D_k) \simeq \cC_\Lambda(D_s)$ preserves and reflects $\pD^{\le 0} \cap \cC_\Lambda$. Because $\cC_\Lambda$ is stable under perverse truncations, the perverse $t$-structure restricts to a $t$-structure on $\cC_\Lambda$, in which $\pD^{\ge 1} \cap \cC_\Lambda$ is characterized by right orthogonality to $\pD^{\le 0} \cap \cC_\Lambda$. Hence the equivalence also preserves and reflects $\pD^{\ge 1}$ and is therefore perverse $t$-exact.

Finally, let $E'/E$ be a finite field extension with ring of integers $\Lambda'$, uniformizer $\lambda'$, ramification index $e$, and residue field extension $\kappa'/\kappa$. Because the objects in $\cS_D$ are already absolutely simple, extending scalars from $\kappa$ to $\kappa'$ produces lists of absolutely simple perverse $\kappa'$-sheaves. By finite free scalar extension and adjunction, the goodness $\Hom$-comparisons over $\kappa$ extend automatically to $\kappa'$. Moreover, at the cofinal sequence of levels $me$ ($m \ge 1$), the quotient $\Lambda'/(\lambda')^{me} = \Lambda'/\lambda^m \Lambda'$ is finite free over $R_m$. The levelwise pullbacks commute with this finite free extension, and reduction modulo $\lambda'$ recovers the extended residual lists over $\kappa'$. Passing to the inverse limit over $m$ gives the compatibility of~\eqref{eq:spec-equiv} with extension of scalars to $\Lambda'$.
\end{proof}

\subsection{The two assertions for projective morphisms}
\label{subsec:proj-k}

We now deduce both relative hard Lefschetz and the semisimplicity of every $\pH^a(Rf_* P)$ for projective morphisms over our arbitrary algebraically closed field $k$.

\begin{proposition}
\label{prop:proj-k}
For a projective morphism $f \colon X \to Y$ over an arbitrary algebraically closed field $k$ of characteristic $p$, the Lefschetz morphisms~\eqref{eq:lefschetz} are isomorphisms, and every $\pH^a(Rf_* P)$ is semisimple for every semisimple $\Qlb$-perverse sheaf $P$ on $X$.
\end{proposition}

\begin{proof}
As at the start of Section~\ref{sec:specialization}, we may reduce to a simple perverse sheaf $P$ on an integral scheme $X$, and apply the construction of Section~\ref{subsec:models} to obtain the torsion-free perverse lattice $P_\Lambda \in \cC_\Lambda(X_k)$. Let $P_{\Lambda, s} \in \cC_\Lambda(X_s)$ denote the object corresponding to $P_\Lambda$ under the equivalence~\eqref{eq:spec-equiv} on $X$. By Lemma~\ref{lem:C-Lambda-texact}, $P_{\Lambda, s}$ is perverse, and it is $\lambda$-torsion-free because its derived reduction $P_{\Lambda, s} \otimesL_\Lambda \kappa$ corresponds to the perverse sheaf $\bar{P}$ and is therefore perverse.

\medskip
\noindent\emph{Step 1: Simplicity of $P_{\Lambda, s} \otimes_\Lambda \Qlb$.}
We first verify that $P_{\Lambda, s} \otimes_\Lambda \Qlb \neq 0$. If it vanished, faithful scalar extension from $E$ to $\Qlb$ would force $P_{\Lambda, s} \otimes_\Lambda E = 0$; by localization of $\Hom$ in $D_c^b(X_s, \Lambda)$~\cite[Proposition~6.8.14]{BS15}, some power $\lambda^r$ would annihilate $\id_{P_{\Lambda, s}}$. By $\Lambda$-linearity of~\eqref{eq:spec-equiv}, the same power $\lambda^r$ would kill $\id_{P_\Lambda}$, contradicting $P \neq 0$.

Now suppose for contradiction that $P_{\Lambda, s} \otimes_\Lambda \Qlb$ is not simple in $\operatorname{Perv}(X_s, \Qlb)$. Then it admits a nonzero simple quotient $Q$ with nonzero kernel. By~\cite[Proposition~6.8.14]{BS15} and~\cite[Lemma~7.9]{HRS}, both $Q$ and the epimorphism $P_{\Lambda, s} \otimes_\Lambda \Qlb \twoheadrightarrow Q$ descend to a finite extension $E'/E$ (with ring of integers $\Lambda'$, uniformizer $\lambda'$, and residue field $\kappa'$). Because extension of coefficient fields is faithful and perverse $t$-exact, the descended morphism $P_{\Lambda, s} \otimes_\Lambda E' \to Q_{E'}$ remains an epimorphism in $\operatorname{Perv}(X_s, E')$ with nonzero kernel. After enlarging $E'$ further if necessary so that the simple perverse $E'$-sheaf $Q_{E'}$ admits a torsion-free perverse $\Lambda'$-lattice $Q_{\Lambda'}$ (by the same intermediate-extension construction used for $P_\Lambda$), multiplying the morphism by a suitable power of $\lambda'$ yields an integral morphism
\[
  \psi \colon P_{\Lambda', s} \coloneqq P_{\Lambda, s} \otimes_\Lambda \Lambda' \longrightarrow Q_{\Lambda'}
\]
in $\operatorname{Perv}(X_s, \Lambda')$. Let $K_1 = \ker(\psi)$ and $I_1 = \im(\psi)$ in $\operatorname{Perv}(X_s, \Lambda')$. Both $K_1$ and $I_1$ are subobjects of torsion-free perverse $\Lambda'$-sheaves, hence $\lambda'$-torsion-free, and both have nonzero rationalizations. Applying derived reduction $-\otimesL_{\Lambda'} \kappa'$ to the short exact sequence $0 \to K_1 \to P_{\Lambda', s} \to I_1 \to 0$ therefore produces a short exact sequence in $\operatorname{Perv}(X_s, \kappa')$:
\[
  0 \longrightarrow \bar{K}_1 \longrightarrow P_{\Lambda', s} \otimesL_{\Lambda'} \kappa' \longrightarrow \bar{I}_1 \longrightarrow 0.
\]
Since the middle term lies in the Serre subcategory of $\operatorname{Perv}(X_s, \kappa')$ generated by the extended residual list, both $\bar{K}_1$ and $\bar{I}_1$ belong to it as well, which means that $K_1$ and $I_1$ belong to $\cC_{\Lambda'}(X_s)$. Transporting the integral short exact sequence $0 \to K_1 \to P_{\Lambda', s} \to I_1 \to 0$ back to $X_k$ via Lemma~\ref{lem:C-Lambda-texact} yields a short exact sequence in $\operatorname{Perv}(X_k, \Lambda')$ whose outer terms remain nonzero after rationalization (by $\Lambda'$-linearity of the equivalence and localization of $\Hom$). Extending scalars to $\Qlb$ contradicts the simplicity of $P$. Thus $P_{\Lambda, s} \otimes_\Lambda \Qlb$ is simple.

\medskip
\noindent\emph{Step 2: Direct image, cup product, and relative hard Lefschetz.}
At every finite coefficient level $R_m = \Lambda/\lambda^m$, proper base change and the projection formula~\cite[Tags~0F0C and~0F0G]{SP} show that $Rf_*$ commutes with fiber restriction and derived coefficient change (for proper base change, one may forget to $\ZZ/\ell^m$-modules; compatibility with restriction of scalars follows from the adjunction argument used in the proof of Lemma~\ref{lem:C-Lambda-texact}). Because the distinguished triangles building $Rf_* M_i$ from the $N_j \in \cS_Y$ were spread out over $S$, it follows that $Rf_*$ carries $\cT_m(X_T)$ into $\cT_m(Y_T)$. By reduction modulo $\lambda$ and the Tor-amplitude criterion established in Step~3 of Lemma~\ref{lem:finite-level-equiv}, $Rf_*$ also carries $\cP_m(X_T)$ into $\cP_m(Y_T)$. For integral $\Lambda$-coefficients, the multiplication-by-$\lambda^m$ triangle shows that $Rf_*$ commutes with derived reduction modulo $\lambda^m$. Therefore $Rf_*$ carries $\cC_\Lambda(X_T)$ into $\cC_\Lambda(Y_T)$ and commutes with the equivalences~\eqref{eq:spec-equiv}~\cite[Lemmas~6.7.2 and~6.7.5]{BS15}.

Fix a compatible system of primitive $\ell$-power roots of unity over the strictly henselian base $S^{\mathrm{sh}}$; Tate twists then preserve the categories in~\eqref{eq:spec-equiv}. Let $\sP \in \cC_\Lambda(X_{S^{\mathrm{sh}}})$ be a common lift of $P_\Lambda$ and $P_{\Lambda, s}$. By the Milnor exact sequence for the inverse system $(\mu_{\ell^n})_n$ on $X_{S^{\mathrm{sh}}}$, the compatible Kummer classes of the line bundle $\cM_{S^{\mathrm{sh}}}$ lift to a class $\tilde\eta \in H^2(X_{S^{\mathrm{sh}}}, \Zl(1))$. On either geometric fiber $X_k$ or $X_s$, the groups $H^1(-, \mu_{\ell^n})$ are finite, so $\varprojlimone_n H^1(-, \mu_{\ell^n}) = 0$; hence $\tilde\eta$ restricts on each fiber to the usual first Chern class $c_1(\cM)$.

For each $a \ge 0$, tensoring $\sP$ with $\tilde\eta^a$ yields a single morphism $\sP \to \sP[2a](a)$ in $\cC_\Lambda(X_{S^{\mathrm{sh}}})$, and applying $Rf_{S^{\mathrm{sh}}*}$ gives a morphism $Rf_{S^{\mathrm{sh}}*} \sP \to (Rf_{S^{\mathrm{sh}}*} \sP)[2a](a)$ in $\cC_\Lambda(Y_{S^{\mathrm{sh}}})$ whose restrictions to $Y_k$ and $Y_s$ are the respective cup products with $\eta^a$. By perverse $t$-exactness on the fibers (Lemma~\ref{lem:C-Lambda-texact}), the equivalence $\cC_\Lambda(Y_k) \simeq \cC_\Lambda(Y_s)$ identifies the morphism
\[
  \psi_k \colon \pH^{-a}(Rf_* P_\Lambda) \xrightarrow{\;\eta^a\;} \pH^a(Rf_* P_\Lambda)(a)
\]
with the analogous morphism $\psi_s$ for $P_{\Lambda, s}$. Since $P_{\Lambda, s} \otimes_\Lambda \Qlb$ is simple (Step~1), Proposition~\ref{prop:Fpb-case} implies that $\psi_s$ becomes an isomorphism after extending scalars to $\Qlb$, and hence already after inverting $\lambda$ (extending to $E$). Its cone $\cofib(\psi_s)$ lies in $\cC_\Lambda(Y_s)$ and vanishes upon inverting $\lambda$. By localization of $\Hom$~\cite[Proposition~6.8.14]{BS15}, some power $\lambda^r$ kills $\id_{\cofib(\psi_s)}$. By $\Lambda$-linearity of~\eqref{eq:spec-equiv}, $\lambda^r$ also kills $\id_{\cofib(\psi_k)}$. Inverting $\lambda$ and extending scalars to $\Qlb$ shows that~\eqref{eq:lefschetz} is an isomorphism for $P$.

\medskip
\noindent\emph{Step 3: Semisimplicity of $\pH^a(Rf_* P)$.}
Fix $a \in \ZZ$, and set $H_\Lambda = \pH^a(Rf_* P_\Lambda) \in \cC_\Lambda(Y_k)$. By Lemma~\ref{lem:C-Lambda-texact} and Step~2, $H_\Lambda$ corresponds under~\eqref{eq:spec-equiv} to $H_{\Lambda, s} = \pH^a(Rf_{s*} P_{\Lambda, s}) \in \cC_\Lambda(Y_s)$. By Step~1 and Proposition~\ref{prop:Fpb-case}, $H_{\Lambda, s} \otimes_\Lambda \Qlb$ is semisimple. The subtlety is that a priori an arbitrary simple quotient $Q$ of $H = H_\Lambda \otimes_\Lambda \Qlb$ might not come from the restricted category $\cC_\Lambda$; we now verify that the residual Serre property nevertheless forces any torsion-free integral model of $Q$ into $\cC_{\Lambda'}$, allowing us to transfer splittings.

First replace $H_\Lambda$ by its $\lambda$-torsion-free quotient. Because the integral perverse heart $\operatorname{Perv}(Y_k, \Lambda)$ is Noetherian~\cite[\S4.0]{BBD82}, the ascending chain of subobjects $\ker(\lambda^m \colon H_\Lambda \to H_\Lambda)$ stabilizes for $m \gg 0$. For sufficiently large $m$, the torsion-free quotient of $H_\Lambda$ coincides with $\im(\lambda^m \colon H_\Lambda \to H_\Lambda)$, which lies in the restricted heart $\cC_\Lambda(Y_k) \cap \operatorname{Perv}(Y_k, \Lambda)$ because $\cC_\Lambda(Y_k)$ is stable under perverse truncations and the equivalence is perverse $t$-exact. Replacing $H_\Lambda$ by this torsion-free quotient commutes with~\eqref{eq:spec-equiv} and leaves the rationalization $H = H_\Lambda \otimes_\Lambda \Qlb$ unchanged.

Now let $u \colon H \twoheadrightarrow Q$ be any epimorphism onto a simple perverse $\Qlb$-sheaf $Q$ on $Y_k$. Just as in Step~1, after replacing $E$ by a finite extension $E'$ with ring of integers $\Lambda'$ and uniformizer $\lambda'$, both $Q$ and $u$ descend to $E'$, $Q_{E'}$ admits a torsion-free perverse $\Lambda'$-lattice $Q_{\Lambda'}$, and $(\lambda')^d u$ extends to an integral morphism $H_\Lambda \otimes_\Lambda \Lambda' \to Q_{\Lambda'}$ for some integer $d \ge 0$. Letting $I \subseteq Q_{\Lambda'}$ denote the image of this integral morphism and $J$ its kernel in $\operatorname{Perv}(Y_k, \Lambda')$, we obtain a short exact sequence
\[
  0 \longrightarrow J \longrightarrow H_\Lambda \otimes_\Lambda \Lambda' \xrightarrow{\;\pi\;} I \longrightarrow 0.
\]
Every term in this sequence is $\lambda'$-torsion-free, so derived reduction $-\otimesL_{\Lambda'} \kappa'$ produces a short exact sequence in $\operatorname{Perv}(Y_k, \kappa')$. Because the prescribed residual subcategory of $\operatorname{Perv}(Y_k, \kappa')$ is Serre, both $J$ and $I$ belong to $\cC_{\Lambda'}(Y_k)$.

Transport this integral short exact sequence to $Y_s$ via Lemma~\ref{lem:C-Lambda-texact}, yielding an epimorphism $\pi_s \colon H_{\Lambda, s} \otimes_\Lambda \Lambda' \twoheadrightarrow I_s$ in $\cC_{\Lambda'}(Y_s)$. Since $H_{\Lambda, s} \otimes_\Lambda \Qlb$ is semisimple, the rationalized epimorphism $\pi_s \otimes_{\Lambda'} \Qlb$ admits a section over $\Qlb$. By~\cite[Lemma~7.9]{HRS}, this section descends to a finite extension $E''/E'$ (with ring of integers $\Lambda''$ and uniformizer $\mu$). By localization of $\Hom$~\cite[Proposition~6.8.14]{BS15}, there exist integers $m, n \ge 0$ and an integral morphism $t \colon I_s \otimes_{\Lambda'} \Lambda'' \to H_{\Lambda, s} \otimes_\Lambda \Lambda''$ lifting $\mu^n$ times the section such that
\[
  \mu^m\bigl(\pi_s t - \mu^n \id_{I_s}\bigr) = 0
\]
(suppressing the scalar extension to $\Lambda''$ from the notation). Because the restricted categories $\cC_{\Lambda''}$ are full subcategories of $D_c^b(-, \Lambda'')$ and Lemma~\ref{lem:C-Lambda-texact} allows passage to $\Lambda''$, we may transport $t$ and this identity back to $Y_k$, obtaining $\mu^m(\pi t_k - \mu^n \id_I) = 0$. Dividing by $\mu^{m+n}$ after inverting $\ell$ shows that $\mu^{-n} t_k$ is a section of the rationalization of $\pi$. Since $\pi$ rationalizes to $(\lambda')^d u$, multiplying this section by $(\lambda')^d$ yields a section of $u \colon H \twoheadrightarrow Q$ over $\Qlb$.

We have proved that every simple quotient of $H$ splits. Consequently, every simple quotient of any direct summand $H' \subset H$ also splits (by composing the quotient with the projection $H \twoheadrightarrow H'$ and projecting the resulting section back into $H'$). Since $H$ has finite length in $\operatorname{Perv}(Y_k, \Qlb)$, induction on the length of $H$ proves that $H$ is semisimple.
\end{proof}

\subsection{Proof of Theorems~\ref{thm:decomp} and~\ref{thm:rhl}}
\label{subsec:proof-main-theorems}

We now complete the proofs of Theorems~\ref{thm:decomp} and~\ref{thm:rhl}, record an immediate monodromy consequence for smooth proper morphisms, and explain the descent to finite extensions of $\Ql$.

\begin{proof}[Proof of Theorems~\ref{thm:decomp} and~\ref{thm:rhl}]
Proposition~\ref{prop:proj-k} establishes Theorem~\ref{thm:rhl} in full. When $f \colon X \to Y$ is projective, fix a trivialization of the Tate twist $\Zl(1) \simeq \Zl$ over the algebraically closed field $k$. Applying Deligne's splitting criterion~\cite{Del68} (see also~\cite[Theorem~5.3.1]{dCM}) to cup product by $\eta = c_1(\cM)$ yields a noncanonical decomposition
\[
  Rf_* P \simeq \bigoplus_{a \in \ZZ} \pH^a(Rf_* P)[-a]
\]
in $D_c^b(Y, \Qlb)$, and Proposition~\ref{prop:proj-k} shows that each $\pH^a(Rf_* P)$ is semisimple. This proves Theorem~\ref{thm:decomp} for projective morphisms.

Now suppose that $f \colon X \to Y$ is an arbitrary proper morphism of separated schemes of finite type over $k$. By additivity, we may again assume that $P$ is a simple perverse sheaf and replace $X$ by its integral support. By relative Chow's lemma~\cite[Tag~0203]{SP}, there exists a proper birational morphism $g \colon X' \to X$ that is an isomorphism over a dense open subscheme of $X$ and such that the composite $fg \colon X' \to Y$ is projective. (Indeed, the immersion of $X'$ into a projective space over $Y$ supplied by Chow's lemma is proper since $fg$ is proper, hence is a closed immersion, and replacing $X'$ by the reduced closure of the isomorphism open gives an integral projective $Y$-scheme.) Because $X$ is separated over $Y$, the graph of $g$ is closed in $X' \times_Y X$, so $g$ is projective as well.

Shrink the dense open subscheme $U \subset X$ over which $g$ is an isomorphism so that $U$ is smooth and $P|_U \simeq \cL[d_U]$ for an irreducible lisse $\Qlb$-sheaf $\cL$ on $U$. Identify $U$ with its preimage in $X'$ and let $P'$ be the intermediate extension of $\cL[d_U]$ to $X'$, so that $P'$ is a simple perverse sheaf on $X'$. Because $g$ is projective, the projective case of Theorem~\ref{thm:decomp} already proved implies that $Rg_* P'$ splits as the direct sum of its shifted perverse cohomology sheaves and that $\pH^0(Rg_* P')$ is semisimple. By proper base change over $U$ (where $g$ is an isomorphism), we have $(Rg_* P')|_U \simeq P'|_U \simeq P|_U$, so $\pH^0(Rg_* P')|_U \simeq P|_U$ is simple. Consequently, exactly one simple summand of $\pH^0(Rg_* P')$ has nonzero restriction to $U$; by uniqueness of intermediate extension, that summand is isomorphic to $P$. Therefore $P$ is a direct summand of $\pH^0(Rg_* P')$, and hence a direct summand of $Rg_* P'$.

Applying the triangulated functor $Rf_*$ exhibits $C \coloneqq Rf_* P$ as a direct summand (retract) of $B' \coloneqq R(fg)_* P'$. Let $u \colon C \to B'$ and $r \colon B' \to C$ be morphisms with $r \circ u = \id_C$. Because $fg$ is projective, every $\pH^a(B')$ is semisimple; hence each $\pH^a(C)$, being a direct summand of $\pH^a(B')$, is also semisimple. Furthermore, choose a splitting isomorphism $\sigma \colon \bigoplus_{a \in \ZZ} \pH^a(B')[-a] \xrightarrow{\sim} B'$ inducing the identity on every perverse cohomology sheaf $\pH^a(B')$. Then the composite
\[
  \bigoplus_{a \in \ZZ} \pH^a(C)[-a]
  \xrightarrow{\;\bigoplus_a \pH^a(u)[-a]\;}
  \bigoplus_{a \in \ZZ} \pH^a(B')[-a]
  \xrightarrow[\;\sim\;]{\;\sigma\;}
  B'
  \xrightarrow{\;r\;}
  C
\]
induces $\pH^a(r) \circ \pH^a(u) = \id_{\pH^a(C)}$ on every perverse cohomology sheaf $\pH^a(C)$, and is therefore an isomorphism in $D_c^b(Y, \Qlb)$. This completes the proof of Theorem~\ref{thm:decomp}.
\end{proof}

\begin{corollary}
\label{cor:smooth-proper-ss}
Let $f \colon X \to Y$ be a smooth proper morphism of relative dimension $r$ between smooth connected varieties over an algebraically closed field $k$ of characteristic $p$. For every semisimple lisse $\Qlb$-sheaf $L$ on $X$ and every integer $q \ge 0$, the monodromy representation of $\pi_1^{\et}(Y, \bar{y})$ on $H^q(X_{\bar{y}}, L|_{X_{\bar{y}}})$ is semisimple, where $\bar{y}$ is a geometric base point of $Y$.
\end{corollary}

\begin{proof}
Set $e = \dim Y$, so that $\dim X = e + r$ and $L[e + r]$ is a semisimple perverse sheaf on $X$. By smooth proper base change, every higher direct image $R^q f_* L$ is a lisse $\Qlb$-sheaf on $Y$ whose stalk at $\bar{y}$ is $H^q(X_{\bar{y}}, L|_{X_{\bar{y}}})$. For a complex on the smooth variety $Y$ with lisse cohomology sheaves, perverse cohomology in degree $a$ coincides with ordinary cohomology in degree $a - e$ shifted by $e$. In particular,
\[
  \pH^{q - r}\bigl(Rf_*(L[e + r])\bigr) \simeq (R^q f_* L)[e].
\]
By Theorem~\ref{thm:decomp}, the left-hand side is a semisimple perverse sheaf on $Y$. Because shifting lisse sheaves by $e$ embeds the category of lisse $\Qlb$-sheaves on $Y$ as an exact, fully faithful subcategory of $\operatorname{Perv}(Y, \Qlb)$, every $\pi_1^{\et}(Y, \bar{y})$-subrepresentation of $H^q(X_{\bar{y}}, L|_{X_{\bar{y}}})$ defines a perverse subobject of $(R^q f_* L)[e]$, whose retraction in $\operatorname{Perv}(Y, \Qlb)$ yields a retraction of local systems.
\end{proof}

\begin{remark}[Descent to finite extensions of $\Ql$]
\label{rem:finite-ext}
Theorems~\ref{thm:decomp} and~\ref{thm:rhl} hold equally with coefficients in any finite field extension $E/\Ql$. Indeed, any simple perverse $E$-sheaf $P$ is the intermediate extension, on its reduced support, of a shifted irreducible lisse $E$-sheaf. The finite-dimensional $E$-algebra spanned by the monodromy matrices of this lisse sheaf acts faithfully and irreducibly and is therefore semisimple. Since $E$ has characteristic zero (hence is perfect), this algebra remains semisimple after extending scalars to $\Qlb$, so the lisse sheaf becomes semisimple over $\Qlb$. Because scalar extension from $E$ to $\Qlb$ is perverse $t$-exact and commutes with intermediate extension, $P \otimes_E \Qlb$ is a semisimple $\Qlb$-perverse sheaf.

The Lefschetz isomorphisms~\eqref{eq:lefschetz} over $E$ then descend immediately from Theorem~\ref{thm:rhl} by faithfulness of scalar extension. For semisimplicity of $\pH^a(Rf_* P)$ over $E$, consider any epimorphism $\pH^a(Rf_* P) \twoheadrightarrow Q$ in $\operatorname{Perv}(Y, E)$. By Theorem~\ref{thm:decomp}, its base change to $\Qlb$ admits a section, which by~\cite[Lemma~7.9]{HRS} descends to some finite Galois extension $E'/E$. Since finite scalar extension tensors $\Hom$ groups with $E'$ over $E$ by adjunction, averaging the section over $\Gal(E'/E)$ yields a section defined over $E$, proving semisimplicity over $E$. Similarly, to obtain a splitting of $Rf_* P$ over $E$, choose a splitting $\bigoplus_a \pH^a(Rf_* P)[-a] \xrightarrow{\sim} Rf_* P$ over $\Qlb$ normalized to induce the identity on every perverse cohomology sheaf; descend it to a finite Galois extension $E'/E$ via~\cite[Lemma~7.9]{HRS} and average over $\Gal(E'/E)$. The averaged morphism is defined over $E$ and still induces the identity on every $\pH^a(Rf_* P)$, hence is an isomorphism in $D_c^b(Y, E)$.
\end{remark}

\section*{AI use declaration}

OpenAI's ChatGPT was used to proofread the manuscript. The manuscript itself is written completely by the author, who takes full responsibility for the contents of the paper.


\end{document}